\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools,booktabs,microtype}
\usepackage{newtxtext,newtxmath}
\usepackage[margin=1in,footskip=28pt]{geometry}
\usepackage{enumitem}
\usepackage[hypertexnames=false,hidelinks]{hyperref}
\hypersetup{pdftitle={The second moment of 2-torsion in class groups of cubic fields},
            pdfauthor={Manjul Bhargava, Arul Shankar, and Ashvin Swaminathan}}
\usepackage{xurl}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.25em,itemsep=3pt,topsep=5pt}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\eps}{\varepsilon}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\gb}{\mathfrak b}
\newcommand{\ind}{\mathbf 1}
\newcommand{\PP}{\mathbf P}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\adj}{\mathrm{adj}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Wdg}{\bigwedge\nolimits}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\gp}{\mathfrak p}
\newcommand{\gq}{\mathfrak q}
\newcommand{\gr}{\mathfrak r}
\newcommand{\gj}{\mathfrak j}
\newcommand{\aut}{\operatorname{Aut}}
\newcommand{\ordp}{\operatorname{ord}_p}
\newcommand{\GG}{\mathrm G}
\newcommand{\volp}{\operatorname{vol}_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cG}{\mathcal G}
\newcommand{\cPfr}{\mathcal P}
\newcommand{\cRfr}{\mathcal R}
\newcommand{\cLfr}{\mathcal L}
\newcommand{\mDfr}{\mathscr D}
\newcommand{\mHfr}{\mathscr H}
\newcommand{\mBfr}{\mathscr B}
\newcommand{\frof}{\mathbf a}
\newcommand{\fProb}{\mathbf P}
\newcommand{\fExp}{\mathbf E}
\newcommand{\Hm}{H_{\mathrm b}}
\newcommand{\fA}{\mathcal A}
\newcommand{\fZ}{\mathcal Z}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\fE}{\mathcal E}
\newcommand{\fAinf}{A_\infty}
\newcommand{\Avg}{\operatorname{Avg}}
\newcommand{\gB}{\mathfrak B}
\newcommand{\gC}{\mathfrak C}
\newcommand{\gD}{\mathfrak D}
\newcommand{\gR}{\mathfrak R}
\newcommand{\htL}{\operatorname{ht}}
\newcommand{\gAalg}{\mathcal A}
\newcommand{\sqr}{\operatorname{sq}}
\newcommand{\wedgeJ}{\mathscr J}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Lieg}{\mathfrak g}
\newcommand{\Lieh}{\mathfrak h}
\newcommand{\Liem}{\mathfrak m}
\newcommand{\cX}{\mathcal X}
\newcommand{\Bad}{\mathcal B}
\newcommand{\TT}{\mathcal T}
\newcommand{\EE}{\mathbb E}

\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\title{The second moment of 2-torsion in class groups of cubic fields}
\author{Manjul Bhargava, Arul Shankar, and Ashvin Swaminathan}
\date{December 14, 2026}

\begin{document}
\maketitle
\vspace{-.215in}
\begin{abstract}
We determine the second moment of the number of 2-torsion elements of class groups of cubic fields ordered by absolute discriminant. We show that it is $15/8$ for totally real fields and $3$ for complex fields, thus confirming the first new cases of Malle's refinement of the Cohen--Martinet~heuristics. In~the totally real case, we also show that the second moment of the number of 2-torsion elements in the narrow class group of cubic fields is $21/4$, proving a conjecture of Dummit and Voight. As a consequence, we show that a positive proportion of cubic fields of each real signature have class group of 2-rank exactly one. We obtain power-saving error terms, including when the cubic algebras~are prescribed at finitely many primes and the discriminant is restricted to an arithmetic progression. 

We~parametrize pairs of quadratic characters of a cubic field by three alternating forms and one symmetric form in four variables. To count the resulting integral orbits we use a joint equidistribution theorem for two families of orthogonal lattices and the rational-point case of Vojta's height inequality with empty boundary. This paper builds on the authors' earlier work on the second moment of the 2-torsion in monogenized cubic~fields.
\end{abstract}

\section{Introduction}\label{mainintro}

For a number field $K$, let $h_2(K)$ and $h_2^+(K)$ denote the numbers of 2-torsion  elements in the ideal class group $\Cl(K)$ and the narrow ideal class group $\Cl^+(K)$, respectively. The purpose of this paper is to determine the second moments of these two quantities as $K$ ranges over cubic fields. 

\begin{thm}\label{f:main}
When isomorphism classes of cubic fields $K$ are ordered by the absolute values of their discriminants, the average value of $h_2(K)^2$ is
\begin{enumerate}
\item $15/8$ for totally real cubic fields, and
\item $3$ for complex cubic fields.
\end{enumerate}
These averages remain the same if one prescribes the splitting and ramification of any finite set of primes. More generally, at each of finitely many primes $p$ one may require $K\otimes\Q_p$ to belong to any nonempty set of isomorphism classes of cubic \'etale $\Q_p$-algebras.
\end{thm}

\begin{thm}\label{narrow}
When totally real cubic fields $K$ are ordered by absolute discriminant, the average values of $h_2(K)h_2^+(K)$ and $h_2^+(K)^2$ are $3$ and $21/4$, respectively. These averages are unchanged by any of the local specifications of Theorem~$\ref{f:main}$.
\end{thm}

By an {\it average} of $a$ over a family $\mathcal K$, we mean the limit
\[
       \lim_{X\longrightarrow\infty}
       \frac{\sum_{K\in\mathcal K,\ D_K\le X} a(K)}
            {\#\{K\in\mathcal K:D_K\le X\}},\qquad D_K=|\disc K|.
\]
For complex cubic fields, we have $h_2^+(K)=h_2(K)$ since multiplication by $-1$ can change the sign at the unique real place. Thus Theorems~\ref{f:main} and~\ref{narrow} give all three second moments for both signatures.

Theorem~\ref{f:main} proves the first new cases of Malle's refinement~\cite{M} of the Cohen--Martinet heuristics~\cite{CM} for class groups of higher degree fields. Indeed, for the $2$-torsion in the class groups of cubic fields, the first moments predicted by the two heuristics agree, while the second moments differ. The mixed and narrow second moments $3$ and $21/4$ of Theorem~\ref{narrow} agree with the heuristics of Dummit and Voight~\cite{DV}.

Theorems~\ref{f:main} and~\ref{narrow} also yield new information on the distribution of the $2$-ranks themselves. It was shown in~\cite{B}, using the first moments obtained there, that at least $75\%$ of totally real cubic fields and at least $50\%$ of complex cubic fields have odd class number, that is, class groups of $2$-rank zero. Using both the first and second moments, we prove analogous results for $2$-rank one. 

\begin{cor}\label{intro:ranks}
When totally real $($resp.\ complex$)$ cubic fields are ordered by absolute discriminant:
\begin{enumerate}
\item a proportion of at least $3/16$ $($resp.\ $1/4)$ have class groups of $2$-rank exactly one;
\item a proportion of at most $1/48$ $($resp.\ $1/12)$ have class groups of $2$-rank at least two;
\item a proportion of at most $19/24$ $($resp.\ $2/3)$ have odd class number.
\end{enumerate}
Moreover, the proportion of totally real cubic fields $K$ such that $h_2^+(K)=2h_2(K)$ is at least $9/16$ and at most~$5/8$.
\end{cor}

Here a proportion of at least $c$ means a lower density of at least $c$, and a proportion of at most $c$ means an upper density of at most $c$; the same bounds hold with any of the local specifications of Theorem~\ref{f:main}. Thus the proportion of totally real cubic fields having odd class number lies between $75\%$ and $19/24\approx79.2\%$. The final assertion makes quantitative the results of~\cite{fBV} that a positive proportion of totally real cubic fields $K$ satisfy $h_2^+(K)=h_2(K)$, and that a positive proportion have narrow class group strictly larger than the class group; we note that the proportion $3/5$ predicted in~\cite{DV} lies between $9/16$ and $5/8$. 
%We do not obtain a positive proportion of cubic fields whose class groups have $2$-rank at least two, since the second moments do not exclude the possibility that such fields have density zero.

In fact, we obtain power-saving error terms. For example, for totally real cubic fields there are absolute constants $A,\delta>0$ such that, uniformly in $\mathfrak{M}\ge1$ and $d\bmod \mathfrak{M}$,
\[
       \sum_{\substack{D_K\le X\\ D_K\equiv d\bmod \mathfrak{M}}}
             \left(h_2(K)^2-\frac{15}8\right)
                   \ll \mathfrak{M}^A X^{1-\delta}.
\]
Theorem~\ref{ce:main} gives the local densities and the corresponding estimates for all the moments above.

\subsection{Pairs of quadratic characters}

Let $K$ be a cubic field. By a {\it quadratic character} of a finite abelian group, we mean a homomorphism to $\{1,-1\}$. Every such character of $\Cl(K)$ factors through the $\F_2$-vector space $\Cl(K)/2\Cl(K)$. This space and its dual both have cardinality $|\Cl(K)[2]|=h_2(K)$. Thus $h_2(K)^2$ counts ordered pairs $(\chi,\chi')$ of such characters.

Some of these pairs can be counted immediately. There is the trivial pair $(1,1)$, and for each nontrivial character $\chi$ there are the three pairs
\[
                  (1,\chi),\qquad(\chi,1),\qquad(\chi,\chi).
\]
The contribution of these $1+3(h_2(K)-1)$ pairs is therefore determined by the first moment. It was proven by the first-named author \cite[Theorem~5]{B} that the average of $h_2(K)$ is $5/4$ for totally real and $3/2$ for complex cubic fields. The first-named author and Varma \cite[Theorem~1]{fBV} proved the same results with local specifications, and showed that the average of $h_2^+(K)$ over totally real cubic fields is $2$.

It remains, then, to count pairs of distinct nontrivial characters. We call such pairs \emph{independent}, since the characters are linearly independent over $\F_2$. For the mixed moment, the first character is ordinary and the second is narrow. We regard an ordinary character as a narrow character by composing it with the natural surjection $\Cl^+(K)\to\Cl(K)$. The two counting problems admit the following common formulation.

\begin{thm}\label{independent}
Let $(r,s)$ be a signature with $r+2s=3$, and let $w=r+s-1$. Let $\mathcal A_X$ be the set of isomorphism classes of triples $(K,\chi,\chi')$ consisting of
\begin{enumerate}
\item a non-Galois cubic field $K$ with $r$ real embeddings and $s$ pairs of complex embeddings, satisfying $X<|\disc K|\le 2X$, and
\item an ordered pair of distinct nontrivial quadratic characters $\chi,\chi'\colon\Cl(K)\to\{1,-1\}$ of its ideal class group.
\end{enumerate}
Then, as $X\to\infty$,
\[
                   \#\mathcal A_X\sim
             \frac{X}{4^{w}r!\,2^s\zeta(3)}.
\]
For totally real cubic fields the main term is multiplied by four if we keep $\chi$ as in \textup{(ii)} and allow $\chi'$ to be any nontrivial quadratic character of the narrow class group $\Cl^+(K)$ distinct from the pullback of $\chi$ under $\Cl^+(K)\to\Cl(K)$.
\end{thm}

A non-Galois cubic field has no nontrivial automorphisms. Thus, writing $h_2=h_2(K)$ and $h_2^+=h_2^+(K)$, the contributions of $K$ to the two counts are, respectively,
\[
                 (h_2-1)(h_2-2)\qquad\text{and}\qquad
                 (h_2-1)(h_2^+-2).
\]
Indeed, having chosen $\chi\ne1$, we must exclude precisely $1$ and $\chi$ in choosing $\chi'$. Cyclic cubic fields have square discriminants and hence contribute a negligible amount to any fixed moment sum (in fact, at most $O_\epsilon(X^{1/2+\epsilon})$, by \eqref{a:torsion} and \eqref{a:fields} below).

Summing Theorem~\ref{independent} over the intervals $(X/2^{j+1},X/2^j]$ gives the same main terms for $D_K\le X$, since the lengths sum to $X$ and the contribution after the first $J$ intervals is $O(X/2^J)$. We set $a_\infty=2^{-w}$. Dividing the first main term by the Davenport--Heilbronn main term $X/(2r!\,2^s\zeta(3))$ for the number of fields \cite{DH,fBST}, we obtain
\[
 \Avg\big((h_2-1)(h_2-2)\big)=2a_\infty^2.
\]
Since $\Avg h_2=1+a_\infty$, adding back the dependent pairs, including $(1,1)$, gives
\[
  \Avg h_2^2=1+3a_\infty+2a_\infty^2
           =\begin{cases}15/8 & (r,s)=(3,0),\\3 & (r,s)=(1,1).\end{cases}
\]
For totally real fields the second count gives $\Avg((h_2-1)(h_2^+-2))=8a_\infty^2=1/2$. Hence
\[
      \Avg(h_2\,h_2^+)=\tfrac12+2\Avg h_2+\Avg h_2^+-2=3.
\]
To obtain the narrow second moment we need no further counting theorem. By Armitage and Fr\"ohlich \cite{AF}, $h_2^+/h_2$ is either one or two. Expanding $(h_2^+-h_2)(h_2^+-2h_2)=0$ gives
\begin{equation}\label{afrel}
                          (h_2^+)^2=3h_2\,h_2^+-2h_2^2 ,
\end{equation}
whence $\Avg((h_2^+)^2)=3\cdot3-2\cdot(15/8)=21/4$. We prove Theorem~\ref{independent}, together with its local refinements, in Theorem~\ref{ce:main}.

Corollary~\ref{intro:ranks} follows from these moments. Indeed, since $h_2$ is a power of two, we have
\[
  \ind_{h_2=2}\ge(h_2-1)-\tfrac12(h_2-1)(h_2-2),\qquad
  \ind_{h_2\ge4}\le\tfrac16(h_2-1)(h_2-2),\qquad
  \ind_{h_2=1}\le\tfrac13(h_2-2)(h_2-4).
\]
Taking averages, we obtain the bounds $a_\infty-a_\infty^2$, $a_\infty^2/3$ and $1-a_\infty+2a_\infty^2/3$, respectively, which are the first three assertions. For the last assertion, let $\mathcal J$ denote the set of totally real cubic fields $K$ with $h_2^+=2h_2$, so that $h_2\ind_{\mathcal J}=h_2^+-h_2$. The moments above then give
\[
  \Avg(h_2\ind_{\mathcal J})=\tfrac34,\qquad
  \Avg(h_2^2\ind_{\mathcal J})=\tfrac98,\qquad
  \Avg(h_2\ind_{\mathcal J^c})=\tfrac12,\qquad
  \Avg(h_2^2\ind_{\mathcal J^c})=\tfrac34 .
\]
Since $(3h_2-h_2^2)/2\le1$, the lower densities of $\mathcal J$ and of its complement are at least $(3\cdot\tfrac34-\tfrac98)/2=9/16$ and $(3\cdot\tfrac12-\tfrac34)/2=3/8$, respectively.

\subsection{From monogenized cubic fields to all cubic fields}\label{intro:marks}

In the authors' earlier work~\cite{BSS}, the cubic field $K$ came equipped with a generator $\theta$ of its ring of integers, considered up to sign and integral translation. The monic polynomial $f$ of $\theta$ supplied both a height by which to order the pairs $(K,\theta)$ and an elliptic curve $E\colon Y^2=f(X)$. The authors identified ordinary quadratic characters with everywhere unramified classes in $H^1(\Q,E[2])$ and counted pairs of these classes \cite[\S\S1.4 and 3.1]{BSS}. For monogenized $S_3$-cubic fields ordered by height this gave upper bounds of $3$ and $6$ for the ordinary second moments in the totally real and complex cases, respectively, and $9$ for the narrow second moment in the totally real case, with equality subject to a tail estimate \cite[Theorem~1.2]{BSS}. These values are larger than those of Theorems~\ref{f:main} and~\ref{narrow}, so that monogenicity inflates the second moment just as it inflates the first. Indeed, for totally real and complex cubic fields, respectively, the average of $h_2(K)$ is $5/4$ and $3/2$ over all fields~\cite{B}, but $3/2$ and $2$ over monogenized fields~\cite[Theorem~4]{BHS}. Likewise the average of $h_2(K)^2$ is $15/8$ and $3$ over all fields by Theorem~\ref{f:main}, but at most $3$ and $6$ over monogenized fields~\cite{BSS}. In terms of $a_\infty$, the first moments are $1+a_\infty$ and $1+2a_\infty$, and the second moments are $1+3a_\infty+2a_\infty^2$ and the same expression with $a_\infty$ replaced by $2a_\infty$. In \cite{BSSS}, an analogue of Corollary~\ref{intro:ranks} was proven for monogenized cubic fields. 

In this paper, which builds on \cite{BSS}, each field is counted once, without a choice of generator. Simply forgetting $\theta$ would weight each field by the number of its monogenizations in the height range and miss every nonmonogenic field. For example, if $2$ splits completely, then $\OO_K/2\OO_K\simeq\F_2^3$. Every element has two equal coordinates, so no element generates this algebra over $\F_2$. In such a field every order $\Z[\alpha]$ of full rank has even index.

Our way around this difficulty is to use the characters themselves to supply auxiliary generators. By class field theory, an ordinary quadratic character $\chi$ corresponds to a squareclass in $K^\times/K^{\times2}$, which we again denote by $\chi$, such that $K(\sqrt\chi)$ is everywhere unramified. We choose a representative, and we define the fractional ideal $J_\chi$ by $\chi J_\chi^2=\OO_K$. A \emph{mark} for $\chi$ is a primitive vector in $J_\chi$, i.e., a vector outside $pJ_\chi$ for every rational prime $p$.

Let $(\chi,\chi')$ be an independent pair of characters, with marks $y$ and $y'$, respectively. We claim that for any mark $y\in J_\chi$ the element $\alpha=\chi y^2$ generates $K$ over $\Q$. Indeed, $\alpha$ is integral and has square norm. If $\alpha$ were rational, then $\alpha=\Nm(\alpha)/\alpha^2$ would be a square, contrary to the nontriviality of $\chi$. Thus $\Q(\alpha)=K$, and we allow the full range of indices
\[
 I=[\OO_K:\Z[\alpha]],\qquad
             |\disc(1,\alpha,\alpha^2)|=I^2D_K .
\]
In counting by $D_K$, it is therefore essential to keep track of $I$. We write $\alpha=u+m\omega$, where $u\in\Z$ and $m$ is the content of $\alpha$ in $\OO_K/\Z$. Then $I=m^3b^2a_0$, where $[\OO_K:\Z[\omega]]=b^2a_0$ and $a_0$ is squarefree. As we will see in Section~\ref{l:start}, the square and squarefree parts of this index play quite different roles.

What do we gain by marking the second character as well? Whereas $y$ supplies the element $\alpha$, the mark $y'\in J_{\chi'}$ supplies the first vector, up to a content, of a basis in which to write the forms parametrizing the pair. We can therefore count by fixing this vector and studying its possible completions. The price we pay is that a given triple now occurs as many times as there are ways of choosing its two marks. We show how to remove this multiplicity in Section~\ref{unmark}.

The marked pairs are parametrized by the integral orbits of a group acting on a lattice of forms. 
%We state the result so that it can be read independently of the rest of the paper.

\begin{thm}\label{intro:param}
Let $K$ be a cubic field with ring of integers $\OO_K$. For an ordinary quadratic character $\chi$ of $\Cl(K)$, let $\chi$ also denote the squareclass in $K^\times/K^{\times2}$ for which $K(\sqrt\chi)$ is the extension of $K$ cut out by $\chi$, let $J_\chi$ be the fractional ideal with $\chi J_\chi^2=\OO_K$, and let a \emph{mark} for $\chi$ be a vector of $J_\chi$ lying outside $pJ_\chi$ for every prime $p$. Let $\chi,\chi'$ be two such characters, with marks $y\in J_\chi$ and $y'\in J_{\chi'}$, each taken up to sign, such that $\alpha=\chi y^2\notin\Q$. We write
\[
            [\OO_K:\Z[\alpha]]=m^3b^2a_0,
\]
where $m$ is the largest integer with $\alpha\in\Z+m\OO_K$, and $a_0$ is squarefree.

Let $U=\bigwedge^2\Z^4$ be the lattice of integral alternating forms in four variables, with its pairing $\la\ ,\ \ra\colon U\times U\to\bigwedge^4\Z^4=\Z$, and let
\[
                 V(\Z)=U^3\oplus\Sym^2\Z^4
\]
be the lattice of quadruples $(L_1,L_2,L_3,S)$ consisting of three integral alternating forms $L_1,L_2,L_3$ and one integral symmetric form $S$ in four variables. Let $G(\Z)$ be the group of transformations of $V(\Z)$ generated by
\begin{enumerate}
\item the group $\SO(U)(\Z)=\{\pm\bigwedge^2g:g\in\SL_4(\Z)\}$, acting by $L_i\mapsto\pm(\bigwedge^2g)L_i$ and $S\mapsto\pm gSg^t$;
\item the changes of basis of $(L_1,L_2,L_3)$ in $\SL_3(\Z)$ that fix $L_1$; and
\item the translations $S\mapsto S+rD(L)$ for $r\in\Z$, where $D(L)=L_1(*L_2)L_3-L_3(*L_2)L_1\in\Sym^2\Z^4$; here the $L_i$ are regarded as alternating matrices, and $*$ denotes the Hodge star on $U$.
\end{enumerate}
Then to the marked pair $(K,\chi,y,\chi',y')$ there correspond precisely $8\prod_p d_p$ orbits of $G(\Z)$ on $V(\Z)$. Here each $d_p$ is one or two, and $d_p=1$ if $p\nmid[\OO_K:\Z[\alpha]]$. On these orbits, the invariants
\[
     \Pi=\det P\qquad\text{and}\qquad\Delta=\disc\big(\tfrac12\det(sP+vR)\big),
\]
where $P=(\la L_i,L_j\ra)$ and $R=\big(\tfrac12(*L_i)^t(\bigwedge^2S)(*L_j)\big)$ are symmetric matrices of order three and the discriminant is that of a binary cubic form in $s,v$, take the values
\[
               \Pi=8a_0,\qquad \Delta=256\,m^6b^4\disc K .
\]
\end{thm}

This is Theorem~\ref{l:t:orbits} together with \eqref{l:e:dual} and \eqref{l:e:discriminant}; the factors $d_p$ are given by \eqref{l:e:dp}, and the invariants by \eqref{l:e:polys}. The orbits that arise are cut out by the congruence conditions of \S\ref{l:s:reverse}.

\subsection{Counting points by means of Vojta's inequality}\label{sec:height}

The parametrization of marked pairs by integral forms leads us to a counting problem. Both in estimating the contribution from the cusps and in sieving out large
primes, we must bound the number of integral points on a variety in a
box. Suppose that the variety is an affine linear space.
We fix an integral point $x_0$ in the box. As $x$ runs over the integral
points in the box congruent to $x_0$ modulo $2$, the vectors $(x-x_0)/2$
are distinct integral tangent vectors at $x_0$ bounded by the half-lengths
of the sides of the box. Thus a bound for the number
of such vectors bounds the number of points in each residue class.
On a general variety the differences need no longer be tangent.
In Appendix~\ref{a:s:count}, we use Vojta's inequality to recover
this bound up to a factor $H^\epsilon$, where $H$ controls the
heights of the equations and the box. The advantage is that the
tangent vectors satisfy linear equations.

Let $Y$ be a smooth projective integral variety over $\Q$, let $K_Y$ be a canonical divisor and let $A$ be an ample divisor. For every $\epsilon>0$ there are a proper closed subset $Z\subsetneq Y$ and a constant $C$ such that
\begin{equation}\tag{V}\label{tv}
       h_{K_Y}(x)\le\epsilon h_A(x)+C
       \qquad\bigl(x\in Y(\Q)\setminus Z\bigr).
\end{equation}
Here the heights are logarithmic Weil heights. This is the case of rational points over $\Q$ and empty boundary of Vojta's truncated height inequality \cite{Voj}, which was proved by Alp\"oge and an anonymous collaborator, with Claude~\cite{AAC}; see Proposition~\ref{a:p:vojta}.

The link with counting points is that $h_{K_Y}(x)$ is, up to a bounded
error, the logarithm of the covolume of a lattice in $T_xY$.
By considering tuples of points on the same variety and in the same
box, we can let all coefficients vary and still apply \eqref{tv} only on fixed varieties.
We thus need no uniformity in $C$ or $Z$ as $Y$ varies. We give the
details and check the height conventions in Appendix~\ref{a:s:count}. In the proof of Theorem~\ref{ce:main} we use \eqref{tv} only for the rows counting two independent characters. For fields and single characters the classical representations admit a more direct treatment in Appendix~\ref{ce:single}.

Two further results of the same collaboration~\cite{Al} are used in the proof. For every number field $F$ of degree~$n$, and for the number $N_n(D)$ of subfields of $\overline{\Q}$ of degree $n$ and discriminant $D$, we have
\begin{align}
   |\Cl(F)[k]|&\ll_{n,k,\epsilon}|\disc F|^\epsilon ,\label{a:torsion}\\
   N_n(D)&\ll_{n,\epsilon}|D|^\epsilon \label{a:fields}
\end{align}
for every positive integer $k$ and every $\epsilon>0$. The first bound is the torsion conjecture discussed in~\cite{EV}, and both bounds are contained in the assertion \texttt{countsSixExponentials} of~\cite{Al}.
% for every $g\ge1$, its part \texttt{CountingFields.\allowbreak ClassGroupTorsionWith} gives the bound $C(g)\,|\disc F|^{1/(g+1)}$ for $n,k\le g$, and its part \texttt{CountingFields.\allowbreak DiscriminantMultiplicityWith} gives the bound $C(g)\,|D|^{1/(g+1)}$ for $n\le g$; we take $1/(g+1)\le\epsilon$. 
We use \eqref{a:torsion} for cubic fields with $k=2$ in removing the marks in Proposition~\ref{m:p:remove}, and \eqref{a:fields} in the proof of Theorem~\ref{c:t:cusp}. 
%Thus Theorems~\ref{f:main}--\ref{independent} depend on~\cite{AAC} and~\cite{Al}.

\subsection{Outline of the proof}

The two marks enter the parametrization as follows. The elements $1$ and $\alpha$ determine, up to sign, a primitive integral linear functional $\ell$ on $\OO_K$ vanishing on both. We consider the two ternary quadratic forms
\[
               v\longmapsto -2\ell(\chi' v^2),\qquad
               v\longmapsto -2\ell(\alpha\chi' v^2)
\]
on $J_{\chi'}$ and $J_{\alpha\chi'}$, respectively. We enlarge each of these lattices by index $b$, where $b^2$ is the square factor separated off in \S\ref{intro:marks}. On changing the sign of the second form, we can then realize the two lattices as primitive orthogonal complements in $\bigwedge^2\Z^4$. We write $y'=ql$, where $l$ is primitive in the enlarged first lattice. A basis of this lattice beginning with $l$ gives three alternating forms in four variables. The map $(v,w)\mapsto(\alpha w,v)$, whose square is multiplication by $\alpha$, is recorded by a single symmetric form in the same four variables. In Sections~\ref{l:start}--\ref{l:s:jac} we show how to recover the marked pair from these four forms and determine precisely how many integral orbits correspond to it.

To count the orbits, we first fix the value of the quadratic form on $l$. We must count both the ways of completing $l$ to a basis of the first lattice and the ways of realizing the map interchanging the two orthogonal spaces. The latter problem amounts to finding an isotropic three-space in a second split lattice, of rank ten. Both lattices vary with $l$. Thus the count involves the average of a product of two functions of lattices, one for each of the two choices. Knowing their separate averages does not determine the average of their product. We prove the requisite joint equidistribution in Section~\ref{p:start}. The estimates of Sections~\ref{c:start}--\ref{c:s:application} control the contribution from unusually short vectors.

Equidistribution allows us to impose congruences up to a small power of the discriminant bound. To recover the maximal order, however, we must impose a condition at every prime. In Sections~\ref{s:start} and~\ref{s:s:frames} we let the value at the distinguished vector vary again and use the tangent-vector estimate of Appendix~\ref{a:s:count} to sieve out the remaining bad primes. Sections~\ref{f:begin}--\ref{f:finite} give the resulting count with finite conditions. Here a useful cancellation occurs. For fixed $m,b,q$, the real factor $(mb/q)^3$ cancels the product $\prod_p|mb/q|_p^3$ of the corresponding finite factors.

Finally, the number of marks on a given pair can vary considerably with the shapes of its two ideal lattices. We show that the total error in replacing this number by the product of the two volumes, corrected for primitivity, is small even if we sum the errors in absolute value. A bound involving just one character suffices for this purpose. Thus we can remove both marks at the same scale, even from a count in which a small exceptional set of fields has been omitted. This is the content of Proposition~\ref{m:p:remove}. Section~\ref{ce:sec} completes the proofs of Theorems~\ref{f:main}, \ref{narrow} and~\ref{independent}.

\subsection{Notation}

The following symbols keep their meaning throughout the paper.
\begin{center}
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}ll@{}}
\toprule
$K$, $\OO$, $D_K$ & a cubic field, its ring of integers, and $|\disc K|$\\
$\chi$, $\chi'$ & the first and second characters, and their squareclasses\\
$J_\chi$ & the fractional ideal with $\chi J_\chi^2=\OO$\\
$y$, $y'$ & the marks, primitive in $J_\chi$ and $J_{\chi'}$\\
$\widetilde z=\sqrt\chi\,y$, $\widetilde z'=\sqrt{\chi'}\,y'$ & the embedded marks\\
$z=D_K^{-1/6}\widetilde z$, $z'=D_K^{-1/6}\widetilde z'$ & the marks after normalization\\
$\alpha=\chi y^2=u+m\omega$ & the generator of $K$ supplied by the first mark; $m$ is its content\\
$a=b^2a_0$ & the index $[\OO:\Z[\omega]]$, with $a_0$ squarefree\\
$\ell$; $\gq,\gb,\gr$ & the functional and the ideals of \S\ref{l:s:tern}\\
$M,M'$; $P,P'$ & the two ternary lattices \eqref{l:e:M}, \eqref{l:e:Mp} and their forms\\
$U$ & the lattice $\bigwedge^2\Z^4$ with its wedge pairing $\la\ ,\ \ra$\\
$L=(L_1,L_2,L_3)$, $S$ & the three alternating forms and the symmetric form\\
$A$, $D=D(L)$, $\Pi$ & the two symmetric covariants and the Gram determinant of \S\ref{l:s:spin}\\
$T$, $T_0$, $B$ & the operators of \eqref{l:e:spin}\\
$l$, $q$, $c_l$ & the first basis vector $L_1$, with $y'=ql$ and $c_l=\la l,l\ra/2=\Pf(l)$\\
$W$, $\phi_l$, $\Gamma_\zeta$ & the quotient $U/\Z l$, and the map and lattices of \S\ref{l:s:plane}\\
$d_p$ & the local multiplicities \eqref{l:e:dp}\\
$\frof=(m,b,q)$ & the triple of contents\\
$\mathfrak M$ & the modulus of a discriminant condition\\
\bottomrule
\end{tabular}
\end{center}
Other letters, such as $h,\kappa,\lambda,\rho,\sigma,\tau$, are used locally, with the meaning given where they appear. We use Lebesgue measure in orthonormal coordinates. In $\R^r\times\C^s$ the squared norm counts both members of each conjugate pair, so a complex coordinate has measure $2\,d\Re z\,d\Im z$.
\setcounter{tocdepth}{1}

\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.4em}}
\makeatother
\small
\setlength{\parskip}{2pt}
\tableofcontents
\endgroup

\section{The two ternary lattices and their gluing}\label{l:start}\label{l:s:tern}
In this section, we begin to parametrize marked pairs of quadratic characters of a cubic field. It is convenient to allow dependent pairs, including trivial characters. To a marked pair we attach two ternary lattices $M$ and $M'$, and show how to glue them together into an even unimodular lattice of rank six.

Let $K$ be a cubic field, let $\OO$ be its ring of integers, and let $K_\R=\R^r\times\C^s$. By class field theory, an ordinary quadratic character of $K$ corresponds to a squareclass $\chi$ that is unramified at every finite prime and positive at every real place. This description, which was used in \cite[Lemma~3.1 and Proposition~3.2]{BSS}, requires no choice of generator. Positivity, together with the evenness of the finite valuations, implies that $\Nm(\chi)\in\Q^{\times2}$ and that $\chi J_\chi^2=\OO$ for a unique fractional ideal $J_\chi$. As in the introduction, we use the same letter for a character and for its squareclass.

The main result of this section and the next is the following theorem.

\begin{thm}\label{l:t:orbits}
Let $\chi,\chi'$ be ordinary quadratic characters of $K$, with primitive marks $y\in J_\chi$, $y'\in J_{\chi'}$, respectively, each taken up to sign. Suppose that $\alpha=\chi y^2\notin\Q$. Let $U=\Wdg^2\Z^4$, paired by exterior multiplication. Then to each isomorphism class of such marked pairs there correspond precisely
\begin{equation}\label{l:e:mult}
                                  8\prod_p d_p
\end{equation}
integral orbits of quadruples $(L_1,L_2,L_3,S)$ satisfying the conditions of \S\ref{l:s:reverse}. Here $L=(L_1,L_2,L_3)$ consists of three alternating forms in four variables and $S$ is a symmetric form in the same variables. The orbits are taken under the action of $\SO(U)$ over $\Z$, the changes of basis in $\SL_3(\Z)$ fixing the first vector, and the translations of $S$ by integral multiples of the cubic covariant $D(L)$ of Section~\ref{l:s:spin}.

The local factors $d_p$, which are given by \eqref{l:e:dp}, are each equal to one or two, and are equal to one for $p\nmid[\OO:\Z[\alpha]]$.
\end{thm}

We note that replacing $\chi$ by $\chi u^2$ replaces $J_\chi$ and $y$ by $u^{-1}J_\chi$ and $u^{-1}y$, and similarly for $\chi'$. Thus $\alpha$ determines the first character together with its mark, up to sign. Moreover, since $\alpha$ generates $K$, no nonidentity automorphism of $K$ fixes this data.

To describe the factors $d_p$, we write
\[
   \alpha=u+m\omega,\qquad
   a=[\OO:\Z[\omega]]=b^2 a_0,\qquad
   [\OO:\Z[\alpha]]=m^3a ,
\]
where $m>0$ is the content of the image of $\alpha$ in $\OO/\Z$, the integer $a_0$ is squarefree, and $b>0$. Let $\ell$ denote the primitive integral functional on $\OO$ that annihilates $1$ and $\omega$ and satisfies $\ell(\omega^2)=a$. We will see in \eqref{l:e:q} below that the ideal $\gq^{-1}=\{z\in K:\ell(z\OO)\subset\Z\}$
has the property that $\OO/\gq\simeq\Z/a\Z$. Hence, at each prime $p\mid a$, we have $\gq_p=\gp^{\ordp a}$ for a unique prime $\gp$ of residue degree one. Writing $\gj=J_\alpha^{-1}$, we define
\begin{equation}\label{l:e:dp}
 d_p=\begin{cases}
 2 &\text{if $p\mid a_0$ and either $p=2$ or $\gj_p\subset p\gp^{-1}$},\\
 1 &\text{otherwise}.
 \end{cases}
\end{equation}
Here, as in all local formulas below, ideals are understood to be extended to the local algebra.

We seek two ternary lattices which, upon reversing the sign of one of the two pairings, are primitive orthogonal complements of one another in $U$. The discriminant forms of the natural candidates need not agree. We therefore enlarge each lattice by index $b$, and this yields the requisite agreement, including at the prime $2$.

\subsection{The functional on the cubic order}

We complete $1,\omega$ to a basis $1,\omega,\theta$ of $\OO$. By the definition of the index, the coefficient of $\theta$ in $\omega^2$ is $\pm a$, and we choose the sign of $\theta$ so that it is $a$. After adding suitable integers to $\omega$ and $\theta$, we may also assume that $\omega\theta$ is a scalar. The multiplication table of $\OO$ then takes the form
\begin{equation}\label{l:e:table}
 \omega^2=-ac+h\omega+a\theta,\qquad
 \omega\theta=ad,\qquad
 \theta^2=-hd+d\omega+c\theta .
\end{equation}
Indeed, comparing $\omega^2\theta$ with $\omega(\omega\theta)$ yields the asserted divisibilities as well as the third equality. It follows that $\ell$ takes an element of $\OO$ to its $\theta$-coefficient, and that the product pairing of $\ell$ has matrix
\[
 G_\ell=\begin{pmatrix}0&0&1\\0&a&0\\1&0&c\end{pmatrix}.
\]
Consequently, we have
\begin{equation}\label{l:e:q}
  \gq^{-1}=\OO+\Z\omega/a,\qquad
  \gq=\ker\big(\OO\longrightarrow\Z/a\Z,\quad
                  \omega\longmapsto h,\quad \theta\longmapsto0\big).
\end{equation}
To obtain the second equality, we take the annihilator of $\gq^{-1}/\OO$ in $\OO$ and use \eqref{l:e:table}. We conclude that $\OO/\gq\simeq\Z/a\Z$, as claimed. In particular, we can write
\[
 \gq=\gb^2\gr,\qquad
 \gb=\prod_{p\mid a}\gp^{\lfloor(\ordp a)/2\rfloor},\qquad
 \gr=\prod_{p\mid a_0}\gp,\qquad
 \Nm\gb=b,\quad \Nm\gr=a_0 .
\]

\subsection{The enlargement of the lattices}

Since $\alpha=\chi y^2$, we may represent the characters $\chi'$ and $\chi'\chi$ by the elements $\chi'$ and $\chi'\alpha$, respectively. We enlarge the corresponding ideals as follows, using the same functional $\ell$ to pair the elements of each:
\begin{align}
 M &=\gb^{-1}J_{\chi'}, & P(v,w)&=-2\ell(\chi' vw),\label{l:e:M}\\
 M'&=\gb^{-1}J_{\chi'\alpha}, & P'(v,w)&=-2\ell(\chi'\alpha vw).\label{l:e:Mp}
\end{align}
The forms $P$ and $P'$ are then integral, and all of their entries are even, because
$\chi' M^2=\chi'\alpha(M')^2=\gb^{-2}\subset\gq^{-1}$.
Moreover, we have
\begin{equation}\label{l:e:dual}
 \det P=\det P'=8a_0,\qquad
 M^\vee=\tfrac12\gr^{-1}M,\qquad
 (M')^\vee=\tfrac12\gr^{-1}M'.
\end{equation}
To verify the formula for the determinant, we note that the form $-2G_\ell$ has determinant $8a$ and that $\Nm(\chi')(\Nm J_{\chi'})^2=1$. The formulas for the dual lattices follow directly from the definition of $\gq$.

In order to retain the element $\alpha$ in this construction, we give $M\oplus M'$ the form $P\perp(-P')$, and we define
\begin{equation}\label{l:e:B}
                        B(v,w)=(\alpha w,v).
\end{equation}
Since $M'=J_\alpha M$ and $(\alpha)=\gj^2$ with $\gj$ integral, the operator $B$ preserves $M\oplus M'$. It is skew for this pairing, and its square is multiplication by $\alpha$ on each summand.

We note that the second mark $y'$ may cease to be primitive upon enlargement. We therefore use, as our first basis vector, the primitive vector $l$ of $M$ lying on the same ray. Thus
\begin{equation}\label{l:e:y}
                 y'=q l,\qquad l\text{ primitive in } M,\quad q>0.
\end{equation}
Since $\Q l\cap M=\Z l$ and $\Q l\cap J_{\chi'}=\Z y'$, the integer $q$ is the order of $l$ in $M/J_{\chi'}$, and so $q\mid b$. Conversely, given any primitive vector $l$ in $M$, the order $q$ of its image in $M/J_{\chi'}$ satisfies $\Q l\cap J_{\chi'}=\Z ql$, and hence $y'=ql$ is primitive in $J_{\chi'}$. The same argument applies locally, where $q$ is determined up to a unit.

\subsection{The norm lattice and a local square}

Let $E=K\otimes\Qp$ and $O=\OO\otimes\Zp$. We write
\[
                   \alpha=\chi_p y_p^2,\qquad y_p O=\gj_p ,
\]
so that $y_p$ is primitive in $O$, and $\chi_p$ is a unit representing an unramified squareclass of square norm. On each field factor at $2$, a representative of such a class can be taken to be either $1$ or $1+4t$, where the residue of $t$ has absolute trace one; this follows by considering the unramified polynomial $X^2-X-t$. At an odd prime, we may use $1$ or any nonsquare unit on the factor.

If $E=\prod_i E_i$ has $j$ field factors, with ramification indices $e_i$, then there are $2^{j-1}$ unramified squareclasses of square norm. More precisely, if we write $\epsilon_i=1$ for the nonsquare class and $\epsilon_i=0$ for the square class on $E_i$, then the norm condition is
\begin{equation}\label{l:e:norm}
                             \sum_i e_i\epsilon_i=0\pmod2.
\end{equation}
For odd $p$, this is the residue field norm criterion. At $2$, we use the congruence
$\Nm(1+4t)\equiv1+4\Tr(t)\bmod8$, together with the trace of multiplication modulo $2$ on the successive residue field quotients. The count now follows, since at least one $e_i$ is odd.

We now seek an even unimodular lattice containing $M\oplus M'$ on which $B$ still acts. Since $B^2=\alpha$, it is natural to regard $B$ as multiplication by a square root of $\alpha$. Accordingly, we set
\[
     K'=K[t]/(t^2-\alpha),\qquad \Lambda_{\chi'}=M\OO_{K'},\qquad
     Q_{\chi'}(u)=-\ell(\chi' u\bar u),
\]
where $\OO_{K'}$ denotes the maximal order of $K'$ and the bar denotes the involution sending $t$ to $-t$. These definitions apply equally to local cubic \'etale algebras, and we note that $K'$ may be split. Under the identification $(v,w)\mapsto v+tw$, the polar form of $Q_{\chi'}$ is $P\perp(-P')$, and the operator $B$ is multiplication by $t$. Thus $\Lambda_{\chi'}$ supplies a first enlargement of $M\oplus M'$. The following lemma is the key to the further enlargement at the primes dividing $a_0$.

\begin{lemma}\label{l:l:res}
If $p\mid a_0$, then the unit $\chi_p$ is a square on the field factor of $E$ corresponding to $\gp$.
\end{lemma}
\begin{proof}
Let $k=\ord_\gp\gq=\ordp a$, which is odd since $p\mid a_0$. We show that if $\gp$ were inert in $K'$, then $\Lambda_{\chi'}$ would be a maximal integral lattice of nonunit discriminant in a split quadratic space, which is impossible. Since $K'/K$ is unramified, this implies that $\gp$ splits in $K'$; in other words, $\alpha$, and hence $\chi_p$, is a square on the factor at $\gp$.

We first show that the form $Q_{\chi'}$ is split over $\Qp$. Suppose first that $\chi'=1$. Under the identification $u=v+tw$, we have $Q_1(u)=-\ell(v^2)+\ell(\alpha w^2)$. The ternary forms $\ell(v^2)$ and $\ell(\alpha w^2)$ are nonsingular, and both vanish at $1$ because $\ell(1)=\ell(\alpha)=0$. Now an isotropic nonsingular ternary form is the orthogonal sum of a hyperbolic plane and a line, and is therefore determined up to isometry by its determinant. Since the determinants of our two forms differ by the square $\Nm(\alpha)$, the two forms are isometric, and so $Q_1$ is split.

In general, $\chi'$ is locally a norm from $K'$, because its valuations are even and $K'/K$ is unramified; indeed, the norm is onto on residue units, and it induces the surjective residue trace on the successive quotients of principal units, even at $2$. If $w_0\in K'\otimes\Qp$ has norm $\chi'$, then $Q_{\chi'}(u)=Q_1(w_0u)$, and therefore $Q_{\chi'}$ is split as well.

We next determine the dual of $\Lambda_{\chi'}$. The form $Q_{\chi'}$ is integral on $\Lambda_{\chi'}$, since for $u\in M\OO_{K'}$ we have $u\bar u\in M^2$ and $\chi' M^2=\gb^{-2}\subset\gq^{-1}$. Its polar pairing is $-\ell(\chi'\Tr_{K'/K}(u\bar v))$, and the relative trace pairing on $\OO_{K'}$ is perfect at all finite primes because $K'/K$ is unramified. It follows that $v$ lies in the dual lattice precisely when $\chi'\Tr_{K'/K}(\bar v\,M\OO_{K'})\subset\gq^{-1}$, that is, when $v\in(\chi')^{-1}\gq^{-1}M^{-1}\OO_{K'}$. Since $(\chi')^{-1}M^{-1}=\gb^2M$ and $\gq=\gb^2\gr$, we obtain
\begin{equation}\label{l:e:normdual}
     \Lambda_{\chi'}^\vee
       =(\chi')^{-1}\gq^{-1}M^{-1}\OO_{K'}=\gr^{-1}\Lambda_{\chi'} .
\end{equation}

By \eqref{l:e:normdual}, we may identify the $p$-part of $\Lambda_{\chi'}^\vee/\Lambda_{\chi'}$ with $\OO_{K'}/\gp\OO_{K'}$, which is a plane over $\mathbb F_p$. We claim that the induced quadratic form, which takes values in $p^{-1}\Zp/\Zp$, is a nonzero multiple of the residue norm. To see this, let $g$ be a generator of $M$ at $\gp$, and let $\pi$ be a uniformizer. Then the value of the form on $gu/\pi$ is $-\ell(\chi' g^2\pi^{-2}u\bar u)\bmod\Zp$.
The coefficient $\chi' g^2\pi^{-2}$ has valuation $-(k-1)-2=-k-1$ at $\gp$. Thus, by the definition of $\gq^{-1}$, the functional in the norm variable $u\bar u$ vanishes modulo $\Zp$ on $\gp$ but not on the local ring, which proves the claim. We note that this calculation is valid also at $2$.

Suppose now that $\gp$ were inert in $K'$. Then the residue norm would be anisotropic. Every lattice containing $\Lambda_{\chi'}$ on which $Q_{\chi'}$ is integral lies in the polar dual, and its image in the discriminant group is isotropic. Hence $\Lambda_{\chi'}$ would be maximal at $p$ among the lattices on which $Q_{\chi'}$ is integral. However, every such maximal lattice in a split space is an orthogonal sum of integral hyperbolic planes. To see this, we take a primitive lattice vector $e$ on an isotropic line. Some lattice vector $f$ pairs to one with $e$, since otherwise we could adjoin $e/p$ to the lattice. Replacing $f$ by $f-Q_{\chi'}(f)e$, we split off an integral hyperbolic plane, and we may then proceed by induction on its orthogonal complement, which is again maximal in a split space. In particular, a maximal lattice is unimodular, which contradicts \eqref{l:e:normdual}.
\end{proof}

\subsection{The graph in the discriminant groups}\label{l:s:glue}

By Lemma~\ref{l:l:res}, the residue form at each prime $p\mid a_0$ is a multiple of the hyperbolic form $x_1x_2$. Its two isotropic lines correspond to the two primes $\mathfrak P_\gp$ of $K'$ lying above $\gp$. For a choice $f$ of one of these primes at each $p\mid a_0$, we define
\[
                 U_f=\mathfrak s^{-1}\Lambda_{\chi'},\qquad
                 \mathfrak s=\prod_{\gp\mid\gr}\mathfrak P_{\gp}.
\]
In order to describe these $2^{\omega(a_0)}$ lattices locally, we choose at each prime $p$ a generator $\lambda$ of $J_{\alpha,p}$ such that
\begin{equation}\label{l:e:lambda}
 k=\alpha\lambda^2\equiv1\pmod{4O},
 \qquad k=1\text{ on the factor at $\gp$ if $p\mid a_0$}.
\end{equation}
The first condition can be satisfied because the squareclass of $\alpha$ is unramified, and the second by Lemma~\ref{l:l:res}. At the distinguished factor we then have $(\lambda t)^2=1$, and we choose the sign of $\lambda$ so that $\lambda t=1$ on the side of $\mathfrak P_\gp$. The lattices $U_f$ may now be described as follows.

\begin{prop}\label{l:p:glue}
The lattices $U_f$ have the following properties.
\begin{enumerate}
\item Each $U_f$ is an even unimodular lattice containing $\Lambda_{\chi'}$ with index $a_0$. It is preserved by $B$, is split over every $\Zp$, and is isometric to the split lattice $U$.
\item In the coordinates $v+\lambda t w$ the lattice $U_f$ is given locally by
\begin{equation}\label{l:e:normgraph}
             v,w\in\tfrac12\gr_p^{-1}M_p,\qquad w-v\in M_p .
\end{equation}
\item The lattices $M$ and $M'$ are primitive orthogonal complements in $U_f$, and $U_f$ is the inverse image of the graph of the isometries
\[
 f_p:M_p^\vee/M_p\longrightarrow(M'_p)^\vee/M'_p,\qquad
                        v\longmapsto\lambda v ,
\]
for the quadratic forms $P/2$ and $P'/2$.
\item At odd $p$ the maps $f_p$ exhaust the isometries of these groups. The map $f_2$ does not depend on the choice of $\lambda$ on the factors away from $\gr$. If $2\mid a_0$, the two choices of sign at the remaining factor give distinct graphs.
\end{enumerate}
\end{prop}
\begin{proof}
To prove (i), we note that the lattice $\Lambda_{\chi'}$ has index $a_0$ in $U_f$, and that its discriminant group has order $a_0^2$ by \eqref{l:e:normdual}. Since $U_f$ is the inverse image of an isotropic line at each $p\mid a_0$, the form $Q_{\chi'}$ is integral on it. Therefore $U_f$ is even unimodular, and it is split over every $\Zp$ by the last paragraph of the preceding proof. Moreover, $U_f$ is an $\OO_{K'}$-module, and $t$ is integral because $(\alpha)=\gj^2$; hence $B$ preserves $U_f$. The real signature of $U_f$ is $(3,3)$, since $\alpha$ is positive at each real place and is hence a square in $K_\R$. We conclude that $U_f$ is isometric to $U$, by the uniqueness of the indefinite even unimodular lattice of this signature.

For (ii), we observe that the element $(1+\lambda t)/2$ satisfies the equation $X^2-X+(1-k)/4=0$, which has unit discriminant $k$, and hence that it generates the relative maximal order. Away from $\gr$, the elements of $U_f=M\OO_{K'}$ are therefore those of the form $v_0+w_0(1+\lambda t)/2$ with $v_0,w_0\in M_p$; that is, $v=v_0+w_0/2$ and $w=w_0/2$. This gives the stated formula there. At the distinguished factor, the two coordinates are $v+w$ and $v-w$, which must lie in $\gp^{-1}M_{\gp}$ and $M_{\gp}$, respectively. This condition is equivalent to \eqref{l:e:normgraph}, also at $2$: indeed, if $v,w\in\tfrac12\gp^{-1}M_\gp$ and $w-v\in M_\gp$, then $v+w=2v+(w-v)\in\gp^{-1}M_\gp$, and the converse is clear.

For (iii), we note that in the two copies of $K\otimes\Qp$ the coordinates are $v$ and $\lambda w$. Since $M'_p=\lambda M_p$, the two projections in \eqref{l:e:normgraph} have images $M_p^\vee$ and $(M'_p)^\vee$ by \eqref{l:e:dual}, and kernels $M'_p$ and $M_p$, respectively. It follows that $M$ and $M'$ are primitive orthogonal complements, and that $U_f$ is the inverse image of the graph of $f_p$. The map $f_p$ is an isometry because $Q_{\chi'}$ is integral on $U_f$.

Finally, we prove (iv). At an odd prime $p$, the groups in question have order $p$ or one. When the order is $p$, there are exactly two isometries, and these correspond to the two choices of $\mathfrak P_\gp$. Now let $p=2$. On the factors away from $\gr$, the ratio $u$ of two choices of $\lambda$ satisfies $u^2\equiv1\bmod 4O$, and we claim that $u\equiv1\bmod 2O$. Indeed, on any factor where $v(u-1)<v(2)$, we would have $v(u+1)=v(u-1)$ and hence $v(u^2-1)<v(4)$, a contradiction. On those factors we have $M_2^\vee=\tfrac12 M_2$, so that multiplication by $\lambda(u-1)$ carries $M_2^\vee$ into $M'_2$, and the map $f_2$ is unchanged. If $2\mid a_0$, then at the remaining factor the condition $\alpha\lambda^2=1$ leaves just the two choices of sign. These give distinct graphs, since they correspond to the two distinct isotropic lines at $\gp$.
\end{proof}

At the prime $2$, we count only the maps arising from \eqref{l:e:lambda}.

\section{Three alternating forms and a symmetric form}\label{l:s:spin}

A basis $L$ of $M$ beginning with $l$ now gives three alternating forms in four variables. In this section, we show how to record the operator $B$ as well. We prove that, over $\Q$, a single symmetric form $S$, determined up to translation along a line, suffices for this purpose. The integrality of $S$ then accounts for the factors $d_p$ in Theorem~\ref{l:t:orbits}, whose proof we complete in \S\ref{l:s:reverse}.

\subsection{An exterior-square identity}

We write $12,13,14,23,24,34$ for the standard basis of $U$. The matrix $J$ of the pairing on $U$ is then antidiagonal, with entries $1,-1,1,1,-1,1$. For $v\in U$, we set $*v=Jv$, and we identify $v$ with the alternating matrix of order four whose entries above the diagonal are the coordinates of $v$. Given a basis $L$ of $M$ in $U$, we define
\begin{align*}
 A&=(*L_1)L_2(*L_3)-(*L_3)L_2(*L_1),\\
 D&=L_1(*L_2)L_3-L_3(*L_2)L_1,\qquad
 P=(\la L_i,L_j\ra),\qquad \Pi=\det P .
\end{align*}
Both $A$ and $D$ are alternating trilinear functions of $L_1,L_2,L_3$ with values in the symmetric matrices. For an endomorphism $T$, we write $T^{(2)}(v\wedge w)=Tv\wedge w+v\wedge Tw$. Finally, for a symmetric matrix $S$, we set
\begin{equation}\label{l:e:spin}
 T=SA/4,\qquad t=\Tr(T)/2,\qquad
 T_0=T-(t/2)I,\qquad B=T^{(2)}-tI=T_0^{(2)}.
\end{equation}
We then have the following identity.

\begin{prop}\label{l:p:spin}
For any three alternating forms $L_1,L_2,L_3$, we have
\[
                 AD=(\Pi/2)I,\qquad
                 \det A=\det D=(\Pi/2)^2 .
\]
If $\Pi\ne0$, then \eqref{l:e:spin} induces an isomorphism over $\Q$ of $\Sym^2\Q^4/\Q D$ with the space of skew operators on $U_\Q$ interchanging $M_\Q$ and $M'_\Q$.
\end{prop}
\begin{proof}
Under an element $g\in\SL_4$, the two matrices $D,A$ transform by $D\mapsto gDg^t$ and $A\mapsto g^{-t}Ag^{-1}$, while a change of basis of the three-space multiplies both by its determinant. Over $\C$, the exterior square maps $\SL_4$ onto $\SO_6$, since its differential is injective and the dimensions agree. By Witt's extension theorem and a change of basis, we may therefore assume that
\begin{equation}\label{l:e:base}
              L=(12+34,13-24,14+23),\qquad P=A=D=2I
\end{equation}
with the identity of the appropriate order in each position. This proves the identities for $A$ and $D$ when $\Pi\ne0$, and hence everywhere by polynomial continuation.

We turn to the second assertion. The group $\SO_4(\C)$ preserves the three-space displayed in \eqref{l:e:base} and has determinant one on it. Hence, on a dense open set, we may take $S$ to be diagonal. For such $S$, the formula for $B$ shows that $B$ interchanges this three-space with the space spanned by
\[
                        12-34,\quad 13+24,\quad 14-23 .
\]
This gives the interchange for every $S$, again by polynomial continuation. Injectivity on traceless matrices shows that the kernel consists of those $S$ for which $SA$ is scalar, that is, of the line $\Q D$. Finally, both spaces in the assertion have dimension nine, since a skew operator interchanging the two summands is determined by an arbitrary map from the first to the second.
\end{proof}

In particular, suppose that we are given the operator $B$ of \eqref{l:e:B} on $U_f$, together with an integral isometry $F:U_f\to U$. Since $\Pi=8a_0$, the possible $S$ then have the form
\begin{equation}\label{l:e:S}
                        S=(T_0+\lambda_0 I)D/a_0 ,
\end{equation}
where $T_0^{(2)}=FBF^{-1}$ and $\lambda_0$ is a scalar.

\subsection{The line of translations}

We first observe that all the entries of the matrices $A$ and $D$ are even. Indeed, for alternating matrices $v,w$, the identity $v(*w)+w(*v)=-\la v,w\ra I$ gives
\[
 D\equiv\la L_1,L_2\ra L_3+
          \la L_2,L_3\ra L_1+\la L_3,L_1\ra L_2\pmod2 .
\]
The right side vanishes by \eqref{l:e:M}, and the same argument applies to $A$. Since
\[
             (A/2)(D/2)=a_0 I,\qquad \det(D/2)=a_0^2 ,
\]
it follows that both $D/2$ and $A/2$ are primitive, because $a_0$ is squarefree. Hence the integral points on the line \eqref{l:e:S}, if there are any, form a translate of $\Z(D/2)$, and they give exactly two classes modulo $\Z D$.

We next examine the integrality of $S$. Since $B$ is integral, the matrix $T_0$ has integral off-diagonal entries, and the sum of any two different diagonal entries of $T_0$ is integral; this follows by applying $T_0^{(2)}$ to the coordinate two-vectors. In particular, $2T_0$ is integral and the diagonal entries of $T_0$ all have the same fractional part, so that we can choose $\lambda_0\in\frac12\Z$ for which $T_0+\lambda_0 I$ is integral. Formula \eqref{l:e:S} then gives a matrix $S$ that is integral at $2$, since $2\mid D$ and $4\nmid a_0$. At an odd prime $p\nmid a_0$, there is likewise no obstruction.

\subsection{The sign at an odd prime dividing \texorpdfstring{$a_0$}{a0}}

The remaining question, at an odd prime $p\mid a_0$, is whether we can make $(T_0+\lambda_0I)D$ vanish modulo $p$. To answer it, we compute all determinants of $F$ relative to the same ordered basis of $K\oplus K$ in \eqref{l:e:B}, and we prescribe one of the two possible signs. Either sign is possible for each gluing, as one sees by composing with a reflection on $U$.

\begin{prop}\label{l:p:sign}
For either prescribed determinant and each odd $p\mid a_0$, exactly $d_p$ of the two gluings admit an integral $S$ in \eqref{l:e:S} over $\Zp$.
\end{prop}
\begin{proof}
We reduce modulo $p$. The image of $M$ in $U/pU$ has a one-dimensional radical, generated by a vector $v$, because $M$ is primitive and $p$ exactly divides $\Pi$. The images of $M$ and $M'$ meet precisely in this radical, and together they span $v^\perp$. The vector $v$ is decomposable, since its exterior square is zero; we denote the corresponding two-plane in the four-space by $V$. We claim that
\begin{equation}\label{l:e:im}
                          \operatorname{im}D=V .
\end{equation}
To see this, we take coordinates of determinant one in which $v$ is a multiple of $12$, and we use $v$ as the first vector of a new basis of the three-space. The other two basis vectors then have zero $34$ coordinate, and the expression for $A$ shows that $A$ kills the first two coordinate vectors. Both $A$ and $D$ have rank two, since their elementary divisors divide $a_0$ locally and their determinants have valuation two. This proves \eqref{l:e:im}.

The action of $B$ preserves the line of $v$, and so $T_0$ preserves $V$. On the quotient
\[
                    v^\perp/\la v\ra\simeq V\otimes(\F_p^4/V)
\]
the action of $B$ has the form $X\otimes I+I\otimes Y$, where $X,Y$ are the traceless parts of the actions induced by $T_0$ on the two factors. Moreover, we have $B^2=uI$ on this quotient. To see this, we use the inclusion $\omega\in a\gq_p^{-1}\subset p\gr_p^{-1}$.
On the distinguished component, this inclusion follows from the inequality
$\ord_\gp(a)-\ordp a\ge \ord_\gp(p)-1$, and on all other components it is immediate. Thus $\omega M_p\subset pM_p^\vee$, and likewise for $M'_p$, by \eqref{l:e:dual}. Hence multiplication by $\omega$ carries both reduced spaces into their common radical, as required.

Since the square of a traceless matrix of order two is scalar, it follows that $X\otimes Y$ is scalar. Its partial trace is zero, and therefore $X=0$ or $Y=0$. By \eqref{l:e:im}, the condition for an integral lift \eqref{l:e:S} to exist is that $X=0$, since this is precisely the condition that $T_0$ be scalar on $V$.

We now compare the two gluings. Replacing $f_p$ by $-f_p$ interchanges the two factors. Indeed, the map $(v_1,v_2)\mapsto(v_1,-v_2)$ is an isometry of the two local glued lattices, of determinant $-1$, which takes $B$ to $-B$. After embedding with the prescribed determinant, we therefore obtain an isometry of $U_{\Zp}$ of determinant $-1$. Such an isometry, upon reduction, interchanges the two factors in the displayed quotient, whereas an isometry of determinant one preserves them. For the latter assertion, one may lift over $\overline{\F}_p$ to $\SL_4$ by the exterior-square map, as in Proposition~\ref{l:p:spin}. For the former, one can use transposition on the space of matrices of order two with the determinant form, extended by the identity on a hyperbolic plane containing $v$.

We conclude that exactly one of the two signs works, unless $B$ acts as zero on the quotient. Upon identifying $M'_p=\lambda M_p$, the two maps between the summands are multiplication by $\lambda^{-1}$ and by $k\lambda^{-1}$, where $k$ is the unit of \eqref{l:e:lambda}. Their reductions into the quotients by the radicals vanish precisely when $\gj_p=\lambda^{-1}O\subset p\gp^{-1}$,
and in that case both signs work. This proves \eqref{l:e:dp} at $p$.
\end{proof}

For either determinant of $F$, we may thus choose the signs independently at every prime in accordance with Proposition~\ref{l:p:sign}. Once the signs have been chosen, we take any global integral isometry $F$ having that determinant. The same local conditions then hold, since a change by an isometry of determinant one preserves the factors in the proof. We fix the fractional part of $\lambda_0\in\tfrac12\Z$ so that $T=T_0+\lambda_0 I$ is integral. By the Chinese remainder theorem, we may then adjust the integer part of $\lambda_0$ so as to meet the scalar congruences at the odd primes dividing $a_0$. This makes the matrix $S$ in \eqref{l:e:S} integral as well.

\subsection{Projection along the first mark}
\label{l:s:projection}

In \S\ref{m:s:binary}, we project the lattice $\sqrt\chi\,J_\chi$ along the first mark $\widetilde z=\sqrt\chi\,y$. We now show how $S$ gives two explicit vectors in this projection. Since $J_\alpha=y^{-1}J_\chi$, we have $\widetilde z J_\alpha=\sqrt\chi\,J_\chi$. We set
\[
 n=e_3(T_0),\qquad \widetilde z^\#=n/\widetilde z,\qquad
 \mu=\tfrac12\Tr(T^2)-t^2 ,
\]
where $e_3$ denotes the third elementary symmetric function. Since the eigenvalues $v_i$ of $T_0$ sum to zero, we have
\[
 e_3(T_0)=(v_1+v_2)(v_1+v_3)(v_1+v_4).
\]
Now the eigenvalues of $B$ are the six pairwise sums $v_i+v_j$, the sums for complementary pairs being negatives of one another. By \eqref{l:e:B}, the squares of the three displayed factors are therefore the conjugates of $\alpha$. In particular, we have $n^2=\Nm(\alpha)$, and $n$ is a signed integer. Since $\Nm\gj=|n|$, we have $n\in\gj$, and hence $\widetilde z^\#\in\sqrt\chi\,J_\chi$. We also have
\begin{equation}\label{d:disc}
                  \disc\det(ZI-\alpha)=\disc\det(ZI-T).
\end{equation}
To see this, we note that $(v_1+v_i)^2-(v_1+v_j)^2=(v_i-v_j)(v_1-v_k)$ for $\{i,j,k\}=\{2,3,4\}$. Squaring and multiplying, we obtain all six squared differences for $T_0$, and these are unchanged by the scalar shift to $T$.

\begin{prop}\label{l:p:binary}
Let $t=\Tr(T)/2$ be as in \eqref{l:e:spin}. Then $t$ is an integer, and the images of
\begin{equation}\label{l:e:binary}
                   \widetilde z^\#,\qquad (\widetilde z^3+t \widetilde z^\#)/a_0
\end{equation}
modulo $\R\widetilde z$ generate a sublattice of index $m^3b^2$ in the projection of $\sqrt\chi\,J_\chi$. In particular, they form a basis if $m=b=1$. Here the sign of $n=e_3(T_0)$ is essential.
\end{prop}

\begin{proof}
By the construction of \eqref{l:e:S}, there is a lift for which $T$ is integral. For fixed $L$ and $B$, the other integral lifts change $T$ by a multiple of $(a_0/2) I$; they therefore change $t$ by a multiple of $a_0$ and leave $T_0$ fixed. We may thus assume that $T$ is integral. Then $tI=T^{(2)}-B$ is integral by \eqref{l:e:spin}, and so is $\mu=t^2-e_2(T)$. We claim that
\begin{equation}\label{l:e:cong}
             \alpha-(\mu+t^2)+tn/\alpha\ \in\ a_0 J_\alpha .
\end{equation}

In order to prove this congruence simultaneously at all primes, we use the identity
\begin{equation}\label{l:e:poly}
 B^3-(\mu+t^2)B+tnB^{-1}
            =2(\adj T)^{(2)}-e_3(T)I .
\end{equation}
To verify this identity, we may diagonalize $T$, by \eqref{d:disc}. Let $s,u$ denote the sum and product of two of its eigenvalues, and let $s',u'$ denote those of the complementary pair. On the corresponding two-vector, $B$ acts by $d=s-t$. We have
\[
             d^2-\mu=u+u',\qquad n/d=u'-u+td,
\]
where the second equality is obtained by multiplying the other two factors in the formula for $n$. Thus the left side of \eqref{l:e:poly} acts by $su'-s'u=2su'-e_3(T)$, as does the right side.

We now show that the right side of \eqref{l:e:poly} is divisible by $a_0$. At an odd prime $p\mid a_0$, the matrix $T=SA/4$ has rank at most two modulo $p$, by \eqref{l:e:im} and the identity $AD=4a_0I$, and so both terms on the right vanish modulo $p$. If $2\mid a_0$, then the characteristic polynomial of $T$ has even discriminant by \eqref{d:disc}, since $[\OO:\Z[\alpha]]=m^3a$. Its derivative modulo two is the constant $e_3(T)$, as $\Tr T=2t$, and this constant must therefore vanish. Hence the right side of \eqref{l:e:poly} is divisible by $a_0$, as claimed. By \eqref{l:e:B}, the left side carries $M$ into $a_0M'$ by multiplication by $\alpha-(\mu+t^2)+tn/\alpha$; here we use the primitivity of $M'$. Since $M'=J_\alpha M$, this proves \eqref{l:e:cong}.

Finally, the vector $\widetilde z$ is primitive in $\sqrt\chi\,J_\chi$, and the absolute determinant of the embeddings of $\widetilde z,\widetilde z^\#,\widetilde z^3$ is equal to the absolute Vandermonde determinant of the three conjugates of $\alpha$, namely $m^3a\sqrt{D_K}$. On the other hand, the covolume of $\sqrt\chi\,J_\chi$ in our archimedean measure is $\sqrt{D_K}$. Multiplying \eqref{l:e:cong} by $\widetilde z/a_0$ gives the required membership modulo $\R \widetilde z$, and dividing the determinant by $a_0$ gives the index $m^3a/a_0=m^3 b^2$.
\end{proof}

\subsection{The converse and the multiplicity}\label{l:s:reverse}

We now determine which integral quadruples $(L_1,L_2,L_3,S)$ arise from marked pairs. Given $L\in U^3$ and $S\in\Sym^2\Z^4$, we set $M=\sum_i\Z L_i$ and $M'=M_\Q^\perp\cap U$, and we form $P,\Pi,B$ as in \eqref{l:e:spin} and the display preceding it. The conditions are then as follows.
\begin{enumerate}
\item The lattice $M$ is primitive of rank three, and $\Pi>0$. The operator $B$ is integral, and $\alpha=B^2|_{M_\Q}$ has irreducible cubic characteristic polynomial. We set $K=\Q[\alpha]$, and we let $\OO$ be its maximal order. We require that $\alpha$ give an ordinary unramified squareclass and that $\gj=\sqrt{(\alpha)}$ be primitive, that is, $\gj\not\subset p\OO$ at every $p$.
\item We compute $m,a,b,a_0,\ell,\gb,\gr$ as in Section~\ref{l:s:tern}, and we require that $\Pi=8a_0$. We identify $M_\Q$ with $K$ as a one-dimensional $K$-space. The element $\chi'\in K^\times$ defined by $P(v,w)=-2\ell(\chi' vw)$
must then represent an ordinary unramified squareclass. Here the self-adjointness of $\alpha$ gives $P(v,w)=P(1,vw)$ in this coordinate, and the nondegeneracy of $\ell(vw)$ gives a unique $\chi'$. We identify the second rational space with $K$ by making $B:M_\Q\to M'_\Q$ the identity in this coordinate, and we require the two lattice equalities \eqref{l:e:M} and \eqref{l:e:Mp}. The negative Gram pairing on the second space is then $P'$ as in \eqref{l:e:Mp}, by skew symmetry.
\item At $2$, we require the gluing to be the graph \eqref{l:e:normgraph} for some $\lambda$ satisfying \eqref{l:e:lambda}. At each odd prime, the gluing is automatically of this form. Indeed, unimodularity and primitivity identify the overlattice with the graph of some isometry of the finite quadratic modules, and the list at odd primes is complete.
\end{enumerate}
To justify the assertion about graphs in (iii), we note that restriction of linear functionals to $M$ maps $U$ onto $M^\vee$, by primitivity and unimodularity, and that its kernel is $M'$. Restriction to the other summand then gives the asserted isomorphism, and the discriminant quadratic forms are preserved by evenness.

We recover the mark $y'$ from $l=L_1$ by \eqref{l:e:y}. The element $\alpha$ itself can represent $\chi$, with its marked vector $1\in J_\alpha$. All choices of $K$-coordinate give equivalent data. Finally, independence of the two characters is exactly the further condition that none of $\chi',\alpha,\chi'\alpha$ be a square in $K$.

For the local conditions, we use the corresponding cubic \'etale algebra over $\Qp$ and its maximal order, and we compute the valuations of $m,a,b,a_0$ locally. The normalization of the primitive functional must be made explicit for an isolated local point. We set $a_0=\Pi/8$, checking its valuation; we fix any local choices of $m,b$ of the prescribed valuations; and we normalize $\ell$ by
\begin{equation}\label{l:e:ellloc}
                   \ell\big((\alpha/m)^2\big)=b^2a_0 .
\end{equation}
Changing either local choice scales $\ell$ by a unit square, which changes neither the class nor any of the lattice conditions, upon changing the coordinate by the appropriate unit. We also require that the two unramified local classes have square norm. On the open set where $\Pi\Nm(\alpha)\disc\det(ZI-\alpha)\ne0$, these conditions are locally constant. Lemma~\ref{f:precision} below bounds the precision that they require in terms of the valuation of this product, uniformly in $p$.

It remains to determine when two choices give the same orbit. Let $\GG_1=\SO(U)$, and let $\Hm\subset\SL_3$ be the subgroup fixing the first basis vector. A change of basis $L\mapsto Lh$, with $h\in\Hm(\Z)$, leaves $S$ fixed. The action of $\GG_1(\Z)$ is given by
\begin{equation}\label{l:e:G}
        L\longmapsto c(\Wdg^2 g)L,\qquad S\longmapsto c gSg^t ,
                     \qquad c^2\det g=1 ,
\end{equation}
where $g\in\SL_4(\Z)$ and $c=\pm1$. Over $\Zp$, the same formula holds with $g\in\GL_4(\Zp)$ and $c\in\Zp^\times$. To see this, we note that over an algebraic closure the lift to $\SL_4$ is unique up to sign, so that it gives a projective matrix over the ground field. Choosing a rational representative and using the isometry condition, we obtain \eqref{l:e:G}. At any finite prime, preservation of the lattice forces the four elementary divisor valuations of $g$ to be equal, as the sums of any two of them are equal. After rescaling, we obtain the integral representatives just stated, and the action on $S$ is independent of this rescaling. Formula \eqref{l:e:G} transforms $D$ in the same way as $S$, and the action on $B$ is by conjugation. Finally, the translation $S\mapsto S+rD$ for $r\in\Z$ leaves $B$ fixed.

We are now in a position to prove Theorem~\ref{l:t:orbits}.

\begin{proof}[Proof of Theorem~$\ref{l:t:orbits}$]
We fix the marked data, choosing a representative of $\chi'$ and one of the signs of $y'$. In the model given by \eqref{l:e:M} and \eqref{l:e:Mp}, the primitive vector is $l=y'/q$. For each gluing and each embedding $F:U_f\to U$, we take a basis of $F(M)$ starting with $F(l)$. There are two orientations of such bases modulo $\Hm(\Z)$. For each choice of the determinant of $F$, Proposition~\ref{l:p:sign} and the construction at $2$ leave precisely $\prod_p d_p$ gluings. For a fixed gluing and determinant, all such $F$ are equivalent under $\GG_1(\Z)$. Finally, there are two classes of $S$ modulo $\Z D$. Hence the number of possibilities is at most $2\cdot2\cdot2\prod_p d_p$.

We claim that there are no further identifications. Indeed, in recovering the original model, the restriction of $F$ to its first summand is a $K$-linear isometry, and any two such choices differ by a scalar of square one. The specified sign of $y'$ fixes this scalar, by the condition $F(l)=L_1$. The restriction to the second summand is then fixed by $B$, since $B$ maps one rational summand onto the other. In this way we recover the gluing, the determinant of the embedding, and the relative orientation of the basis. An equivalence fixing them and the vectors $L_i$ fixes both rational summands pointwise, and is therefore the identity on $U$. In particular, it cannot identify the two classes of $S$ modulo $\Z D$. This proves \eqref{l:e:mult}.
\end{proof}

For the sieve, it would be inconvenient to reconstruct both ideals at every prime. We give instead a sufficient condition that involves only two polynomials in the entries of $L,S$. We set
\begin{equation}\label{l:e:polys}
  A_1=\Pi/2,\qquad R_{ij}=\tfrac12(*L_i)^t(\Wdg^2 S)(*L_j),
 \quad f(s,v)=\tfrac12\det(sP+vR),\quad \Delta=\disc f ,
\end{equation}
where the star vectors are regarded as columns of length six. We then have
\begin{equation}\label{l:e:raw}
     16\alpha=16\mu I+4 A_1 P^{-1}R,\qquad
     \disc\det(ZI-16\alpha)=4^6 A_1^2\Delta .
\end{equation}
The first identity follows as in Proposition~\ref{l:p:spin}, by reducing to \eqref{l:e:base} with $S$ diagonal. Indeed, in the first coordinate for $S=\diag(s_i)$, the two sides are both equal to $(s_1+s_2-s_3-s_4)^2$, since $16\mu=2\sum_i s_i^2-(\sum_i s_i)^2$ and $2R_{11}=s_1s_2+s_3s_4$. The second identity follows by taking the discriminant of the characteristic polynomial of $A_1P^{-1}R$. In particular, on the integral orbits we have
\begin{equation}\label{l:e:discriminant}
                      \Delta=256\,m^6 b^4\,\disc K .
\end{equation}

\begin{lemma}\label{l:l:good}
At an odd prime $p$, the conditions
\[
                   p^2\nmid A_1,\qquad p^2\nmid\Delta
\]
suffice for the local conditions, provided that the cubic characteristic polynomial of $\alpha$ is separable with nonzero constant term. They imply that $p\nmid mb$. Moreover, if $p$ does not divide both $A_1$ and $n=e_3(T_0)$ in $\Zp$, then $d_p=1$.
\end{lemma}
\begin{proof}
The lattice $M_p$ must be primitive, because a saturation index would have its square dividing $\Pi$. The operator $B$ is integral. We set $\omega_1=A_1P^{-1}R$, and we write $f=A_1s^3+h_1s^2v+c_1sv^2+d_1v^3$. By \eqref{l:e:table}, the basis
\[
            1,\qquad \omega_1,\qquad
            \theta_1=(\omega_1^2-h_1\omega_1+A_1c_1)/A_1
\]
gives a cubic order $O$, whose discriminant is $\Delta$. This order is therefore maximal locally. The first identity of \eqref{l:e:raw} shows that $m$ is a unit and that $\ordp a=\ordp A_1\le1$. In particular, $b$ is a unit, and we may take the local choices $m=b=1$. Since $\alpha=\mu+\omega_1/4$ and $a_0=A_1/4$, the normalization \eqref{l:e:ellloc} gives $\ell(\theta_1)=4$.

The actions of $\omega_1,\theta_1$ on $M_p$ are $(\adj P)R/2$ and $(\adj R)P/2$, respectively; the latter identity follows by polynomial continuation from the equality $\omega_1\theta_1=A_1 d_1$. Both actions are integral. We claim that they are integral on the complementary lattice as well. To see this, we choose a basis of $M'_p$ and denote its negative Gram matrix by $P'$. Its determinant agrees with that of $P$ up to a unit square, and the corresponding $A$ is the original $A$ up to a unit scalar. This follows by reducing to the two complementary bases in the proof of Proposition~\ref{l:p:spin}, where the two $A$'s agree up to sign, and then making basis changes. Scaling a complementary basis vector by a unit, we can arrange equality of determinants. We then apply \eqref{l:e:raw} to the complementary basis with Gram matrix $-P'$, noting that $A$ then agrees up to sign and that the two minus signs in $A_1P^{-1}$ cancel.

It follows that both lattices are fractional $O$-ideals in the chosen coordinates. For $v,w\in M_p$, we write $\chi' vw=z_0+z_1\omega_1+z_2\theta_1$. Then
\[
       P(v,w)=-8z_2,\qquad
       R(v,w)=P(\omega_1v,w)/A_1=-8z_1 ;
\]
these identities follow from $\omega_1\theta_1=A_1d_1$ and the formula for $\theta_1$. Thus $z_1,z_2$ are integral. Replacing $v$ by $\omega_1v$, we see that $z_0+h_1z_1$ is integral as well, and so $\chi' M_p^2\subset O$. We write $M_p=uO$. On the displayed basis of $O$, the pairing $-2\ell(vw)$ has determinant $8\cdot 4^3 A_1=16^2\Pi$. Passing to $M_p$ and inserting $\chi'$ multiplies this determinant by $\Nm(\chi' u^2)$, up to a unit square. Hence $\Nm(\chi' u^2)$ is a unit square, so that $\chi' M_p^2=O$ and $\Nm(\chi')$ is a square. The same calculation with $P'$ gives $\chi'\alpha(M'_p)^2=O$ and square norm for $\chi'\alpha$. This proves unramifiedness and the norm condition for both classes. The ideal $\gj_p$ is primitive, as $\alpha$ is primitive modulo scalars. This establishes the local conditions. Finally, the equality $d_p=2$ would force $p\mid A_1$ and $\gj_p\subset p\gp^{-1}$ by \eqref{l:e:dp}, and hence $p^2\mid n$, since $[O:p\gp^{-1}]=p^2$ and $n^2=\Nm(\alpha)$.
\end{proof}

\section{Primitive isotropic three-spaces}\label{l:s:plane}

Fixing $L_1=l$ still leaves the choice of the lattice $M$ and of the form $S$ modulo translations by $D(L)$. In this section, we encode both of these choices in a single isotropic lattice. This is possible because the translation direction itself records $M/\Z l$.

\subsection{The integral correspondence}

We fix a primitive vector $l\in U$ with $c_l=\la l,l\ra/2\ne0$. We set $W=U/\Z l$, and we identify $W^*$ with $l^\perp$ by means of the pairing on $U$. Since $D$ is alternating and trilinear, it defines a map
\[
   \phi_l:\Wdg^2 W\longrightarrow\Sym^2\Z^4,\qquad
                v\wedge w\longmapsto D(l,v,w)=l(*v)w-w(*v)l.
\]
Here $\Sym^2\Z^4$ denotes the lattice of integral symmetric matrices, with its ten independent entries as coordinates.

\begin{lemma}\label{l:l:phi}
We have
\begin{equation}\label{l:e:phi}
                     |\det\phi_l|=32|c_l|^3 .
\end{equation}
\end{lemma}
\begin{proof}
By the theory of elementary divisors, we may assume that $l=12+c_l\,34$. The inverse matrix in \eqref{p:e:four} below then has absolute determinant $(32|c_l|^3)^{-1}$.
\end{proof}

We set $\mathcal Z_l=\phi_l^{-1}(\Sym^2\Z^4)/\Wdg^2 W$. For $\zeta\in\mathcal Z_l$, we form the lattice
\begin{equation}\label{l:e:Gamma}
     \Gamma_\zeta=
         \{(v+\zeta\xi,\xi):v\in W,\ \xi\in W^*\}
                \subset W_\R\oplus W_\R^*
\end{equation}
with the quadratic form $(a,\xi)\mapsto\xi(a)$, where a skew tensor is regarded as a map $W^*\to W$. The lattice $\Gamma_\zeta$ is even unimodular for the associated bilinear form, and it is independent of the choice of lift of $\zeta$.

\begin{prop}\label{l:p:planes}
For fixed $l$, the following data are in bijection.
\begin{enumerate}
\item A primitive rank-three sublattice $M\subset U$ containing $l$ and an integral symmetric matrix $S$ modulo $\Z D(l,L_2,L_3)$, where $l,L_2,L_3$ is any basis of $M$.
\item A residue $\zeta$ as in \eqref{l:e:Gamma} together with a rank-three totally isotropic lattice in $\Gamma_\zeta$ whose projection is an isomorphism onto a primitive sublattice of $W^*$.
\end{enumerate}
Under this correspondence, the image in $W^*$ is $M'=M^\perp\cap U$. We omit the orientation of $M$ on both sides, since reversing it changes only the sign of $D$.
\end{prop}
\begin{proof}
Given $M$ and $S$, we write $Z=\phi_l^{-1}S$, and we take $\zeta=Z\bmod\Wdg^2 W$. The desired lattice is then the graph $\{(Z\xi,\xi):\xi\in M'\}$. Changing $S$ by $D$ adds a generator of $\Wdg^2(M/\Z l)$ to $Z$, and this leaves the graph fixed.

Conversely, let $M'$ be the projected lattice, and let $M$ be its annihilator in $U$. We write the given isotropic lattice as the graph of a map $F:M'\to W_\Q$. Then $F-\zeta|_{M'}$ is integral, and its restriction to $M'\times M'$ is skew by isotropy. We complete a basis of $M'$ to one of $W^*$. In extending the map to an integral skew matrix, only the last two-by-two block is free, and this gives precisely the ambiguity $\Wdg^2(M/\Z l)$. Adding this extension to $\zeta$ gives $Z$, and hence $S$ modulo $\Z D$.
\end{proof}

We remark that Theorem~\ref{l:t:orbits} also covers the case $c_l=0$. In Section~\ref{unmark}, we remove both marks by means of a test function supported where $j(z,z')>0$, which forces $c_l\ne0$ by \eqref{c:e:lscale}. Thus we need no separate estimate for the markings with $c_l=0$.

\subsection{The measure on the graph}

There is an exact cancellation between the determinant in \eqref{l:e:phi} and the size of the set of residues, which we now explain. We give $W$ the measure obtained from $U$ by taking out the coefficient along $l$, and we give $W^*$ the dual measure. At a finite prime, these measures give the respective integral lattices volume one for primitive $l$. The computation of \eqref{l:e:phi} with these measures is valid over $\R$ as well, by changes of basis of determinant one.

We write an isotropic frame in $W\oplus W^*$ as $(T_i,\xi_i)$ for $1\le i\le3$. On the set of such frames, we use the measure obtained by dividing the product of the coordinate measures by the six differentials of
\begin{equation}\label{f:quad}
                  \xi_i(T_i),\qquad
                  \xi_i(T_j)+\xi_j(T_i)\quad(i<j),
\end{equation}
and we then divide by the standard Haar measure of $\SL_3$ in order to pass to the exterior product of the frame. Here and below, such a division denotes the invariant measure on the quotient, or the corresponding Leray measure in the case of equations. Haar measures on $\SL_n$ are given at the identity by the independent entries of a traceless matrix, omitting the last diagonal entry.

We suppose that the $\xi_i$ are independent, and we complete them to a basis of volume one. The six displayed conditions then simply leave the nine free entries of the skew map $Z$, modulo the line in $\Wdg^2 W$ annihilating all three $\xi_i$. If $v,w$ in $W$ are chosen so that $v\wedge w$ is the dual of $\xi_1\wedge\xi_2\wedge\xi_3$ for our volume, then the measure on the remaining coordinates of the $\xi_i$ is
\begin{equation}\label{f:dual}
                   \frac{\prod_i d\xi_i}{d\SL_3}
                        =\frac{dv\,dw}{d\SL_2}.
\end{equation}
By $\SL_5$-invariance, it suffices to check this at the standard frame. There, both sides give the six entries varying the subspace together with one trace coordinate, namely that of the first three-by-three block on the left and that of the last two-by-two block on the right; and these traces agree under duality.

Writing $d r_0$ for the parameter on the line $r_0(v\wedge w)$ in $Z$, or equivalently $r_0D$ in $S$, we obtain the following measure on the exterior products of isotropic frames:
\begin{equation}\label{l:e:planejac}
      |32c_l^3|^{-1}
                   \frac{dv\,dw}{d\SL_2}\frac{dS}{dr_0}.
\end{equation}
In particular, averaging the real measure with multiplicity $32|c_l|^3$ gives precisely the measure on the original variables with $l$ fixed, after we take the quotient by changes of the other basis vectors of determinant one and by the addition of multiples of $l$. We note also that the transformation $(T,\xi)\mapsto(H T,H^{-1}\xi)$ preserves the frame measure for every real $H>0$.

At a finite prime, we restrict to $\xi_1,\xi_2,\xi_3$ spanning a primitive direct summand, and we use a completion over $\Zp$. For each residue $\zeta$, the free coordinates of $Z$ lie in the translate by $\zeta$ of the integral quotient by the line of $v\wedge w$. In order to sum over all residues, we may first integrate the line coordinate over $\Zp$ in each translate. The resulting union, with the full line coordinates restored, is exactly $\phi_l^{-1}(\Sym^2\Zp^4)$. Since the number of residues is $|32c_l^3|_p^{-1}$, the normalized average over residues therefore gives the measure $dS$ on the integral symmetric matrices. This argument keeps both classes modulo $\Z_2 D$ even when $D/2$ is integral. Moreover, we retain the orientation of the exterior product in Lemma~\ref{f:orbits}, and so there is no division by two.

\section{The Jacobian and the product of local measures}\label{l:s:jac}

In order to pass from the volume in the coordinates $(L,S)$ to a count of marked pairs, we must separate the invariants from the choices of bases and of the lift. In this section, we first carry out this change of variables over a splitting field, and we then count the choices at each place. We conclude by bounding the tail of the distribution of the contents.

\subsection{Invariant differential forms}

At the identity of $\GG_1$, we take the Haar form $dg$ to be the product of the fifteen independent entries of the alternating matrix $J\,dg$, where $J$ is the Gram matrix of $U$. We write $dh$ for the Haar form of $\SL_3$ used above, and we retain the notation $r_0$ for translation by $r_0D$. Let $\alpha_1,\alpha_2,\alpha_3$ denote the three eigenvalues of $B^2$ on $M$, and let $x_i$ be a square root of $\alpha_i$. We set $V(\alpha)=\prod_{i<j}(\alpha_i-\alpha_j)$.
On spaces of matrices, we use the independent entries as coordinates.

\begin{prop}\label{l:p:jac}
On each local branch where $\Pi\Nm(\alpha)V(\alpha)\ne0$, before counting stabilizers or signs, we have
\begin{equation}\label{l:e:jac}
 dL\,dS= |2^{19}|\,|\Pi|^{-2}|V(\alpha)|
       \,d\Pi\,dx_1\,dx_2\,dx_3\,dr_0\,dg\,dh .
\end{equation}
The formula holds over any completion, with conjugate coordinates interpreted as in \S\ref{l:s:density}.
\end{prop}

\begin{proof}
It suffices to compute the algebraic differential form, up to sign, over a splitting field. By a change of basis of determinant one, we may suppose that the $L_i=v_i$ are eigenvectors of $\alpha$. They are orthogonal because $\alpha$ is self-adjoint, and so $P=\diag(p_1,p_2,p_3)$. We set $w_i=Bv_i/x_i$. Then $Bw_i=x_iv_i$, and the Gram matrix of the $w_i$ is $-P$ by the skewness of $B$. Let $V_0$ denote the matrix of the six vectors $(v,w)$ in the original coordinates. Its Gram matrix is $\diag(P,-P)$, and so $\det V_0=\pm\Pi$. For fixed $L$, we write $C_1$ for the matrix of $B:M_\Q\to M'_\Q$ in these bases, where the bases are held fixed while $B$ varies.

We begin with the symmetric form. For fixed $L$, the map $S\mapsto C_1$ is linear, with kernel the line of $D$ by Proposition~\ref{l:p:spin}. We claim that
\begin{equation}\label{l:e:Sjac}
                   dS=|2^{20}|\,|\Pi|^{-4}\,dC_1\,dr_0.
\end{equation}
To prove this, we first determine how the two sides scale. Under simultaneous basis changes $v\mapsto v h_1$, $w\mapsto w h_1$ with determinant $d_1$, the matrices $A$ and $D$, and hence the operator $B$, are multiplied by $d_1$. Thus $C_1$ changes by conjugation and multiplication by $d_1$, and $r_0$ is divided by $d_1$. Hence $dC_1\,dr_0$ changes by $|d_1|^8$, and $\Pi$ by $d_1^2$. A change of the complementary orthogonal basis alone has determinant of absolute value one, and the action of $\GG_1$ on $S$ has determinant one. We may therefore compute at the point \eqref{l:e:base}, with the complementary basis $12-34$, $13+24$, $14-23$.

At that point we have $A=D=2I$, so that $T=S/2$, and we take $r_0=\Tr S/8$. For $S=\diag(s_i)$, the matrix $4C_1$ is diagonal with entries
\[
   s_1+s_2-s_3-s_4,\qquad s_1-s_2+s_3-s_4,\qquad s_1-s_2-s_3+s_4 .
\]
Together with $8r_0=s_1+s_2+s_3+s_4$, these are the rows of the Hadamard matrix of order four, which has determinant $\pm16$. Thus, for the map $S\mapsto(4C_1,r_0)$, the four diagonal coordinates give the determinant $16/8=2$, up to sign. The six off-diagonal entries give three pairs of linear combinations $2(s_{ij}+s_{kl})$ and $2(s_{ij}-s_{kl})$, up to signs, where $ij,kl$ are complementary; their determinant is $8^3$, up to sign. Hence $dS=|2^{-10}4^9|\,dC_1\,dr_0$ when $\Pi=8$, which gives \eqref{l:e:Sjac}.

Next, we express the Haar form of $\GG_1$ in these coordinates. In the basis $V_0$, the Lie algebra of $\GG_1$ consists of the matrices
\[
                    \begin{pmatrix}
                     X&P^{-1} Z^t P\\ Z&Y
                    \end{pmatrix}
\]
with $PX,PY$ skew. Multiplying such a matrix by the Gram matrix $\diag(P,-P)$ gives an alternating matrix whose independent entries are those of $PX$, $PY$ and $PZ$. Now congruence by $V_0$ on alternating matrices of order six has determinant $(\det V_0)^5$, and $PZ$ has Jacobian $\Pi^3$ in $Z$. Consequently, we have $dg=|\Pi|^{-2}\,d(PX)\,d(PY)\,dZ$.

We now turn to the alternating forms. The infinitesimal change of $L$ has coordinates $v(h_0+X)+w Z$ in the basis $V_0$, where $h_0$ is traceless for the $\SL_3$ changes. Varying $\Pi$ adds a scalar matrix. Since scaling $L$ by $1+\tau$ multiplies $\Pi$ by $(1+\tau)^6$, the trace of this scalar matrix is $3\tau=d\Pi/(2\Pi)$. The nine entries of a matrix of order three are our eight coordinates of its traceless part together with its trace, with Jacobian one. Moreover, the change from the original coordinates of the three columns to their coordinates in $V_0$ has determinant $(\det V_0)^3$. Thus the differential in the $L$ variables contributes
\[
                   |\Pi|^3\,dh\,dZ\,\frac{d\Pi}{|2\Pi|}.
\]
The coordinates of $X$ do not appear here, since for fixed $X$ they only translate $h_0$.

It remains to express $dC_1$ in terms of $X$, $Y$ and the $x_i$. We keep $L$ fixed by compensating $X$ with the opposite change in $\SL_3$, which does not affect $B$. At $C_1=\diag(x_i)$, the off-diagonal variation is $Y C_1-C_1 X$. For $i\ne j$, let $a=(PX)_{ij}$ and $b=(PY)_{ij}$. Then the entries indexed by $ij$ and $ji$ are
\[
              (bx_j-ax_i)/p_i,\qquad (ax_j-bx_i)/p_j,
\]
of absolute Jacobian $|(\alpha_i-\alpha_j)/(p_i p_j)|$ in $(a,b)$. The diagonal coordinates are $dx_i$. Multiplying, we obtain
\[
                 dC_1=|\Pi|^{-2}|V(\alpha)|\,d(PX)\,d(PY)
                                  \prod_i dx_i .
\]
Combining these equalities with \eqref{l:e:Sjac}, we obtain \eqref{l:e:jac}.
\end{proof}

\subsection{Measures of the groups}

Let $Z_n=\prod_{j=2}^n\zeta(j)$. With our normalization, we have
\begin{align}
 \volp\GG_1(\Zp)&=\prod_{j=2}^4(1-p^{-j}),&
 \covol_{\GG_1(\R)}\GG_1(\Z)&=2Z_4,\label{l:e:Gvol}\\
 \volp\Hm(\Zp)&=1-p^{-2},&
 \covol_{\Hm(\R)}\Hm(\Z)&=Z_2.\label{l:e:Hvol}
\end{align}
For $\SL_n$, the local volume is $\prod_{j=2}^n(1-p^{-j})$, by reduction modulo $p$, and the real covolume is $Z_n$, by Siegel's mean value theorem. More explicitly, the first column has the coordinate measure on $\R^n$, and its stabilizer has the product measure of $\SL_{n-1}$ and $n-1$ additive coordinates; this holds at the identity, and hence everywhere by invariance. Unfolding the primitive first column and using its mean density $1/\zeta(n)$ then gives the recursion for the covolume. This argument also gives \eqref{l:e:Hvol}, as well as the decomposition
\begin{equation}\label{l:e:column}
                  dh=d l_{\rm bas}\,dh_0,\qquad h_0\in\Hm ,
\end{equation}
where $l_{\rm bas}$ denotes the first column in the coordinates of a fixed basis.

For \eqref{l:e:Gvol}, we note that the exterior-square map from $\SL_4$ pulls back the chosen differential form to twice the standard form, up to sign. Indeed, the three diagonal coordinates have map
$(a_1,a_2,a_3)\mapsto(a_1+a_2,a_1+a_3,a_2+a_3)$ of determinant $-2$, and the twelve off-diagonal coordinates go to the remaining independent entries, up to signs. The kernel of the exterior-square map has order two. By \eqref{l:e:G}, its image over $\Zp$ has index $|\Zp^\times/\Zp^{\times2}|$, namely two at odd primes and four at $2$, as one sees by taking the class of $c$. This gives the finite volumes. Over $\R$, the image is the positive component, and $-I$ on $U$ supplies the other component over both $\Z$ and $\R$. The map on the quotients of the positive component by the integral subgroups is one-to-one, since the kernel already lies in $\SL_4(\Z)$. The differential factor two thus remains in the real covolume.

\subsection{Local densities}\label{l:s:density}

At a finite prime $p$, we give the integral pairs $(L,S)$ volume one. Let $E$ be a cubic \'etale $\Qp$-algebra with maximal order $O$ and discriminant $D_E$, the latter being defined up to a unit square. We take unit representatives $\chi,\chi'$ of unramified classes of square norm, so that $J_\chi=J_{\chi'}=O$, and we take primitive marks $y,y'\in O$, where $O$ is given volume one. We compute $m,b$ from $\alpha=\chi y^2$, and we let $q$ denote the content of $y'$ in $M$. We set $R_p=|mb/q|_p^3$.
This factor depends only on valuations, and changing the unit representatives preserves the measures.

\begin{prop}\label{l:p:local}
Suppose that the coordinate measure on $(L,S)$ is restricted to the points satisfying the local conditions of \S\ref{l:s:reverse}, and is weighted by $d_p^{-1}$. Then, for fixed $E$ with $j$ field factors, the induced measure on the marked data is
\begin{equation}\label{l:e:local}
  |2^{16}|_p\,2^{\ind_{p=2}}\,
  \volp\GG_1(\Zp)\volp\Hm(\Zp)\,(1-p^{-1})
       \frac{|D_E|_p}{|\aut E|}\\
  {}\times\frac{1}{2^{2j-2}}
                \sum_{\chi,\chi'} R_p\,dy\,dy' .
\end{equation}
Here the sum is over ordered pairs of unramified classes of square norm, and we integrate functions that are independent of the choices of identifications and signs, for instance functions of the valuations of $m,b,q$.
\end{prop}

\begin{proof}
We fix an element $\alpha$ generating $E$ with nonzero norm, a class $\chi'$ as above, and a value of $\Pi$ with $\ordp(\Pi/8)=\ordp a_0$, and we use the normalization \eqref{l:e:ellloc} for $\ell$. In a local basis as in \eqref{l:e:table}, let $a'$ be the coefficient of $\theta$ in $\omega^2$, and let $u=\ell(\theta)$. Then $a'u=b^2\Pi/8$, and so $u$ is a unit. The determinant of $-2\ell(vw)$ on $O$ is $8a'u^3=b^2\Pi u^2$. Twisting by $\chi'$ multiplies this determinant by a unit square, and enlarging to $M$ by index $p^{\ordp b}$ cancels the valuation of $b^2$. Thus a basis of Gram determinant exactly $\Pi$ exists. The same argument applies to $P'$ on $M'$, with $\chi'\alpha$ in place of $\chi'$, since the additional norm $\Nm\alpha$ is cancelled, up to a unit square, by the basis change for $J_\alpha$. In what follows, we temporarily forget the first vector and allow all of $\SL_3(\Zp)$.

We first count classes modulo $\GG_1(\Zp)$, $\SL_3(\Zp)$ and the translations $S\mapsto S+r_0D$ with $r_0\in\Qp$. We claim that there are $2d_p$ classes with the given data, each having a stabilizer of order $2^{j-1}$ for the group variables in \eqref{l:e:jac}. To see this, we fix a basis in the first summand with Gram determinant $\Pi$. The two possible orientations relative to that basis can be identified by simultaneous multiplication by $-1$ in the two copies of~$E$, which is an isometry of determinant one preserving the gluing and commuting with $B$. We may therefore use only bases related by $\SL_3(\Zp)$. The two choices of the determinant of the embedding into $U$ and the $d_p$ choices of the surviving gluing are distinct. Indeed, the remaining isometries on the first summand are the multiplications by elements $\epsilon\in E$ with $\epsilon^2=1$ and $\Nm(\epsilon)=1$; their action on the second summand is forced by $B$, and they preserve each gluing. Conversely, these $2^{j-1}$ simultaneous signs give the full stabilizer.

We must now restore the integral length of each translation line. Since $D/2$ is primitive, the allowable values of $r_0$ form a translate of $\tfrac12\Zp$. At $2$, this gives two classes modulo $\Z_2$ for every gluing, whereas $d_2=2$ only if $2\mid a_0$. The weight $d_p^{-1}$ cancels the number of gluings, leaving the factor $2^{\ind_{p=2}}$.

Next, the eigenvalue coordinates $x_i$ of \eqref{l:e:jac} are the three embedded coordinates of $\sqrt{\chi}\,y$, up to ordering and sign. Their product differential is $|D_E|_p^{1/2} dy$, since $\chi$ is a unit and the determinant of the embeddings of an integral basis has square $D_E$. The preimage of a given $\alpha$, for fixed $\chi$, has $2^j$ elements, and the number of ways of identifying the recovered algebra with $E$ is $|\aut E|$. Combining the two embedding choices, the stabilizer, and the number of preimages, we obtain the factor
\[
                    \frac{2}{2^{j-1}2^j}=\frac1{2^{2j-2}} .
\]
Thus, by \eqref{l:e:norm}, each of $\chi,\chi'$ ranges uniformly over $2^{j-1}$ classes before weighting by $R_p$. This extends the mass calculation of \cite[Lemma~3.3 and (12)]{BSS} to two characters and to every maximal cubic order, including $\Z_2^3$.

It remains to substitute the coordinate measures in \eqref{l:e:jac}. We have
\[
      |V(\alpha)|_p=|m^3 b^2 a_0|_p\,|D_E|_p^{1/2},
        \qquad
      \frac{d\Pi}{|\Pi|_p^2}=
               |8|_p^{-1}\frac{d a_0}{|a_0|_p^2}.
\]
The integral of $d a_0/|a_0|_p$ at the fixed valuation is $1-p^{-1}$. For \eqref{l:e:column}, we note that the index of $J_{\chi'}$ in $M$ is the $p$-part of $b$, so that the coordinate measure giving $M$ volume one is $|b|_p$ times the measure giving $J_{\chi'}$ volume one. Under \eqref{l:e:y}, we therefore have
\[
                      d l_{\rm bas}=|b/q^3|_p\,dy' .
\]
This equality holds on each piece of fixed valuation of $q$, and it uses the bijection of primitive vectors in \eqref{l:e:y} with any fixed choice of the unit of $q$. After the change of variables, the displayed factors give $|2^{16}|_p R_p |D_E|_p$.
\end{proof}

The calculation over $\R$ uses the same differential form, with $K_\R=\R^r\times\C^s$, $j=r+s$ and both classes trivial. We fix positive $m,b,q$, we set $a_0=\Pi/8>0$, and we define
\begin{equation}\label{l:e:archD}
                      D_K=\frac{|V(\alpha)|^2}{m^6 b^4 a_0^2}.
\end{equation}
On global points, this is $|\disc K|$. We write $\widetilde z=\sqrt\chi\,y$ and $\widetilde z'=\sqrt{\chi'}\,y'$, with our usual measures on the complex coordinates. In particular, $d\widetilde z$ is the measure in the three embedded coordinates of \eqref{l:e:jac}. The first column in \eqref{l:e:column} then has measure
\[
                     d l_{\rm bas}=\frac{b}{q^3\sqrt{D_K}}\,d\widetilde z' .
\]
To see this, we note that the basis $1,\omega,\theta$ of \eqref{l:e:table} has embedding determinant of absolute value $\sqrt{D_K}$, by \eqref{l:e:archD}. The determinant of the Gram pairing on this basis, in the coordinate $\sqrt{\chi'}\,v$, is $8b^2 a_0$, whereas that on the basis of $M$ is $8a_0$. Thus the basis for the first-column coordinates has volume $\sqrt{D_K}/b$. The change from $l$ to $\widetilde z'$ accounts for the factor $q^3$.

As in the proof of Proposition~\ref{l:p:local}, the two possible embedding determinants, the stabilizer of order $2^{j-1}$, the $2^j$ choices of square roots, and the $r!\,2^s$ automorphisms of $K_\R$ give the factor
\[
                         \frac{1}{4^{j-1}r!\,2^s}.
\]
Taking $r_0$ modulo $\Z$, and using \eqref{l:e:Gvol}--\eqref{l:e:Hvol} for the group variables, we find that \eqref{l:e:jac} becomes
\begin{equation}\label{l:e:arch}
      2^{15}(2Z_4) Z_2\,\frac{(mb/q)^3}{4^{j-1}r!\,2^s}
                            \frac{dD_K}{D_K}\,d\widetilde z\,d\widetilde z' .
\end{equation}
The factor of two lost in going from $2^{16}$ to $2^{15}$ comes from the relation $d a_0/a_0=\tfrac12\,dD_K/D_K$, in absolute value, for fixed $\widetilde z$. As at the finite places, these formulas apply to functions that are invariant under the choices of square roots and orderings. The covolume factors are the formal integrals over fundamental domains of the real groups after the marks have been fixed.

\subsection{The distribution of the contents}\label{l:s:mass}

For fixed $m,b,q$, the product $\prod_p R_p=(mb/q)^{-3}$ from \eqref{l:e:local} cancels the factor $(mb/q)^3$ in \eqref{l:e:arch}. We evaluate the remaining constant in \S\ref{f:finite}. In order to justify the summation over these triples, we now bound the tail of $mb$.

We omit $R_p$ from \eqref{l:e:local}, sum over the cubic algebras, and normalize to obtain a probability measure $\fProb_p$. By the first-named author's local mass formula \cite{mass}, the probability of $E$ is
\[
      w_p(E)=\frac{|D_E|_p}{|\aut E|(1+p^{-1}+p^{-2})}.
\]
Given $E$, the two classes are chosen independently and uniformly, and the two marks are chosen independently with the normalized additive measure on $O\setminus pO$. Only $\chi,y$ enter $mb$.

\begin{lemma}\label{l:l:bad}
For every prime $p$ and every integer $N\ge1$, we have
\begin{equation}\label{l:e:bad}
           \fProb_p\big(\ordp(mb)\ge N\big)\ll (N+1)p^{-2N}
\end{equation}
with an absolute implied constant.
\end{lemma}

The loss incurred at a ramified prime in estimating this probability for fixed $E$ is cancelled by the discriminant in $w_p(E)$.

\begin{proof}
In this proof only, the letters $d,s,t,n$ and $L,L',H,A,T$ have the meanings assigned below. We fix $E$ and a unit representative of $\chi$. For the three embeddings $\sigma_i$ of $E$, let $\widetilde z_i=\sqrt{\sigma_i(\chi)}\,\sigma_i(y)$ in a splitting field with the square roots adjoined, so that $\alpha_i=\widetilde z_i^2$. We normalize the valuation by $v(p)=1$, and we set
\[
 d=\tfrac12 v(D_E),\qquad s=v(2),\qquad t=\min_i v(\widetilde z_i),\qquad n=v(mb).
\]
The determinant of the three forms $\widetilde z_i$ on any integral basis has valuation $d$. Completing the primitive vector $y$ to such a basis and expanding along its column, we obtain $t\le d$. We also have $t<1$, since otherwise $y/p$ would lie in $O$. Thus $2t<d+1$.

Let $c_{ij}=v(\widetilde z_i^2-\widetilde z_j^2)$ for $i<j$, where we ignore the null set on which some $\widetilde z_i=\pm \widetilde z_j$. Then
\[
   \sum_{i<j}c_{ij}=2n+v(m)+v(a_0)+d,\qquad
   \min_{i<j} c_{ij}\le v(m)+d .
\]
The equality follows from the Vandermonde determinant and the index $m^3b^2a_0$. For the inequality, we write $\alpha=u+m\omega$, and we extend $1,\omega$ to an integral basis, which is possible by primitivity modulo scalars. Subtracting the first row of the embedding matrix of this basis from the others shows that some difference of the $\omega_i$ has valuation at most $d$.

The two largest $c_{ij}$ therefore sum to at least $2n$. We claim that we can select two distinct forms $L,L'$ among the six $\widetilde z_i\pm \widetilde z_j$ with $v(L(y))+v(L'(y))\ge 2n-2(t+s)>2n-d-1-2s$.
Indeed, suppose first that $t$ occurs at least twice. Then each pair contains a coordinate of valuation $t$. Adding or subtracting $\widetilde z_i+\widetilde z_j$ and $\widetilde z_i-\widetilde z_j$ shows that the smaller of their valuations is at most $t+s$, and we retain the form of larger valuation in each of the two pairs just chosen. If instead $t$ occurs only once, then both pairs containing that coordinate have $c_{ij}=2t$, the minimum. The remaining pair has $c_{ij}\ge2n-2t$, and so we take both of its factors.

To bound the measure of this event, we suppose that $n\ge N$, and we set $T=2N-d-1-2s$ and $A=\min\{v(L(y)),2N\}$. Then $y\in H=\{w\in O:v(L(w))\ge A,\ v(L'(w))>T-A\}$,
even if $A=2N$, since then $T-A<0$. There are $O(N+1)$ such lattices. Indeed, there are only finitely many pairs of forms, and $A$ lies in $[0,2N]\cap e^{-1}\Z$ with $e\le6\cdot2^3$, as one sees by splitting $E$ and adjoining three square roots.

Each lattice $H$ contains $p^{2N}O$. We complete $L,L'$ by the coordinate $\widetilde z_k$, where $k$ is the common index if the two forms come from different pairs, and the missing index if they come from the same pair. The determinant in the coordinates $\widetilde z_i$ is $\pm1$ or $\pm2$. Its valuation is thus at most $d+s$ on a basis of $O$, and strictly greater than $T$ on a basis of $H$. Hence $v([O:H])>T-d-s=2N-2d-1-3s$.
Since $2d$ is integral, each volume $[O:H]^{-1}$ is at most $p^{-2N+2d+3s}$.

Summing over these lattices, and dividing by $1-p^{-3}$ for primitivity, we see that $p^{2d}$ cancels $|D_E|_p$ in $w_p(E)$. Since $p^{3s}\le8$, we obtain, even at wild primes,
\[
     w_p(E)\,\fProb_p(n\ge N\mid E,\chi)
            \ll \frac{(N+1)p^{-2N}}{|\aut E|}.
\]
Now the unnormalized masses of the unramified, partially ramified and totally ramified algebras are $1,p^{-1},p^{-2}$, respectively. Indeed, the first is $1/6+1/2+1/3$, the second is the mass of ramified quadratic fields, by \cite{mass} in degree two, and the third follows by subtraction.

For a totally ramified factor of degree $r=2$ or $3$, a uniformizer $\pi$ generates its ring of integers and has Eisenstein polynomial $f$. With $v_\pi(\pi)=1$, the nonzero terms of $f'(\pi)$ have distinct valuations modulo $r$. Thus, by \cite[Ch.~III]{Serre}, we have $v(D_E)=v_\pi(f'(\pi))\le r-1+r v(r)$, by the leading term. Removing the discriminant weights, we obtain
\[
           \sum_{[E]}\frac1{|\aut E|}\le 1+p^{2v(2)}+p^{3v(3)}\le29 .
\]

Averaging over $\chi$ and summing over $E$, we obtain \eqref{l:e:bad}.
\end{proof}

Taking $N=1$ in Lemma~\ref{l:l:bad}, we see that almost surely only finitely many primes divide $mb$. Since $q\mid b$, decomposing the product measure by $m,b,q$ loses no mass.

\section{Exceptional ideal lattices}\label{c:start}
Our count by volumes requires control of the lattices having unusually short vectors. In this section, we give a criterion for discarding the underlying fields, which applies whether or not we know which ideal gives rise to the short vector.

Let $F$ be a number field of degree $n$, let $O$ be its ring of integers, and let $D=|\disc F|$. For a fractional ideal $I$ and an element $\lambda\in F^\times$ with
\[
                  \gB=\lambda I^2\subset O,\qquad B=\Nm\gB ,
\]
we write $V=\sqrt\lambda\,I$ in the space of embeddings, where we count both members of each complex conjugate pair. The successive minima $s_i=s_i(V)$ of this lattice are independent of the choices of square roots. We say that $F$ is \emph{primitive} if it has no proper intermediate field over $\Q$. The main result of this section is the following theorem.

\begin{thm}\label{c:t:cusp}
Let $n=3$ or $4$ and $0<\delta<1/10$. Then the number of primitive fields $F$ of degree $n$ with $X<D\le2X$ that admit a lattice $V$ as above and an index $1\le j<n$ with
\begin{equation}\label{c:e:gap}
   B\le X^{\delta/5000},\qquad s_{j+1}/s_j\ge X^\delta,\qquad
   \lambda\notin\Q^\times F^{\times2}\ \text{if }j=1
\end{equation}
is $O_\delta(X^{1-\delta/10000})$.
\end{thm}

In degree three, the theorem applies to every nontrivial ordinary unramified quadratic character, since a rational squareclass of square norm in odd degree is trivial. For the last gap, we may even take $V=O$.

We apply the tangent estimate of Appendix~\ref{a:s:count} to the multiplication tables of $O\oplus V$. A gap forces certain entries of the endomorphisms describing a tangent vector to be small. At each odd prime exactly dividing $D$ and prime to $B$, the possible denominators are governed by a rank-one projection modulo $p$. We must show that, at sufficiently many primes, one of the small entries occurs where the projection is nonzero. For the middle gap in degree four, we do this by bounding the index in $V$ of the lattice generated by
\[
                       u^3,\quad u^2v,\quad uv^2,\quad v^3
\]
where $u,v$ begin a reduced basis of $V$. It is here that the restriction on the degree enters.

\subsection{The orbit and the coordinate bounds}\label{c:s:tangent}

We choose a reduced basis $e_i$ of $O$, with lengths comparable to its successive minima $t_i$, and a reduced basis $w_i$ of $V$, with lengths comparable to the $s_i$. In each basis, the product of the lengths is within bounded factors of the covolume, and thus
\begin{equation}\label{c:e:prod}
                   \prod t_i\asymp\sqrt D,\qquad
                   \prod s_i\asymp\sqrt{DB}.
\end{equation}
All of these lengths are bounded below by a positive constant, since the square of every nonzero vector of $V$ belongs to $O$. Under the hypotheses of Theorem~\ref{c:t:cusp}, they are also polynomially bounded.

We form the commutative graded ring
\[
            \gAalg=O\oplus V,\qquad
          (a,u)(b,v)=(ab+uv,av+bu).
\]
Its multiplication tables in these bases are integral points of a fixed smooth locally closed orbit $Z$ under $\GL_n\times\GL_n$. Indeed, over an algebraic closure, the graded algebra is a product of $n$ copies of the two-dimensional algebra generated by a degree-one element of square one. The graded stabilizer consists of the permutations and changes of signs in these copies, and is therefore finite. The orbit is defined over $\Q$ by this split model. We note that a table determines its even field and its odd lattice up to the given equivalences.

In these bases, the coefficient of the $k$th vector in the products $e_i e_j,e_iw_j,w_iw_j$ is bounded, respectively, by a constant times
\begin{equation}\label{c:e:box}
                \frac{t_it_j}{t_k},\qquad
                \frac{t_i s_j}{s_k},\qquad
                \frac{s_i s_j}{t_k}.
\end{equation}
This is because multiplication in the embedding coordinates has bounded norm, and the inverse basis matrices, after column normalization, have bounded norm. Using dyadic upper bounds for the lengths and a fixed integral enlargement, we obtain boxes centred at zero with rational side lengths of height $X^{O(1)}$, as required in Theorem~\ref{a:t:lattice}.

A large gap also gives many bases for the same field. More precisely, each field with a lattice in the specified dyadic ranges contributes, in a fixed enlargement of the box, at least a constant times
\begin{equation}\label{c:e:mult}
                     \mathcal M=\prod_{i<j}
                                 \frac{t_j}{t_i}\frac{s_j}{s_i}
\end{equation}
distinct tables. To see this, for each $i<j$ we add an integral multiple of the original $i$th vector to the $j$th, with coefficient bounded in absolute value by $t_j/t_i$ or $s_j/s_i$, respectively. These triangular changes preserve the spans of all initial segments. After normalization by the lengths, the changes and their inverses are bounded. Thus the same box and tangent estimates apply up to constant factors, and the stabilizer has bounded order.

\subsection{Denominators in a tangent vector}

Since the stabilizer is finite, each rational tangent vector comes from a unique infinitesimal change of bases $A=A_0\oplus A_1$ on the two summands. The corresponding variation of the multiplication is, up to sign, $A(ab)-A(a)b-aA(b)$.
If this variation lies in the box \eqref{c:e:box}, then
\begin{equation}\label{c:e:A}
               |(A_0)_{ij}|\ll t_j/t_i,\qquad
               |(A_1)_{ij}|\ll s_j/s_i .
\end{equation}
To see this, we note that in normalized bases the two changes of coordinates to the split model, and their inverses, are bounded, and that the differential of the orbit map there is a fixed injective linear map. Bounding its inverse on the image and returning to the original bases, we obtain \eqref{c:e:A}.

For an integral tangent vector, the image of $A$ modulo the integral endomorphisms is a derivation
\[
                   \gAalg\longrightarrow
                      (\gAalg\otimes\Q)/\gAalg .
\]
We claim that this derivation is killed by the absolute discriminant
\begin{equation}\label{c:e:DA}
                         D_{\gAalg}=2^{2n}D^2 B .
\end{equation}
First, the formula for $D_{\gAalg}$ holds because the trace pairing on the two summands is twice their respective trace pairings, and the summands are orthogonal. Next, for any order in a separable algebra, if $b_i,b_i^*$ are trace-dual bases, then the element $\sum b_i\otimes b_i^*$ has product one and is killed by $a\otimes1-1\otimes a$ for every $a$; these identities can be checked in the split algebra. Multiplying this element by the discriminant makes it integral. Applying to the latter identity the map $u\otimes v\mapsto u\,d(v)$, for a derivation $d$, we obtain the claim.

\begin{lemma}\label{c:l:proj}
Let $p$ be an odd prime exactly dividing $D$ and prime to $B$. Then there are at most $p$ possible residues of $(A_0,A_1)$ modulo integral endomorphisms at $p$. In a suitable local basis, they are parametrized by $c\in\Fp$, with
\begin{equation}\label{c:e:proj}
                        A_1\equiv(c/p)\,P_p
                               \pmod{\End_{\Zp}(V_p)},
\end{equation}
where $P_p$ modulo $p$ is a rank-one projection. The image of $P_p$ is the line of the uniformizer in the ramified quadratic component, and its kernel consists of those elements with zero uniformizer coefficient on that component.
\end{lemma}
\begin{proof}
The algebra $O_p$ is the product of unramified orders and one ramified quadratic order $\Zp[\pi]$ with $\pi^2=p u$, $u\in\Zp^\times$; this follows from the fact that the discriminant exponent is one. We choose a generator $g$ of $V_p$ as an $O_p$-module. Its square is a unit, which we can arrange to lie in the maximal unramified subring by a change of generator, since $p$ is odd. In particular, on the quadratic component, $g^2$ is a rational unit.

The derivation on the even part kills idempotents, and it vanishes on the unramified subring by separability modulo $p$. On the quadratic component, the equality $2\pi\,d\pi=0$ shows that $d\pi$ is a multiple of $\pi/p$ modulo the order. Finally, we have $2g\,d g=d(g^2)=0$, and $g$ is invertible. Hence the same endomorphism modulo integral endomorphisms acts on $V_p$ in the trivialization by $g$. This is \eqref{c:e:proj}.
\end{proof}

\subsection{The primes preserving the short subspace}\label{c:s:exception}

Let $\rho=s_{j+1}/s_j$ and $W=\sum_{i\le j}\Z w_i$. By \eqref{c:e:A}, the lower left $(n-j)\times j$ block of $A_1$ is $O(1/\rho)$. We can exploit this bound at $p$ unless the corresponding block of $P_p$ vanishes, that is, unless $P_p$ preserves $W/pW$. Let $P_{\rm inv}$ denote the product of these invariant primes among those of Lemma~\ref{c:l:proj}. At each such prime, $W/pW$ either lies in the kernel of $P_p$ or contains its image, since $P_p$ has rank one.

\begin{lemma}\label{c:l:inv}
Under the hypotheses of Theorem~\ref{c:t:cusp}, we have
\[
                          P_{\rm inv}\ll X B^2/\rho^2 .
\]
\end{lemma}
\begin{proof}
Suppose first that $j=1$. Then $w_1^2$ is not rational, by the hypothesis on $\lambda$, and it therefore generates $F$, by primitivity. We claim that each invariant prime divides $[O:\Z[w_1^2]]$. Indeed, if $w_1$ lies in the kernel of the projection after reduction, then its square has zero uniformizer coefficient on the quadratic component; and if it belongs to the image line, then its square vanishes modulo $p$. In neither case can it generate the algebra modulo $p$. Consequently, we have
\[
           P_{\rm inv}\le [O:\Z[w_1^2]]
                        \ll s_1^{n(n-1)}/\sqrt D .
\]
Since $s_1^n\rho^{n-1}\ll\sqrt{DB}$, this gives the bound $\ll X^{1/2}B/\rho^4$ for $n=3$, and $\ll XB^{3/2}/\rho^9$ for $n=4$.

For a plane in degree four, we use the four cubic products of a basis. Let $u=w_1$ and $v=w_2$. The elements $u^3,u^2v,uv^2,v^3$ lie in $V$, since $V^2\subset O$. They are independent, because $v/u$ is nonrational and $F$ has no quadratic subfield. We claim that their index in $V$ is divisible by every invariant prime. If the plane is contained in the kernel, then all four products have zero uniformizer coefficient in the trivialization of Lemma~\ref{c:l:proj}. If the plane contains the image, then we choose a new basis of the plane modulo $p$ whose second member lies on the image line. The square of this member vanishes, and so the four products again span a proper subspace. Taking the determinant of the four products, we obtain
\[
                  P_{\rm inv}\ll
                     \frac{(s_1 s_2)^6}{\sqrt{DB}}
                        \ll \frac{XB}{\rho^6},
\]
where we use the bound $(s_1s_2)^2\rho^2\ll\sqrt{DB}$.

Finally, let $j=n-1$, and let $v$ be the last dual basis vector for the trace pairing. Its archimedean length is $O(1/s_n)$, and $v\in V^\vee=(\sqrt\lambda)^{-1} I^{-1}\gD_F^{-1}$,
where $\gD_F$ denotes the different. Thus $v=(\sqrt\lambda)^{-1}u$ with $u I\gD_F$ integral. This ideal has norm
\[
                  D\sqrt B\prod_{\sigma:F\to\C}|\sigma(v)|
                           \ll D\sqrt B/s_n^n .
\]
Here the absolute values use the embedding coordinates of the twisted lattice.

For an invariant prime, the annihilator line of $W/pW$ in the dual is preserved by the transpose projection. In the dual coordinates of Lemma~\ref{c:l:proj}, the quadratic component has basis $1,\pi^{-1}$ up to units, after removing $g^{-1}$, and the projection retains just the $\pi^{-1}$ coefficient. If $v$ has this coefficient zero modulo $p$, then the quadratic component of $g v$ is integral, so that $u I\gD_F$ is divisible by the ramified prime. In the other case, $v$ is on the $\pi^{-1}$ line modulo $p$, and its unramified components vanish modulo $p$; there is at least one unramified component, since $n\ge3$. Thus $p$ divides the same ideal norm in either case. We conclude that
\[
                     P_{\rm inv}\ll D\sqrt B/s_n^n
                                    \ll\sqrt D/\rho^{n-1}.
\]
We note that this case uses no restriction on the class of $\lambda$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c:t:cusp}]
Let $\tau=\delta/5000$ and $\sqr(D)=\prod_p p^{\lfloor\ordp(D)/2\rfloor}$. We may assume that $\sqr(D)\le X^\tau$, since by \eqref{a:fields} the number of fields excluded by this assumption is $\ll_\delta X^{\tau/2}\sum_{d>X^\tau} X/d^2 \ll X^{1-\tau/2}$.
At the primes dividing $2B$ or with $p^2\mid D$, the product of the $p$-parts of $D$ is $O(B\,\sqr(D)^3)\ll X^{4\tau}$. By \eqref{c:e:DA}, the product of the $p$-parts of $D_{\gAalg}$ at these primes is $O(X^{9\tau})$. Thus the number of possible residues of the tangent endomorphisms at all these primes together is $O(X^{288\tau})$, since these endomorphisms have at most $32$ entries.

The product of the remaining primes dividing $D$ is $\gg X^{1-4\tau}$. By Lemma~\ref{c:l:inv}, the product of those among them at which the short subspace is not invariant is $\gg X^{2\delta-6\tau}$. For each such prime, at least one entry of the block of $P_p$ with row $i>j$ and column $k\le j$ is nonzero modulo $p$. Since this block has at most four entries, we can fix one entry for which the product $R$ of the primes in question is $\gg X^{\delta/2-2\tau}$.

We now fix the fractional residues at all other primes. In the chosen entry, the possible residues at the primes $p\mid R$ run through a translate of $R^{-1}\Z/\Z$, by \eqref{c:e:proj}, where we allow all $p$ values of the free coefficient in order to obtain an upper bound. On the other hand, by \eqref{c:e:A}, this entry must be $O(1/\rho)$ in absolute value. The fraction of the possible residues that contribute is therefore $O(\rho^{-1}+R^{-1})\ll X^{-\delta/2+2\tau}$.
Once the fractional residues are fixed, the number of integral translates permitted by \eqref{c:e:A} is $O(\mathcal M)$. We have thus proved that, at each point under consideration, the number of integral tangent vectors in the prescribed box is $O\big(X^{1-\delta/2+290\tau}\mathcal M\big)$.

Within each dyadic box, $\mathcal M$ is fixed up to a bounded factor. We choose $\epsilon>0$ in Theorem~\ref{a:t:lattice} so that $H^\epsilon\le X^{\delta/16}$, as we may, since $H\le X^C$ for a fixed $C$. Applying that theorem and dividing by \eqref{c:e:mult}, we obtain $O_\delta(X^{1-\delta/2+290\tau+\delta/16})$ fields per box. The contribution from all the dyadic boxes is $O_\delta(X^{1-\delta/4})$, since there are only $O((\log X)^{2n})$ boxes. Adding back the exceptional fields, we obtain the theorem.
\end{proof}

\section{The associated quartic ideal}\label{c:s:field}

Theorem~\ref{c:t:cusp} concerns ideal lattices of rank three or four, whereas the glued lattice has rank six. In this section, we show that the four variables of $S$ carry the structure of a quartic ideal whose exterior square gives the glued lattice, so that the theorem can be applied.

\subsection{The vertex and edge algebras}

We take independent ordinary characters $\chi,\chi'$ and $\alpha=\chi y^2$, as in Theorem~\ref{l:t:orbits}. We fix an isometry $U_f\simeq U=\Wdg^2\Z^4$ and an integral lift $S$. We write $\wedgeJ$ for the wedge pairing, and we set $A'=A/2$, an integral symmetric matrix of determinant $a_0^2$. By \eqref{l:e:spin}, the operator $\mathcal B(v,w)=(\alpha w,v)$ is given by
\begin{equation}\label{c:e:T}
  \mathcal B=T^{(2)}-tI,\qquad T=SA'/2,\qquad
  t=\Tr(T)/2 .
\end{equation}
As in Proposition~\ref{l:p:binary}, we may take $T$ to be integral by choosing between the two lifts, and $t$ is then integral. We have
\begin{equation}\label{c:e:hodge}
             (\Wdg^2 A')(v,w)=a_0\,\wedgeJ(v,w)
                         \qquad(v\in M,\ w\in U).
\end{equation}
This follows by the same change of basis as in Proposition~\ref{l:p:spin}. Indeed, for $M$ spanned by $12+34,13-24,14+23$, we have $A'=I$ and $a_0=1$, so that the identity holds. A change of basis of $M$ multiplies both sides by the square of its determinant, and changes of determinant one in the four-space preserve the identity.

Let $F=\Q[T]$ and $E=K(\sqrt\alpha)$. We regard the four eigenvalues $t_i$ of $T$ as the vertices of a tetrahedron, and we label the edge $ij$ by $t_i+t_j-t$. By \eqref{c:e:T}, the six labels are the conjugates of $\sqrt\alpha$, with opposite edges having opposite labels. Squaring therefore identifies the three pairs of opposite edges with the three embeddings of $K$.

Since $E$ is a field, the Galois group is transitive on the six edges. It is then transitive on the four vertices as well, since a proper vertex orbit of size at least two would give a proper invariant set of edges, and the vertices cannot all be fixed. Thus the order of the Galois group is divisible by both six and four, so that the group is $A_4$ or $S_4$. In particular, $F$ is a primitive quartic field. We write $O$ for its ring of integers.

Writing $f$ for the characteristic polynomial of $T$, we have
\begin{equation}\label{c:e:disc}
        |\disc E|=|\disc K|\,|\disc F|,\qquad
        D=|\disc F|=|\disc K|,\qquad
        [O:\Z[T]]=m^3a .
\end{equation}
To prove these identities, we note that the permutation character on the edges plus the trivial character is equal to the sum of the permutation characters on the vertices and on the partitions into pairs. The conductor--discriminant formula then gives the first identity, and the second follows because $E/K$ is unramified. The last assertion now follows from \eqref{d:disc} and the equality $[\OO:\Z[\alpha]]=m^3a$. The signs of the two field discriminants are also the same. Indeed, for a real cubic field the three square roots are real, and so the four vertices are real; while for a complex cubic field the inertia at infinity is a transposition on the three partitions, and hence a transposition on the four vertices.

\begin{lemma}\label{c:l:ideals}
If we identify $U_\Q$ with $E$ by $(v,w)\mapsto v+\sqrt\alpha\,w$, then its lattice is a fractional ideal of $\OO_E$. If we identify $\Q^4$ with $F$ under the action of $T$, then the lattice $\Z^4$ is a fractional ideal $I$ of $O$.
\end{lemma}
\begin{proof}
The first assertion follows from \S\ref{l:s:glue}. For the second, suppose that $c\in O$ acts on the four-space by $C$. Then $C^{(2)}$ acts on $E$ by the algebraic integer with edge coordinates $c_i+c_j$, and hence it preserves $U$. As in the discussion following \eqref{l:e:S}, we have $C=C_0+rI_4$ with $C_0$ integral and $r\in\Q$. The eigenvalues of both $C$ and $C_0$ are algebraic integers, and so $r\in\Z$.
\end{proof}

\subsection{The quartic ideal and the exterior square}\label{c:s:spin}

In order to apply Theorem~\ref{c:t:cusp}, we need a twist for which $B$ is small. In particular, the potentially large factor $a_0$ in $[O:\Z[T]]$ must disappear. In the coordinates of Lemma~\ref{c:l:ideals}, the operator $T$ is self-adjoint for $A'$, and so for some $\epsilon\in F^\times$ we have $A'(v,w)=\Tr_{F/\Q}(\epsilon v w)$.
In the following proposition, $\gD_F$ denotes the different of $F$, and $J$ is a fractional ideal in $F$, distinct from the ideals $J_\chi$ in $K$.

\begin{prop}\label{c:p:B}
Let
\begin{equation}\label{c:e:kappa}
         \kappa=f'(T)/\epsilon,\qquad
         J=I^{-1}\gD_F^{-1},\qquad
         V=2\sqrt\kappa\,J .
\end{equation}
Then the product ideal $\gB=4\kappa J^2$ is integral, of norm $2^8m^6 b^4$. Moreover, $\kappa\notin\Q^\times F^{\times2}$.
\end{prop}

\begin{proof}
We consider the integral ideals
\[
       \gC=\epsilon I^2\gD_F,\qquad
       \gR=f'(T)\gD_F^{-1}.
\]
The first is integral because the form $A'$ is integral, and it has norm $a_0^2$ by its Gram determinant. The second is the conductor of $\Z[T]$ in $O$. Indeed, the trace dual of $\Z[T]$ is $f'(T)^{-1}\Z[T]$, as follows by interpolation at the four roots; and the condition $xO\subset\Z[T]$ is equivalent by duality to $x f'(T)^{-1}\Z[T]\subset\gD_F^{-1}$, and hence to $x\in\gR$. The norm of $\gR$ is $m^6a^2$, by \eqref{c:e:disc}.

We claim that $4\gR\subset\gC$. This is immediate away from $a_0$, and at $2$ it follows from the valuation of $\Nm\gC$. At an odd prime $p\mid a_0$, the quotient $O_p/\gC_p$ is a two-dimensional $\Fp$-algebra. To see this, we note that the dual of $I_p$ for $A'$ is $\gC_p^{-1}I_p$, and that the integral matrix $D(L)/2$ of \S\S\ref{l:start}--\ref{l:s:jac} multiplies $A'$ to $a_0 I_4$; thus $p$ kills the dual quotient locally. Moreover, $T=SA'/2$ sends $\gC_p^{-1} I_p$ into $I_p$, and so $T\in\gC_p$. It follows that the image of $\Zp[T]$ in $O_p/\gC_p$ consists just of the scalars. Now an ideal of this two-dimensional algebra that is contained in the scalars must be zero, since a nonzero scalar is a unit; and the image of $\gR_p$ is such an ideal. This proves the claim. We therefore have
\[
             \gB=4\gR\,\gC^{-1},\qquad
             \Nm\gB=2^8 m^6 a^2/a_0^2=2^8 m^6 b^4 .
\]

It remains to rule out the possibility that $\kappa\in\Q^\times F^{\times2}$. We do so by computing the edge products $\kappa_i\kappa_j$ in terms of $\chi'$. In embedding coordinates on $F$, let $\lambda_{ij}$ be the $ij$ coordinate of the two-vector corresponding to $1\in E$. These coordinates are alternating, and they are nonzero since $1$ generates the regular $E$-module. We write $r$ for the partition containing $ij$, and we set
\[
                \ell_r=\frac{m^2 a}
                           {\prod_{s\ne r}(\alpha_r-\alpha_s)} .
\]
These are the embedding coefficients of $\ell$, by interpolation. On $M_\Q$, the $ij$ coordinate is $\lambda_{ij} v_r$ for $v\in K$, and on $M'_\Q$ it is $\lambda_{ij}(t_i+t_j-t)w_r$ for $w\in K$. The two spaces are orthogonal for $\Wdg^2 A'$, by \eqref{c:e:hodge}. Therefore the two contributions from $ij$ and its complementary pair to the form on $M_\Q$ agree, because $t_i+t_j-t$ changes sign on taking the complementary pair. The value of each coefficient is
\begin{equation}\label{c:e:edge}
                     \epsilon_i\epsilon_j\lambda_{ij}^2
                              =-a_0\ell_r\chi'_r .
\end{equation}
Factoring differences, we obtain
\[
          f'(t_i)f'(t_j)=-(t_i-t_j)^2
                             \prod_{s\ne r}(\alpha_r-\alpha_s).
\]
It follows that
\begin{equation}\label{c:e:edgeprod}
 \kappa_i\kappa_j=
       \left(\frac{f'(t_i)f'(t_j)\lambda_{ij}}
                        {a_0 b m(t_i-t_j)}\right)^2(\chi'_r)^{-1}.
\end{equation}
The quantity in parentheses belongs to the edge algebra $E$, because the quotient $\lambda_{ij}/(t_i-t_j)$ is invariant under the interchange of $i$ and $j$, and the expression is equivariant for the Galois action on edges. Thus the edge product of $\kappa$ represents $\chi'$ in $E^\times/E^{\times2}$. This class is nontrivial, since $\chi,\chi'$ are independent and $E=K(\sqrt\chi)$. If $\kappa$ were a rational multiple of a square in $F$, then its edge product would be a square in $E$, which is a contradiction.
\end{proof}

We next relate the successive minima of this ideal lattice to those of the glued lattice. On $U_\R$, we use the following positive definite metric in the $K\oplus K$ coordinates:
\begin{equation}\label{c:e:metric}
        \|(v,w)\|_U^2=
             2\sum_{r=1}^3|\ell_r\chi'_r|
                       (|v_r|^2+|\alpha_r|\,|w_r|^2).
\end{equation}
Here we count both members of each complex conjugate pair. In this metric, the two ternary spaces are orthogonal.

\begin{prop}\label{c:p:spin}
In the metric \eqref{c:e:metric}, the glued lattice is isometric to
\[
             \Wdg^2 L,\qquad L=a_0^{-1/4}\sqrt\epsilon\, I ,
\]
where $L$ has covolume one. Up to an isometry of the archimedean coordinate spaces, the lattice $V$ of Proposition~\ref{c:p:B} is obtained from the Euclidean dual $L^\vee$ by the diagonal change of lengths
\begin{equation}\label{c:e:scale}
                         2a_0^{-1/4}|f'(t_i)|^{1/2}.
\end{equation}
\end{prop}
\begin{proof}
The covolume of $\sqrt\epsilon\,I$ is $a_0$, by the determinant of $A'$. In the embedding coordinates, the squared length of a two-vector $(u_{ij})$ for $\Wdg^2 L$ is
\[
                          a_0^{-1}\sum_{i<j}
                                |\epsilon_i\epsilon_j|\,|u_{ij}|^2 ;
\]
this formula follows by the Gram determinant, also for the complex coordinates. We substitute $u_{ij}=\lambda_{ij}(v_r+(t_i+t_j-t)w_r)$ and use \eqref{c:e:edge}. The contributions of the two opposite edges then give \eqref{c:e:metric}. The dual of $L$ is isometric to $a_0^{1/4}(\sqrt\epsilon)^{-1}I^{-1}\gD_F^{-1}$, since the trace dual and the Euclidean dual agree up to conjugation of the complex coordinates and signs at the real coordinates. Comparing with \eqref{c:e:kappa}, we obtain \eqref{c:e:scale}.
\end{proof}

In particular, suppose that all $|\alpha_i|$ and all $|\alpha_i-\alpha_j|$, $i\ne j$, lie between $X^{1/3-\tau}$ and $X^{1/3+\tau}$. Each $t_i-t_j$ is a sum or difference of two corresponding square roots, and multiplying by the complementary difference or sum gives a difference of the $\alpha_i$. Hence
\[
                |t_i-t_j|=X^{1/6+O(\tau)},\qquad
                |f'(t_i)|=X^{1/2+O(\tau)}
\]
for fixed $\tau>0$ and large $X$. Thus, after $V$ is rescaled to covolume one, the change from $L^\vee$ and its inverse have norms $X^{O(\tau)}$. Finally, since the three partitions of the four letters into pairs determine $K$, each quartic field excluded in \S\ref{c:s:application} costs at most one cubic field up to isomorphism.

\section{The index of a marked cubic element}\label{c:s:sieve}

Proposition~\ref{c:p:B} leaves us with the factors $m$ and $b$ of the index. In this section, we bound both of these factors for all short marks outside a small set of cubic fields. For this purpose we need only the first character, and hence only a pair of ternary quadratic forms.

\subsection{Two ternary forms from one character}

Let $K$ be a cubic field. We allow any nontrivial quadratic character $\chi$ of its narrow class group. The corresponding squareclass is unramified at every finite prime, and so all the finite valuations of its norm are even. Hence the norm is $\pm1$ modulo rational squares. By the calculation following \eqref{l:e:norm}, the norm of a local unit representative at $2$ is $1$ or $5$ modulo $8$, which excludes $-1$. Thus $\Nm(\chi)$ is a square.

We consider the pairing
\[
       J_\chi\times J_\chi\longrightarrow\OO_K/\Z,\qquad
                         (v,w)\longmapsto\chi vw\bmod\Z .
\]
It is integral, since $\chi J_\chi^2=\OO_K$. Choosing bases, we obtain a pair $A,C$ of integral symmetric ternary matrices.

We can recover $(K,\chi)$ from $A,C$ up to isomorphism, as follows. The first coefficient functional gives a nondegenerate product pairing on $K$, and so the second is the first after multiplication by some $u\in K$. Since the two functionals on $K/\Q$ are independent, we have $u\notin\Q$. Thus $A^{-1}C$ generates $K$ acting on the ternary space.

We identify this one-dimensional $K$-space with $K$. The functionals $A(1,\cdot)$ and $C(1,\cdot)$ have as their common kernel a line $\Q d$. If $1$ corresponds to $k$ in the original coordinate, then $d=r/(\chi k^2)$ for some $r\in\Q^\times$. Since $\Nm(\chi)$ is a square, the element $d\Nm(d)$ represents $\chi$ modulo squares, independently of the choice of the generator $d$.

\begin{lemma}\label{m:l:pencil}
For a cubic field $K$ and a nontrivial quadratic character $\chi$ of its narrow class group, let
\[
 L_\chi=D_K^{-1/6}\sqrt\chi\,J_\chi,\qquad
 H_3(\chi)=\max\{\lambda_3(L_\chi),\lambda_3(L_\chi^\vee)\},
 \qquad B(K)=\frac{D_K^{1/4}}{\lambda_1(\OO_K/\Z)} .
\]
Here $\lambda_i$ denotes the $i$th successive minimum, the dual is Euclidean, and $\OO_K/\Z$ carries the quotient metric. Then among the pairs $(K,\chi)$ with $X<D_K\le2X$ we have, for $V\ge1$,
\[
 \#\{H_3(\chi)\ge V\}\ll_\epsilon X^{1+\epsilon}/V^3,\qquad
 \#\{B(K)\ge V\}\ll_\epsilon X^{1+\epsilon}/V^2 .
\]
\end{lemma}

\begin{proof}
We set $T=X^{1/12}$ and $B=B(K)$, and we choose reduced bases of $\OO_K/\Z$ and $L_\chi$. At a real place where $\chi$ is negative, we identify the imaginary axis isometrically with $\R$. The first lattice has covolume $\asymp D_K^{1/2}$, and the second has covolume one. We may therefore take the two basis lengths in the first lattice to be of orders $D_K^{1/4}/B$ and $D_K^{1/4}B$, respectively, and we may write the three lengths in the second as
\[
                 s_1\asymp 1/L,\qquad s_2\asymp L/U,\qquad s_3\asymp U.
\]
Here $B,L,U\gg1$, $U\ll L^2$, $L\ll U^2$, and $H_3(\chi)\asymp\max\{U,L\}$ by duality.

Let $A,C$ be the two matrices described above, formed in the basis of $J_\chi$ corresponding to that of $L_\chi$, where we take the longer vector of the basis of $\OO_K/\Z$ first. The products of the $i$th and $j$th basis elements, multiplied by $\chi$, have lengths $O(D_K^{1/3}s_i s_j)$. Since the lengths of the corresponding coefficient functionals are $\asymp D_K^{-1/4}/B$ and $\asymp D_K^{-1/4}B$, we have
\[
                  |A_{ij}|\ll Ts_i s_j/B,\qquad
                  |C_{ij}|\ll TB s_i s_j .
\]
Now $A_{11}$ and $C_{11}$ cannot both vanish. Indeed, if $\chi v^2$ were rational for a nonzero $v$, then its cube, and hence $\chi v^2$ itself, would be a square, since $\Nm(\chi)$ is a square. Furthermore, $A$ is nonsingular by the nondegeneracy of the product pairing, and so neither its first row nor its upper left $2$ by $2$ block can vanish. We obtain, respectively,
\begin{equation}\label{m:e:three}
                 L^2\ll TB,\qquad BL\ll TU,\qquad BU^2\ll TL^2 .
\end{equation}
The first and third of these inequalities give $U\ll T$, and the first two give $L^3\ll T^2U$. Taking the determinant of $A$, we also obtain $B\ll T$.

We now fix dyadic ranges for $B,L,U$. The product of the twelve bounds on the independent entries of $A,C$ is $\asymp X$. By \eqref{m:e:three}, the only two bounds that can be small are those on $A_{11}$ and $A_{12}$. The number of integral pairs in the resulting box is therefore $\ll X(1+BL^2/T)(1+BU/T)$.
On the other hand, each pair $(K,\chi)$ gives rise to many such integral pairs. For each $i<j$, we may add $n_{ij}$ times the $i$th ternary basis vector to the $j$th, independently for all integers $|n_{ij}|\le s_j/s_i$. We may also replace $C$ by $C+nA$ for $|n|\le B^2$. All the resulting pairs lie in a fixed enlargement of the box. Since $A$ is nonsingular, replacing $C$ by $C+nA$ gives distinct translates of the cubic $\det(tA-C)$, and the stabilizer of a pair under ternary changes of basis has bounded order, by simultaneous diagonalization over a splitting field. Thus we obtain $\gg B^2\prod_{i<j}(s_j/s_i)\asymp B^2L^2U^2$
distinct representatives, each determining $(K,\chi)$. Expanding the box bound, we absorb $BU/T$ in $BL^2/T$, since $U\ll L^2$. Dividing by the multiplicity, we find that the number of pairs in the dyadic range is
\[
        \ll X\left(\frac1{B^2L^2U^2}+\frac1{TBU^2}+\frac1{T^2U}\right).
\]
Since $B\ll T$, this is $O(X/B^2)$. Also $L^2\ll TB$, and so the middle term is $O(1/(L^2U^2))$ inside the parentheses. Both $L^2U^2$ and $T^2U$ are $\gg\max\{L,U\}^3$, by the ordering of the minima and the bounds following \eqref{m:e:three}. Summing over the $O((\log X)^3)$ dyadic ranges, we obtain both assertions.
\end{proof}

\subsection{The index of the first mark}

Choosing the mark as the first basis vector exhibits $m$ as a greatest common divisor, and $b^2$ as the largest square dividing a ternary determinant.

\begin{prop}\label{c:p:index}
For each $\sigma>0$, there are $\nu,c>0$ such that, apart from $O_\sigma(X^{1-c})$ cubic fields with $X<D_K\le2X$, every nontrivial ordinary unramified character $\chi$ and every primitive $y\in J_\chi$ with $\|\sqrt\chi\,y\|\le X^{1/6+\nu}$ satisfy
\begin{equation}\label{c:e:smb}
                           m,b\le X^\sigma .
\end{equation}
\end{prop}
\begin{proof}
By Lemma~\ref{m:l:pencil}, there are $O_\nu(X^{1-c_1})$ pairs with either $H_3(\chi)>X^\nu$ or $B(K)>X^\nu$, for some $c_1>0$. We discard their underlying fields. In a reduced basis of $\sqrt\chi\,J_\chi$, the coordinates of $\sqrt\chi\,y$ are then $X^{O(\nu)}$ in absolute value. Since $y$ is primitive, two applications of B\'ezout's identity complete it to a basis with the same coordinate bound. We use this basis beginning with $y$, together with a reduced basis of $\OO_K/\Z$, to form $A,C$. The products have lengths $\ll X^{1/3+O(\nu)}$, and the coefficient functionals have lengths $\ll X^{-1/4+O(\nu)}$. Thus all twelve entries are bounded by $H=X^{1/12+C_0\nu}$ for some absolute $C_0$.

The first entries $A_{11},C_{11}$ are the coordinates of $\chi y^2$ modulo scalars. They are not both zero, as in the proof of Lemma~\ref{m:l:pencil}. We write $(A_{11},C_{11})=m(c,d)$ with $\gcd(c,d)=1$. Then
\begin{equation}\label{c:e:indexpoly}
                         |\det(cC-dA)|=a=b^2a_0 .
\end{equation}
Indeed, the primitive combination of coefficient functionals killing $\chi y^2$ is $\pm\ell$, and the determinant of $\ell(\chi vw)$ on $J_\chi$ has absolute value $a$, by the matrix $G_\ell$ in Section~\ref{l:start} and the equality $\Nm(\chi)(\Nm J_\chi)^2=1$.

We now show that, for $Z\ge1$, the number of pairs of matrices in this box with nonzero determinant in \eqref{c:e:indexpoly} and either $m>Z$ or $b>Z$ is $O_\epsilon(H^{12+\epsilon}/Z)$. The first condition costs $O(H^{10}\sum_{m>Z}(H/m)^2)=O(H^{12}/Z)$. For the second, we fix the two initial entries, and we let $h=\max(|c|,|d|)$ and $R=2hH$. We write
\[
          cC-dA=\begin{pmatrix}0&u&v\\u&s&w\\v&w&t\end{pmatrix},
       \qquad n=-u^2t+2uvw-v^2s .
\]
Each of the five entries is bounded by $R$ and has $O(H/h)$ lifts to the corresponding two entries of $A,C$, since any two lifts differ by a multiple of $(c,d)$.

We claim that, for each fixed $n\ne0$, there are $O_\epsilon(R^{2+\epsilon})$ such quintuples. We suppose first that $uv\ne0$, and we write $(u,v)=g(U,V)$ with $\gcd(U,V)=1$. Then $g^2\mid n$. Reducing the equation for $n/g^2$ modulo $|V|$ and $|U|$ determines $t$ and $s$ in the respective residue classes, and these determine $w$. Summing $O(R^2/|UV|)$ over $1\le |U|,|V|\le R/g$, and then over $g^2\mid n$, gives the bound by the divisor estimate, since $|n|\ll R^3$. If $u=0$, then $v^2\mid n$, $s$ is determined, and $w,t$ are free. The case $v=0$ is the same.

At most $O(\sum_{b>Z}R^3/b^2)=O(R^3/Z)$ nonzero values of $n$ are divisible by such a square. Including the lifts and the $O(H^2)$ initial choices, we obtain the bound
\[
          \ll_\epsilon H^2\max_{1\le h\le H}
            (H/h)^5(2hH)^{5+\epsilon/2}/Z
                    \ll_\epsilon H^{12+\epsilon}/Z .
\]
Taking $Z=X^\sigma$, and taking $\epsilon,\nu$ sufficiently small in terms of $\sigma$, we obtain the proposition, since each pair of matrices determines the field.
\end{proof}

\section{Application to the two orthogonal lattices}\label{c:s:application}

We now return to the two lattices $U$ and $\Gamma_\zeta$ of \S\ref{l:s:plane}. For the latter, we must control the shape of a rank-four quotient. In this section, we express this quotient as a tensor product of two binary lattices, one for each mark, and we then bound all of the lattices in question outside a small set of exceptional fields.

\subsection{The marks and the two metrics}

For independent ordinary quadratic characters $\chi,\chi'$, we take primitive marks $z\in L_\chi$ and $z'\in L_{\chi'}$, as in Lemma~\ref{m:l:pencil}.
Thus $\alpha=D_K^{1/3}z^2$, and $D_K^{1/6}z'=\sqrt{\chi'}\,q l$ with $l$ primitive in $M$ and $q\mid b$, by \eqref{l:e:y}. We write $\hat z=z/\|z\|$, and similarly for $z'$. We define
\begin{equation}\label{c:e:angles}
 d(z)=\min_{i<j}|\hat z_i^2-\hat z_j^2|,\qquad
 e(z)=\min_i|\hat z_i|,\qquad
 j(z,z')=|\det(1,\hat z^2,(\hat z')^2)|.
\end{equation}
Here $d$ measures the separation of the squared coordinates, $e$ the smallest absolute coordinate, and $j$ the independence of the two squares modulo scalars. We fix an integral lift, and we suppose that $j(z,z')>0$. In the metric \eqref{c:e:metric} we then have, for $\{i,j,k\}=\{1,2,3\}$,
\begin{align}
 a_0&=\frac{D_K^{1/2}}{m^3b^2}\prod_{i<j}|z_i^2-z_j^2|,&
 |\ell_i|&=\frac{D_K^{-1/6}}{m}|z_j^2-z_k^2|,\label{m:e:ell}\\
 |c_l|&=\frac{D_K^{1/6}}{mq^2}|\det(1,z^2,(z')^2)|,&
 \|l\|^2&=\frac{2D_K^{1/3}}{q^2}\sum_i|\ell_i|\,|z'_i|^2.\label{c:e:lscale}
\end{align}
Indeed, the absolute Vandermonde determinant of $\alpha$ is $m^3 b^2 a_0\sqrt{D_K}$, and $|\ell(v)|=|\det(1,\alpha,v)|/(m\sqrt{D_K})$ by primitivity; we apply the latter formula to $c_l=-\ell(\chi' l^2)$.

We use the quotient metric on $W=U/\Z l$ and the dual metric on $W^*$. For $K_2=M/\Z l\subset W$, we have
\[
       d_l=\covol K_2=\frac{\sqrt{8a_0}}{\|l\|},\qquad
       \rho_l=\sqrt{|c_l|},\qquad C_l=\rho_l\sqrt{d_l}.
\]
Here we use the fact that the wedge pairing relative to \eqref{c:e:metric} is an orthogonal involution of signature $(3,3)$ preserving the two summands, so that \eqref{l:e:dual} gives $\covol M=\sqrt{8a_0}$.

\subsection{The middle quotient and the projected lattices}\label{m:s:binary}

For the split pairing on $\Gamma_\zeta$, we take the orthogonal complement of the isotropic lattice in Proposition~\ref{l:p:planes} and divide by that lattice. In order to compute this quotient, it is convenient first to rescale and straighten the graph.

We choose a basis $L=(l,L_2,L_3)$ of $M$, and we let $w_0$ be the image of $L_2\wedge L_3$ in $\Wdg^2 W$. We set
\[
         Z=\phi_l^{-1}S,\qquad r_0=t/(2a_0),\qquad Z_0=Z-r_0w_0 .
\]
For $\zeta=Z\bmod\Wdg^2 W$, we rescale \eqref{l:e:Gamma} by setting
\begin{equation}\label{c:e:Gamma}
           \Gamma=\diag(\rho_l I,\rho_l^{-1}I)\Gamma_\zeta .
\end{equation}
In this lattice, the shear $(a,\xi)\mapsto(a-\rho_l^2Z_0\xi,\xi)$ replaces $Z$ by $r_0w_0$. It takes the prescribed isotropic lattice to $\mathcal P=(0,\rho_l^{-1}M')$, since $M'$ annihilates $K_2$. The restriction map $W^*\to K_2^*$ is onto, with kernel $M'$, by primitivity. In the sheared lattice, the quotient $\mathcal P^\perp/\mathcal P$ for the split pairing, with its Euclidean quotient metric, is therefore
\begin{equation}\label{c:e:middle}
   \{(\rho_l(v+r_0 w_0\xi),\rho_l^{-1}\xi):v\in K_2,\ \xi\in K_2^*\}.
\end{equation}

For a primitive vector $u$ of a unimodular ternary lattice $\Lambda$, let $\pi_u$ denote the orthogonal projection perpendicular to $u$. The lattice $Q(\Lambda,u)=\|u\|^{1/2}\pi_u\Lambda$
is unimodular, since $\pi_u\Lambda$ has area $1/\|u\|$.

\begin{prop}\label{c:p:middle}
The lattice \eqref{c:e:middle} is isometric to $\TT_{\chi'}\otimes\TT_\chi$, where
\begin{equation}\label{f:binary}
      \TT_{\chi'}=d_l^{-1/2}K_2,\qquad
      \TT_\chi=\begin{pmatrix}C_l&r_0 C_l\\0&C_l^{-1}\end{pmatrix}\Z^2.
\end{equation}
Moreover, a linear map $A_z$ takes the sublattice of $\TT_\chi$ generated by the first column and twice the second onto a sublattice of index $m^3b^2=I/a_0$ in $Q(L_\chi,z)$, where $I=[\OO_K:\Z[\alpha]]$.
\end{prop}
\begin{proof}
Contraction by $w_0$ identifies $K_2^*$ with $K_2$ and multiplies lengths by $d_l$. Applying $w_0/d_l$ in the second coordinate of \eqref{c:e:middle}, we obtain the tensor product.

We write $\widetilde z=D_K^{1/6}z$ and $\widetilde z^\#=e_3(T_0)/\widetilde z$, with the sign of Proposition~\ref{l:p:binary}, and we define $A_z$ by
\begin{equation}\label{m:e:map}
 (C_l,0)\longmapsto D_K^{-1/6}\|z\|^{1/2}\pi_z(\widetilde z^\#),\qquad
 (0,2/C_l)\longmapsto D_K^{-1/6}\|z\|^{1/2}\pi_z(\widetilde z^3)/a_0 .
\end{equation}
Since $2r_0=t/a_0$, the two generators map to the normalized projections in \eqref{l:e:binary}. This gives the index for every lift. Indeed, adding $D(L)/2$ to $S$ leaves $T_0$ fixed and increases $r_0$ by $1/2$, which adds the first generator to the second.
\end{proof}

\subsection{Bounds outside the exceptional fields}

We fix $0<\tau<1/10$, we set $H=X^{1/12}$, and we take $X<D_K\le 2X$. For $h>0$ sufficiently small in terms of $\tau$, we say that a marking is \emph{admissible} if
\begin{equation}\label{f:admiss}
 X^{-h}\le\|z\|,\|z'\|\le X^h,\quad mb\le X^h,\quad
 d(z),d(z'),e(z),e(z'),j(z,z')\ge X^{-h}.
\end{equation}
For such a marking, size equalities with $X^{O(h)}$ or $X^{O(\tau)}$ give both upper and lower bounds, up to absolute constants. Equations \eqref{m:e:ell}--\eqref{c:e:lscale} then give
\begin{equation}\label{c:e:scales}
 a_0=H^6 X^{O(h)},\qquad |\ell_i|=H^{-2} X^{O(h)},\qquad
 \rho_l,\|l\|=H X^{O(h)},\qquad C_l=H^2 X^{O(h)} .
\end{equation}

We exclude the cubic fields with $H_3(\chi)>X^\tau$ for any nontrivial narrow character $\chi$, as well as the cubic resolvents of the quartic exceptions in Theorem~\ref{c:t:cusp} with gap exponent $\tau$. By Lemma~\ref{m:l:pencil} and that theorem, this costs $O_\tau(X^{1-c})$ fields for some $c>0$.

We first consider $U$. Since $|\alpha_i|,|\alpha_i-\alpha_j|=X^{1/3+O(h)}$ for $i\ne j$, and since $2^8m^6b^4\le X^{\tau/5000}$ for small enough $h$ and large $X$, we can apply Theorem~\ref{c:t:cusp} to $(4\kappa,J)$ by Proposition~\ref{c:p:B}, including its nonscalarity assertion for the first gap. This gives a reduced basis of the normalized $V$ with both the basis and its inverse of size $X^{O(\tau)}$. By \eqref{c:e:scale} and duality, the same holds for $L$ in Proposition~\ref{c:p:spin}, and its exterior square gives the same for $U$.

For the middle quotient, we use the bound on $H_3$ for each of the three characters to obtain such bases of $L_\chi,L_{\chi'},L_{\chi\chi'}$. For $M/H,M'/H$, we have enlarged the latter two lattices by index $b$ and scaled the coordinates by $D_K^{1/6}\sqrt{2|\ell_i|}/H=X^{O(h)}$. An enlargement lies between the original lattice and its multiple by $1/b$, and so reduced bases have the same bounds. We can choose bases of $M/H$ and $L_\chi$ beginning with $l/H$ and $z$, respectively, by the completion used in the proof of Proposition~\ref{c:p:index}. Projection gives the bounds for $K_2/H$ and $Q(L_\chi,z)$, and hence also for $\TT_{\chi'}$.

Finally, we consider $\TT_\chi$. Since $|(\widetilde z^\#)_i|=|\widetilde z_j\widetilde z_k|$ for distinct $i,j,k$, the two images in \eqref{m:e:map} have lengths at most $H^2 X^{O(h)}$ and $H^{-2}X^{O(h)}$, respectively. Dividing by $C_l$ and $2/C_l$ and using \eqref{c:e:scales}, we obtain $\|A_z\|\le X^{O(h)}$. Twice any nonzero vector of $\TT_\chi$ maps into $Q(L_\chi,z)$, and so $\lambda_1(\TT_\chi)\ge X^{-O(\tau)}$. Unimodularity then gives the required basis and inverse bounds for this last factor as well.

\section{Equidistribution of the orthogonal periods}\label{p:start}
Proposition~\ref{l:p:planes} requires us to count primitive vectors $l$ in $U$ and, for each $l$, isotropic three-spaces in $\Gamma_\zeta$. The two counts are linked, since $\Gamma_\zeta$ is constructed from $W=U/\Z l$ by \eqref{l:e:Gamma}. In this section, we determine the joint distribution of the two lattices after $l$ has been carried to a fixed direction.

\subsection{The two spaces of lattices}

We fix a primitive vector $l\in U$, and we set $c=c_l=\Pf(l)\ne0$, $C=|c|$, $\sigma=\sgn c$. There are $32C^3$ choices for $\zeta\in\mathcal Z_l$, by \eqref{l:e:phi}. We write $ij=e_i\wedge e_j$ and $J=12+\sigma\,34$.
We choose $g\in\SL_4(\R)$ carrying $l$ to $\sqrt C J$ in its second
exterior power, and we set
\[
 E=J^\perp\subset U_\R,\qquad V=E\oplus E^*,\quad
                         Q(x,\xi)=\xi(x).
\]
We identify $U_\R/\R J$ with $E$ by orthogonal projection, so that $g$
induces an isomorphism $\bar g:W_\R\to E$. The two lattices whose
distribution we study are
\begin{equation}\label{p:e:lattices}
       \Lambda_1=(\Wdg^2 g) U,\qquad
       \Lambda_2=\diag(\sqrt C\,\bar g,C^{-1/2}\bar g^{-t})
                        \Gamma_\zeta .
\end{equation}
The factors $\sqrt C$ and $1/\sqrt C$ are those of \eqref{c:e:Gamma}. We let the groups act on lattices on the left, and on frames on the right, as in \S\ref{f:frames}.

Let $G_1=\SO(U_\R)^\circ$, $G_2=\SO(Q)^\circ$, and $G=G_1\times
G_2$, where the circle denotes the identity component. We write
$\cX_i$ for the quotient of $G_i$ by the stabilizer of the standard
split unimodular lattice, and $\cX=\cX_1\times\cX_2$. In $V$, we take
the standard lattice to be the one given by the image of $U$ in $U_\R/\R J$
and its dual. A choice of integral hyperbolic bases, with component
fixed, realizes \eqref{p:e:lattices} as a point of $\cX$; components
can be adjusted by integral isometries of hyperbolic planes.

The ambiguity in $g$ is the real symplectic group of $J$.
Its image $H$ in $G$ is given by
\[
   h\longmapsto
     \big(1_{\R J}\oplus h,\ \diag(h,h^{-t})\big),\qquad
                         h\in \SO(E)^\circ.
\]
Thus the pair $(l,\zeta)$ determines a single $H$-orbit, which we call its \emph{period}. This orbit has finite invariant volume. To see this, we note that the stabilizer of $l$ in $\SL_4$ is a rational symplectic group, and that a finite-index subgroup of its integral points fixes $\zeta$, and hence preserves $\Gamma_\zeta$ under the quotient and dual actions. The assertion then follows by the arithmetic lattice theorem.

\subsection{The estimate}

By a \emph{cover of level $Q_0$}, we mean a connected congruence cover obtained
by fixing the bases modulo $Q_0$, or a quotient of such a cover. We
also allow fixed commensurable choices of the integral groups.
On the base, we use the height
\[
        \mathcal H(\Lambda_1,\Lambda_2)
         =1+\lambda_1(\Lambda_1)^{-1}+\lambda_1(\Lambda_2)^{-1},
\]
where $\lambda_1$ denotes the shortest Euclidean length. On covers, we use
the height of the image, and for commensurable choices we use the maximum
of the base heights over the fixed common cover. Let $\|f\|_j$ denote the supremum of the absolute values of $f$ and
of its derivatives of orders at most $j$ along a fixed basis of
the Lie algebra. The main result of this section is the following theorem.

\begin{thm}\label{p:t:periods}
There are constants $\delta,A>0$ and an integer $j\ge1$ with the following property. For each primitive $l\in U$ with $C=|\Pf(l)|\ne0$ and all but $O(C^{3-\delta})$ residues $\zeta\in\mathcal Z_l$, we have
\begin{equation}\label{p:e:main}
       \left|\int f\,d\mu-\int f\,d\nu\right|
            \ll C^{-\delta}(Q_0R)^A\|f\|_j .
\end{equation}
Here $R\ge2$, $f$ is smooth and supported where $\mathcal H\le R$
on a cover of level $Q_0$, $\mu$ is the invariant probability measure on any lift of the period of $(l,\zeta)$, and $\nu$ is the invariant probability
measure on the connected quotient containing it. The exceptional
set is independent of $Q_0,R$ and $f$. The assertion holds also on
each factor separately.
\end{thm}

In order to apply Wieser's theorem \cite{W}, we must bound from below the discriminants of our period and of the proper intermediate orbits; this is done in \S\ref{p:s:disc}. In the second factor, $E$ and $E^*$ are isomorphic as $H$-modules, and so the centralizer is infinite. We first isolate two arithmetic quantities attached to $\zeta$, and we then show why they suffice to bound all of these discriminants.

\subsection{The lattice in ten variables}\label{p:s:graph}

By the theory of elementary divisors, we may carry $l$ to $12+c\,34$ by an element of $\SL_4(\Z)$, and we fix one such change for each $l$. It transports the residues bijectively and preserves the corresponding periods. We use $13,14,23,24,34$ as a basis of $W$, and we set
\[
    J_2=\mat{0}{1}{-1}{0},\qquad
    E_0=\la13,14,23,24\ra_\R,\qquad h_0=12-\sigma\,34 .
\]
Then $E=E_0\perp\R h_0$. We identify $E$ with $E^*$ by means of its
bilinear form. On $E_0=\R^2\otimes\R^2$, the matrix of this form is
$-J_2\otimes J_2$. The projection of $34$ to $E$ is
$-\sigma h_0/2$.

In order to enumerate the residues, we invert $\phi_l$. For a symmetric matrix $s=(s_{ij})$, the first four rows and columns of $\phi_l^{-1}(s)$ give
\begin{equation}\label{p:e:four}
     \tfrac12\diag(s_{11}J_2,s_{22}J_2)
       +\frac1{2c}\mat{0}{S_0}{-S_0^t}{0},\qquad
      S_0=\mat{s_{33}}{s_{34}+cs_{12}}{s_{34}-cs_{12}}{s_{44}} .
\end{equation}
The first four entries of the last column are, respectively,
$s_{13},s_{14},s_{23},s_{24}$. These formulas follow on substituting
the coordinate vectors in the formula for $\phi_l$, and they also recover the equality $|\det\phi_l|=32C^3$ of \eqref{l:e:phi}. Since the two off-diagonal entries of $S_0$ differ by $2cs_{12}$, we may take $S_0$ to be symmetric modulo $2c$. Absorbing the
sign of $c$, we find that the complete list of residues in the first four
coordinates is
\begin{equation}\label{p:e:res}
     \tfrac12\diag(e_1J_2,e_2J_2)
             +\frac1{2C}J_2\otimes S,\qquad
     e_1,e_2\in\{0,1\},\quad S\in\Sym_2(\Z/2C\Z) ,
\end{equation}
where $\Sym_2$ denotes the symmetric two-by-two matrices. Thus $Z=S J_2\bmod C$
is uniform on the traceless two-by-two matrices modulo $C$.
Each such matrix has exactly $32$ preimages, also when $C$ is even.

We now take $g=\diag(C^{1/4},C^{1/4},C^{-1/4},C^{-1/4})$ in
\eqref{p:e:lattices}. On the line of $h_0$ and its partner, the
lattice $\Lambda_2$ is the fixed hyperbolic plane with generators
$(-\sigma h_0/2,0),(0,h_0)$. On the other eight dimensions, we
multiply the first four coordinates by two. The resulting lattice
is contained in
\begin{equation}\label{p:e:core}
 \mathcal L_Z=C^{-1/2}\{(u,v)\in\Z^4\oplus\Z^4:
                        u\equiv (I_2\otimes Z)v\bmod C\}
\end{equation}
and contains $2\mathcal L_Z$. Indeed, for the lower coordinates
$v$, the upper coordinates before this multiplication have numerator
$Cw+C\zeta(-J_2\otimes J_2)v$, with $w\in\Z^4$. Equation
\eqref{p:e:res} proves the asserted inclusion, and fixing $v$
leaves a coset of $2C\Z^4$ in the upper numerator. Doubling a
vector satisfying \eqref{p:e:core} therefore gives the reverse
inclusion, with the stated factor of two. This describes the lattice
with bounded index at two, uniformly in the valuation of $C$.

We need the size of the kernel of $Z$ and the shortest linear relation satisfied by $d=\det Z\bmod C$. Let $L$ be the first minimum, in the maximum norm, of
\[
              \mathcal B_d=\{(s,t)\in\Z^2:s+td\equiv0\bmod C\},
\]
and let
\[
  k_Z=\#\ker(Z:(\Z/C\Z)^2\to(\Z/C\Z)^2),\qquad
  L_*=\max\{1,\min\{L,C/k_Z\}\}.
\]
We have $1\le L_*\le L\ll\sqrt C$, since $\mathcal B_d$ has index $C$.
If the entries of $Z$ generate the unit ideal modulo $C$, then
$k_Z=\gcd(d,C)$ by elementary divisors, so that $(0,C/k_Z)\in\mathcal B_d$
and $L_*=L$.

For \emph{every} residue, we prove, in the notation of Theorem~\ref{p:t:periods} and for some $\delta'>0$, that
\begin{equation}\label{p:e:every}
             |\mu(f)-\nu(f)|\ll L_*^{-\delta'}(Q_0R)^A\|f\|_j .
\end{equation}
For the summation in Section~\ref{f:periods}, we need the mean of this bound, which is supplied by the following lemma.

\begin{lemma}\label{p:l:tail}
Let $\zeta$ be chosen uniformly in $\mathcal Z_l$. Then for $1\le Y<C$ we have
\begin{equation}\label{p:e:tail}
                \Pr(L_*\le Y)\ll_\eps Y^2 C^{-1+\eps}.
\end{equation}
Consequently,
\begin{equation}\label{p:e:average}
      \frac{1}{32C^3}\sum_{\zeta\in\mathcal Z_l}L_*^{-\beta}
                      \ll_{\beta,\eps} C^{-\beta/2+\eps}
                      \qquad(0<\beta<2).
\end{equation}
\end{lemma}
\begin{proof}
Modulo any divisor $b$ of $C$, the probability that $d$ takes
a given value is $O_\eps(b^{-1+\eps})$. To see this, we write $d=-u^2-vw$ and sum
the bound $\gcd(v,b)$ for the number of choices of $w$ over $u,v$
modulo $b$. Now a nonzero $(s,t)\in\mathcal B_d$ of length at most
$Y$ has $t\ne0$. For fixed $t$, let $a=\gcd(t,C)$. Then $a\mid s$,
and so there are at most $1+2\lfloor Y/a\rfloor\ll Y/a$ choices of $s$,
including zero, since $a\le |t|\le Y$. Each such choice prescribes $d$ modulo $C/a$.
Summing over $t$, we obtain the required bound for $\Pr(L\le Y)$.

For a column $v$ modulo $C$ with $\gcd(v_1,v_2,C)=b$, the probability
that $Zv=0$ is $(b/C)^2$. Indeed, modulo $C/b$ the evaluation of a
traceless matrix at the primitive column $v/b$ is onto, as one sees
locally using a unit entry. There are at most $(C/b)^2$ such columns.
Thus $\EE k_Z\le\sum_{b\mid C}1$, whence
$\Pr(k_Z\ge C/Y)\ll_\eps YC^{-1+\eps}$. This proves \eqref{p:e:tail}.
Summing over dyadic intervals up to $\sqrt C$, we obtain \eqref{p:e:average}.
\end{proof}

We write $V_+=E\oplus0$ and $V_-=0\oplus E$, identifying $E^*$ with $E$.
The following lemma explains the occurrence of $k_Z$ and $L$.

\begin{lemma}\label{p:l:graph}
If $L_*>1$, then both $\Lambda_2\cap V_\pm$ have covolume $\gg L_*^2$
in $V_\pm$. Moreover, every nonzero traceless endomorphism of $V$ commuting with
$H$ and carrying $\Lambda_2$ into itself has norm $\gg L$.
\end{lemma}
\begin{proof}
In \eqref{p:e:core}, the two intersection covolumes are $C^2$ and
$C^2/k_Z^2$, since in the second space $v$ runs over two copies of the
kernel modulo $C$. The bounded factors incurred in passing to $\Lambda_2$ give
the first assertion.

By the absolute irreducibility of the standard representation of $\SO(E)$,
a traceless endomorphism commuting with $H$ has the form
$\left(\begin{smallmatrix}rI&sI\\tI&-rI\end{smallmatrix}\right)$.
In the given basis of the fixed hyperbolic plane, integrality
gives $r,2s,t/2\in\Z$. Doubling the first four coordinates
conjugates the action on the remaining eight to one with coefficients
$r,2s,t/2$. Twice this conjugate preserves $\mathcal L_Z$, by the
two inclusions at \eqref{p:e:core}. Applying the resulting matrix,
which has integral coefficients $(r',s',t')=(2r,4s,t)$, to the graph
of $Z$ and using the identity $Z^2=-dI$, we obtain
\begin{equation}\label{p:e:comm}
                    (s'+t'd)I+2r'Z\equiv0\bmod C .
\end{equation}
If $r'=0$, then $(s',t')$ is a nonzero vector of $\mathcal B_d$.
Otherwise, subtracting the trace times $I$ from twice the left side
gives $4r'Z\equiv0\bmod C$, and multiplying by the adjugate shows that
$(0,4r')\in\mathcal B_d$. In either case, the norm is $\gg L$.
\end{proof}

\subsection{Intermediate Lie algebras}\label{p:s:alg}

We now show that a proper intermediate group in the second factor always gives rise to one of the two objects of Lemma~\ref{p:l:graph}. We write $\Lieh=\mathfrak{so}(E)$, and we let $*$ denote adjunction for the form on $E$. Thus
\[
 \Lie G_2=
 \left\{\mat{P}{X}{Y}{-P^*}:P\in\End(E),\ X,Y\in\Lieh\right\},
 \qquad
 \Lieh\ \longrightarrow\ \Lie G_2,\quad
                       A\longmapsto\diag(A,A).
\]

\begin{lemma}\label{p:l:alg}
Let $\Liem$ be a proper Lie subalgebra of $\Lie G_2$ containing
$\Lieh$. Then at least one of the following holds.
\begin{enumerate}
\item A nonzero traceless endomorphism of $V$ commutes with
$\Liem$.
\item The span of the images on $V$ of the kernel of the form
$\Tr(AB)$ on $\Liem$ is $V_+$ or $V_-$.
\end{enumerate}
\end{lemma}

\begin{proof}
Under $\Lieh$, the diagonal blocks are the direct sum of the
skew-adjoint, traceless self-adjoint and scalar matrices. These
are pairwise inequivalent absolutely irreducible representations,
of dimensions $10,14,1$. This is the usual decomposition of the
tensor square of the standard orthogonal representation in dimension
five. In particular, the exterior square is the adjoint representation
of a simple Lie algebra, and the symmetric square is the sum of
the invariant line and the irreducible space of harmonic quadratics.
The two other blocks each afford the adjoint representation.

By complete reducibility, we may work in the three adjoint copies
separately from the other types. The entire diagonal copy lies in
$\Liem$, and so we can subtract the diagonal component of each vector
in this isotypic part. Schur's lemma then gives an off-diagonal
summand $\Lieh\otimes L$ for some $L\subset\R^2$.
If $L=0$, then the endomorphism $\diag(I,-I)$ proves (i).
If $L=\R^2$, then bracketing the two skew blocks gives diagonal blocks
with $P$ in the span of products of skew-adjoint matrices. These
products span $\End(E)$, as one sees over $\C$ by multiplying
the elementary skew matrices in an orthonormal basis. This
contradicts the properness of $\Liem$.

It remains to consider the case in which $L$ is the span of a single vector $(a,b)$. Suppose first that $ab\ne0$.
A self-adjoint diagonal block $P$ brackets with the off-diagonal
pair $(aX,bX)$ to give $(a(PX+XP),-b(PX+XP))$.
Thus $PX+XP=0$ for all $X\in\Lieh$. It follows that $P$ commutes with all
products of two such $X$, and so is scalar, whence $P=0$.
The endomorphism with zero diagonal and off-diagonal blocks
$aI,bI$ then commutes with $\Liem$, which proves (i).

Finally, if $ab=0$, then the off-diagonal part has just one block, and
it lies in the kernel of the trace pairing. That pairing is nondegenerate
on the diagonal part, since its restrictions to the three summands
above are nondegenerate and orthogonal. The images of the single
skew block span the corresponding copy of $E$.
\end{proof}

For $G_1$, the stabilizer of $J$ is a maximal connected proper
subgroup; indeed, the complement of its Lie algebra in
$\mathfrak{so}(U_\R)$ is the irreducible standard module $E$.
We also use the fact that every proper Lie subalgebra of
$\Lie G$ projects properly to at least one factor. For otherwise the
kernels of the projections would give ideals in the opposite simple
factors, and a proper subalgebra surjecting onto both factors would be the
graph of an isomorphism, whereas the dimensions of the two
factors are $15$ and $45$.

\subsection{The discriminants of the periods}\label{p:s:disc}

We recall the form of Wieser's theorem that we use. Let
$G'$ be one of $G_1,G_2,G$, and let $H'$ be the image of $H$.
We use the integral Lie lattice given by the endomorphisms of the
standard lattice in the defining representation, and the direct
sum of these lattices for the product. A change to any fixed
commensurable Lie lattice affects the bounds below by bounded
factors. At a point $x$, the Lie lattice is transported by the
adjoint action to $\Lieg_x$. For example, at a point represented
by $\Lambda_2$, this is $\Lie G_2\cap\End_\Z(\Lambda_2)$.
In the right-action notation of \cite[Theorem~1.2]{W}, we write
$x=\Gamma g$, and we consider a containing orbit $\Gamma M(\R)g$,
where $M$ is a proper connected rational subgroup whose radical
is unipotent. Inverting gives the left-action lattice
$\Lieg_x=\Ad(g^{-1})\Lieg_{\Z}$. The tangent algebra
$\Liem=\Ad(g^{-1})\Lie M(\R)$ is rational for this lattice, and it
contains $\Lie H'$ by the inclusion of orbits. Its discriminant, in the convention of
\cite[Section~2.4.1]{W}, is
\begin{equation}\label{p:e:disc}
               \|\mathbf v_\Liem\|,\qquad
               \mathbf v_\Liem
                  =\bigwedge \text{a basis of }\Liem\cap\Lieg_x .
\end{equation}
Indeed, the transported primitive exterior vector is the wedge of
a basis of the saturated intersection, up to sign. We note that this norm is unchanged on moving $x$ by $H'$ with $\Liem$ fixed,
since the determinant of $H'$ on $\Liem$ is one.

Suppose that \eqref{p:e:disc} is at least $D_0$ for every proper
intermediate group required in that theorem, including $H'$
itself. Then, for the invariant probability measure $\mu_x$ on the periodic
$H'$-orbit of $x$, the theorem gives
\begin{equation}\label{p:e:wieser}
       |\mu_x(f)-\nu(f)|
       \ll D_0^{-\eta}\,\min\htL(H'x)\, \mathcal S_j(f)
\end{equation}
for some $\eta>0$ and $j\ge1$, on the fixed level-one quotient,
where $\nu$ denotes its invariant probability measure. The hypotheses of the theorem are satisfied: the groups
are connected real components of semisimple rational groups, and
the acting group is connected semisimple without compact factors.
Moreover, its projection to each simple factor of the ambient group is nontrivial,
so that it lies in no proper normal rational subgroup, as \cite{W} requires.
We use the estimate on the component of the full arithmetic
quotient containing $x$. The height and Sobolev norms on the
right are those of \cite[Section~2.2]{W}. In our notation, we have
\begin{equation}\label{p:e:ht}
       \htL(x)\ll\mathcal H(x)^{O(1)},\qquad
       \mathcal S_j(f)\ll R^{O_j(1)}\|f\|_j
                  \quad(\mathcal H\le R\text{ on }\operatorname{supp} f).
\end{equation}
Indeed, a unimodular lattice of shortest length at least $R^{-1}$
has a basis and an inverse basis of norm $R^{O(1)}$, by the successive
minima theorem, and thus any nonzero element of its integral Lie
lattice has norm $\gg R^{-O(1)}$. The second inequality follows
from the definition by height-weighted derivatives and finite
volume. In particular, the stated support is compact, by the properness
of $\htL$. We use \eqref{p:e:wieser} only at level one.

The following lemma controls the height factor in \eqref{p:e:wieser}.

\begin{lemma}\label{p:l:nondiv}
If $L_*>1$, then we can choose $g$ in \eqref{p:e:lattices}
so that both lattices have shortest length bounded below by an
absolute positive constant.
\end{lemma}
\begin{proof}
We first check that every nonzero
$H$-invariant subspace that is rational with respect to its lattice has
intersection covolume $\gg1$. This is immediate for a nondegenerate
subspace, since its Gram determinant is a nonzero integer. In the
first representation, the summands $\R J$ and $E$ are inequivalent
irreducibles. In the second, each nonzero proper invariant subspace
is of the form $\{(av,bv):v\in E\}$ for some $(a,b)\ne(0,0)$, by
absolute irreducibility. Thus the only degenerate subspaces to
consider are $V_\pm$, and to these Lemma~\ref{p:l:graph} applies.

We now apply Kleinbock's quantitative nondivergence theorem
\cite[\S1 and Theorem~2.2]{Kleinbock}. Let $h(\mathbf t)$ be a product
of a fixed set of one-parameter unipotent subgroups generating $H$,
with a separate parameter for each; we may take the images of the
root groups of $\Sp_4$. For any primitive sublattice of either lattice,
let $w$ be the exterior product of a basis. The coordinates of
$h(\mathbf t)w$ are polynomials of bounded degree, and so the functions
$\mathbf t\mapsto\|h(\mathbf t)w\|$ are uniformly good in the sense
of \cite{Kleinbock}.
If this vector is constant, then varying one parameter at a time shows that
$H$ fixes $w$, and hence $\|w\|\gg1$ by the preceding paragraph.
Otherwise, its norm is unbounded. Since only finitely many such $w$
have norm below one at the origin, on a sufficiently large common ball
the supremum of every one of these norms is bounded below by the
same absolute positive constant. Applying the theorem with Lebesgue
measure to each lattice, we find that, for an absolute $\epsilon>0$,
the parameters for which its shortest length is less than $\epsilon$
occupy less than half of the ball.
\end{proof}

We now bound the discriminants from below at such a point.

\begin{lemma}\label{p:l:disc}
Let $x$ be a point of the period of $(l,\zeta)$ at which both lattices admit bases and inverse bases of bounded norm. Let $\Liem$ be a proper Lie subalgebra of $\Lie G$ containing $\Lie H$ and rational at $x$, and let $D=\|\mathbf v_\Liem\|$ be as in \eqref{p:e:disc}. Then
\[
                       L_*\ll(1+D)^{O(1)}.
\]
The same holds with $G_1$ or $G_2$ in place of $G$.
\end{lemma}
\begin{proof}
In these bases, the coordinates of $\mathbf v_\Liem$
are integers of size $O(D)$. Row reduction using a nonzero minor
therefore gives integral matrices of size $(1+D)^{O(1)}$ spanning
$\Liem$ over $\R$, and projecting these matrices gives the same bounds
in each factor. By taking minors, we obtain the same bounds for
integral vectors spanning the kernel of any linear system of bounded
size with such coefficients.

At least one projection of $\Liem$ is proper, by the remark following
Lemma~\ref{p:l:alg}. Suppose that the first projection is proper. By maximality, it is
the Lie algebra of the stabilizer of $J$. Solving the fixed-vector
equations, we obtain a nonzero integral vector of size $(1+D)^{O(1)}$
on the line of $J$. The primitive lattice vector on this line is
$\sqrt C J$, by the primitivity of $l$. Hence
$L_*\ll\sqrt C\ll(1+D)^{O(1)}$.

Suppose now that the second projection is proper. We apply Lemma~\ref{p:l:alg}.
In case (i), solving the commutation and trace equations gives a
nonzero traceless commuting endomorphism preserving the lattice, of
norm $\ll(1+D)^{O(1)}$. In case (ii), solving for the kernel of the
trace pairing and taking independent columns of its spanning matrices
gives five independent lattice vectors in $V_+$ or $V_-$ of the same
size, and their wedge bounds the intersection covolume from above.
The endomorphism in (i) is unchanged under conjugation by $H$,
and the covolumes in (ii) are unchanged along the orbit, since $H$
acts with determinant one on each $V_\pm$. Thus Lemma~\ref{p:l:graph},
which is proved at one point of the period, applies at $x$. It gives
$L\ll(1+D)^{O(1)}$ in case (i) and $L_*^2\ll(1+D)^{O(1)}$ in case (ii).
For $G_1$ or $G_2$ alone, only the corresponding case arises.
\end{proof}

Hence, by \eqref{p:e:wieser}, \eqref{p:e:ht} and Lemma~\ref{p:l:nondiv},
there are $\delta_0>0$ and $A_0,j_0$ such that
\begin{equation}\label{p:e:base}
          |\mu_x(f)-\nu(f)|
              \ll L_*^{-\delta_0} R^{A_0}\|f\|_{j_0}.
\end{equation}
For bounded $L_*$, this estimate follows from the supremum norm.

\subsection{Passage to finite covers}\label{p:s:cover}

We can now prove Theorem~\ref{p:t:periods}.

\begin{proof}[Proof of Theorem~\ref{p:t:periods}]
In order to pass from \eqref{p:e:base} to a connected cover $\pi$ of degree $N$, we average translates of $f-\nu f$ on the cover until its $L^2$ norm is small. This leaves its period integral unchanged. Summing the squared absolute value over each fibre then allows us to use \eqref{p:e:base} on the fixed quotient. We write $\mu_0,\nu_0$ for the images there of $\mu,\nu$.

We first show that the acting group $\Sp_4(\R)$, which maps onto $H$, has no nonzero
invariant vectors in $L^2_0(\nu)$. Let $a(t)$ be a
nontrivial split one-parameter subgroup of $H$. Its projection
to each ambient simple factor is nontrivial. A vector fixed by
$a(t)$ is fixed by any $u$ for which $a(t)ua(-t)$ tends to the
identity in either time direction, by unitarity and continuity.
Thus its stabilizer Lie algebra contains every nonzero weight
space of $a(t)$ in each factor. These spaces generate an ideal,
since the zero weight space normalizes them, and by simplicity they therefore
generate each factor's whole Lie algebra. The vector is thus
fixed by the connected ambient group, and is hence constant. This
argument applies to each factor alone as well.

The connected group $\Sp_4(\R)$ has simple Lie algebra, finite centre
and real rank two, and so it has Kazhdan's property~(T)
\cite[Proposition~3.12]{Ben}. Thus there are a compact set $K$
and $0<\eps<1$, independent of the cover, such that each
$F\in L^2_0(\nu)$ satisfies
$\|hF-F\|_{L^2(\nu)}\ge\eps\|F\|_{L^2(\nu)}$
for some $h\in K$.

We write $(hF)(y)=F(h^{-1}y)$. Starting with $F_0=f-\nu f$, we choose such an $h$ at each step, and
we set $F_{n+1}=(F_n+h F_n)/2$. The parallelogram identity and
invariance give, for $\theta=1-\eps^2/4$,
\begin{equation}\label{p:e:L2}
         \|F_n\|_{L^2(\nu)}^2\le \theta^n\|f\|_0^2,\qquad
         \mu(F_n)=\mu(f)-\nu(f).
\end{equation}
Let $\mathcal D_n(x)=\sum_{\pi(y)=x}|F_n(y)|^2$.
Since $|F_n|^2\le\mathcal D_n\circ\pi$ and $\nu$ is uniform on each fibre, the Cauchy--Schwarz inequality gives
\[
        |\mu(f)-\nu(f)|^2\le\mu_0(\mathcal D_n),\qquad
        \nu_0(\mathcal D_n)\le N\theta^n\|f\|_0^2.
\]
Now products of at most $n$ elements of $K$ have norms, inverse norms
and adjoint norms at most $e^{O(n)}$. Hence
$\mathcal D_n-N|\nu f|^2$ is supported at height $\ll Re^{O(n)}$,
and its norm of order $j_0$ is
$\ll Ne^{O(n)}\|f\|_{j_0}^2$. Applying \eqref{p:e:base} to this
difference, we obtain a fixed $B_1\ge1$ such that
\[
    |\mu(f)-\nu(f)|^2\ll
    N\big(\theta^n+L_*^{-\delta_0}R^{A_0}e^{B_1 n}\big)\|f\|_{j_0}^2 .
\]
We take $n=\lfloor\delta_0\log L_* /(2B_1)\rfloor$. At level $Q_0$, we have
$N\ll Q_0^{O(1)}$, by reduction of integral matrices, also for the
first factor in its $\SL_4$ model. For fixed commensurable groups,
we pull back to the common cover given by intersection with the base
group; its degree over the base still satisfies this bound, and
the normalized integrals push forward unchanged. Taking square
roots, we obtain \eqref{p:e:every} with $j=j_0$ and
$\delta'=\min(\delta_0/4,-\delta_0\log\theta/(4B_1))$.
By \eqref{p:e:tail}, at most $O(C^{3-1/4})$ residues have
$L_*\le C^{1/4}$. For all other residues, \eqref{p:e:main} follows with
$\delta=\min(1/4,\delta'/4)$.
\end{proof}

\section{A sieve for integral points}\label{s:start}

Theorem~\ref{p:t:periods} allows us to prescribe congruence conditions of small modulus. In the applications, however, we must also exclude a drop in rank modulo $p$, or divisibility by $p^2$, for arbitrarily large primes $p$. In this section, we prove a sieve that treats both of these conditions by the same argument.

Let $\cY\subset\mathbb A^N$ be a smooth locally closed subvariety over $\Q$ of dimension $d\ge1$, and let $\Bad$ be a closed subset of codimension at least two. Let $F$ be a regular function on $\cY\setminus\Bad$ whose divisor is reduced. We may, and do, enlarge $\Bad$ so that it contains the singular locus of this divisor. We use smooth integral models of $\cY$, with the indicated immersion, away from finitely many primes.

We take a box $\mathcal P$ as in Appendix~\ref{a:s:count}, defined by the inequalities $|\phi_i|\le1$ for a bounded number of rational affine linear functions of height $H^{O(1)}$ whose linear parts have rank $N$, where $H\ge2$. In the metric given by the Euclidean norm of the list $(d\phi_i)$, we set
\[
 \Lambda_x=T_x\cY\cap\Z^N,\qquad B_x=(\covol\Lambda_x)^{-1}.
\]
We consider the integral points $x\in\mathcal P$ outside $\Bad$ with $F(x)\ne0$ that reduce into the model at every good prime. We say that such a prime $p$ is \emph{exceptional} for $x$ if $x\bmod p\in\Bad$ or if, off $\Bad$, we have $p^2\mid F(x)$.

\begin{thm}\label{s:t:sieve}
Let $\sigma,\epsilon>0$ be fixed. Among the points $x$ above with $B\le B_x\le2B$ and $\lambda_d(\Lambda_x)\le H^{-\sigma}$, the number of those having an exceptional prime $p>H^\epsilon$ is $O(BH^{-\eta})$ for any $0<\eta<\min(\epsilon,\sigma)$, uniformly in $B$ and in the box, subject to the fixed bounds above.
\end{thm}
\begin{proof}
Rather than estimate the contribution of each prime separately, we count pairs $(x,p)$, treating $p$ as one more integral coordinate. We will see that each short tangent vector at $x$ has only a bounded number of lifts, and that a congruence modulo $p$ rules out most such vectors altogether.

We first choose, from a fixed finite list, an integral polynomial $G$ with $G(x)\ne0$, $p\mid G(x)$, and $dG\ne0$ on $\Lambda_x$ modulo $p$. We claim that this can be done in such a way that either $p^2\mid G(x)$, or there is a second polynomial $G'$ on the list that vanishes modulo $p$ at $x$, with $dG,dG'$ independent there.

To see this, we note that $\Lambda_x/p\Lambda_x$ is the tangent space at the reduction of $x$, by smoothness and by saturation in the ambient coordinates. If the reduction lies off $\Bad$, then we take the numerator of $F$ on a chart with unit denominator. If it lies on $\Bad$, then we stratify $\Bad$ into smooth locally closed pieces over $\Q$, and we spread these out away from finitely many primes. On each of finitely many charts, two equations $G,G'$ of the piece have independent differentials, by the codimension hypothesis. If $G(x)=0$, then we add to $G$ the square of an equation of $\Bad$ that is nonzero at $x$; this leaves its differential unchanged modulo $p$. All of these choices are made from finite lists, and the excluded primes are less than $H^\epsilon$ for large $H$.

We write $e=\ordp G(x)$, and we restrict $p$ to a dyadic range $P\le p<2P$. Since $|G(x)|\le H^{O(1)}$, we have $e\ll1$ and $P\le H^{O(1)}$. On $\cY\times\{t\ne0\}$, we adjoin the coordinates
\[
               t^e s=G(x),\qquad t s'=G'(x),
\]
omitting the second when $e\ge2$. Our points then lift to integral points of this smooth graph with $t=p$ and $p\nmid s$. For the box on the graph, we use the original box together with the bound $|t|\le2P$ and the bounds $\lceil H^A\rceil$ on $s,s'$, where $A$ is sufficiently large.

Now let $(v,b,w,w')$ be an integral tangent vector of maximum box norm at most one, as in Appendix~\ref{a:s:count}. Then $v$ has bounded length in the original metric, $|b|\le2P$, and $dG(v)=ep^{e-1}sb+p^e w$.
Dividing by $p^{e-1}$, we see that $v$ determines $b$ modulo $p$, since $p\nmid es$ for large $H$. Since $|b|\le2P\le2p$, there are $O(1)$ choices for $b$, each of which determines $w,w'$ when present. Moreover, $v$ satisfies a nontrivial linear condition modulo $p$. For $e\ge2$, this condition is $dG(v)=0$. For $e=1$, the two equations give $(dG(v),dG'(v))=b(s,s')$ modulo $p$, which is a nontrivial restriction by independence.

We choose a reduced basis of $\Lambda_x$, whose vectors have lengths $O(H^{-\sigma})$. Some basis vector fails the linear condition. Translating the admissible vectors $v$ by the first $\min(p,\lfloor H^\sigma\rfloor)$ multiples of this basis vector, we obtain disjoint sets in a ball of bounded radius, which contains altogether $O(B)$ lattice points by the successive minima bound. It follows that the graph has $O(BH^{-\min(\epsilon,\sigma)})$ integral tangent vectors of maximum box norm at most one at each lifted point. Applying Theorem~\ref{a:t:lattice} with an exponent less than $\min(\epsilon,\sigma)-\eta$, and summing over the $O(\log H)$ dyadic intervals, we obtain the theorem.
\end{proof}

\section{An integral chart for a full orthogonal frame}\label{s:s:frames}

In order to apply Theorem~\ref{s:t:sieve} to the count of Proposition~\ref{l:p:planes}, we need a single smooth variety, with integral coordinates valid modulo every prime, whose integral points are the pairs consisting of a vector $l$ and a hyperbolic basis of $\Gamma_\zeta$. In this section, we construct such a variety, and we deduce from it the large-prime estimate of Proposition~\ref{s:p:frame}, which is used in \S\ref{ce:finish}.

\subsection{The torsor of symmetric forms}

To apply the sieve, we must be able to reduce our parametrization modulo every large prime, including the prime divisors of $c=\Pf(l)$. The description of $\Gamma_\zeta$ in \S\ref{l:s:plane} uses $\phi_l^{-1}$, which becomes singular at $c=0$. We therefore keep the symmetric form as a coordinate, and we use only $\phi_l$ itself in changing charts.

Let $N=\Z^5\oplus(\Z^5)^*$, equipped with the quadratic form $(v,\xi)\mapsto\xi(v)$. We write $\la\ ,\ \ra$ for the bilinear pairing on either $U$ or $N$.

We consider triples consisting of a primitive vector $l\in U$, a surjection $P:N\to W^*$, and a point $s$ of an affine space under $\Sym^2\Z^4$, subject to the following two conditions.
\begin{enumerate}
\item The adjoint map $P^*:W\to N$ has totally isotropic image with respect to the integral quadratic form on $N$.
\item Locally, we choose $X_0:N\to W$ so that $(X_0,P):N\to W\oplus W^*$ is an integral isometry, and we write the point $s$ as a symmetric matrix in this chart. If $X_0$ is replaced by $X_0+U_0 P$ for some $U_0\in\Wdg^2 W$, then $s$ is replaced by $s-\phi_l(U_0)$.
\end{enumerate}
Here a vector over a ring is said to be \emph{primitive} if it spans a direct summand of rank one. The same definitions apply to the corresponding bundles over the locus of nonzero vectors in affine six-space.

We now check that such charts exist. The image of $P^*$ is a maximal isotropic direct summand, equal to $\ker P$. On an open set where the vectors $\xi_i=P u_i$, for five coordinate vectors $u_i$ of $N$, form a basis, we fix the values
\[
 \xi_j(X_0 u_i)=
  \begin{cases}
      \la u_i,u_j\ra&i<j,\\
      \la u_i,u_i\ra/2&i=j,\\
      0&i>j .
  \end{cases}
\]
Here the diagonal expression denotes the integral quadratic value. We then define the remaining values by
$\xi_i(X_0 v)=\la u_i,v\ra-(Pv)(X_0 u_i)$.
Decomposing $N$ into the span of the chosen lifts and $\ker P$, we see that these formulas give the desired isometry. Any two completions differ by $U_0 P$ for a unique skew map $U_0$, also in residue characteristic two.

The resulting scheme $\cY$ is smooth of dimension $51$. Indeed, the vector $l$ has six parameters, the choice of the maximal isotropic space has dimension ten, the map from the quotient to $W^*$ has dimension $25$, and $s$ has dimension ten. The maximal isotropic Grassmannian is smooth, as one sees from its charts of skew maps with a fixed isotropic complement. We work on either one of its two components. We write $\cY_c$ for the fibre of the Pfaffian over $c$.

\subsection{The frames on the generic open}\label{s:s:generic}

We now explain the meaning of these coordinates. Over $\Q$, for $c\ne0$, we set $X_1=X_0+\phi_l^{-1}(s)P$.
This map is independent of the chosen chart. It follows that, over this open set, $\cY_c$ is a homogeneous space under the group $\cG=\SO(U)\times\SO(N)$.
Indeed, the fibre over $l$ consists of the isometries $F=(X_1,P):N\to W\oplus W^*$ in the chosen component. We call $u=(l,F)$ a \emph{full frame}. Its stabilizer in $\cG$ is the diagonal copy of $\SO(l^\perp)$, which acts in the second factor on $W\oplus W^*$ through its action on $W$ and the dual action. The first projection of this stabilizer is the stabilizer of $l$.

For $c\ne0$, the integral points of $\cY_c$ are precisely the primitive vectors $l$ of Pfaffian $c$ together with integral isometries $N\to\Gamma_\zeta$ of the chosen determinant, where $\Gamma_\zeta$ is as in \eqref{l:e:Gamma}. To see this, we note that a splitting over $\Z$, together with the triangular adjustment above, gives an integral completion $X_0$. Then $(X_1,P)$ takes $N$ onto $\Gamma_\zeta$ for $\zeta=\phi_l^{-1}(s)$ modulo integral skew maps. Conversely, given such an isometry, we undo the skew translation to recover a completion, and the transition rule makes the resulting point independent of the lift of $\zeta$.

\subsection{Affine coordinates}

The sieve requires a single set of affine coordinates, which we now construct. For each ordered set $I$ of five distinct coordinate vectors $u_i$ of $N$, let $d_I$ be the determinant of the columns $P u_i$ in $W^*$, computed with respect to the volume given by $l$ and that of $U$. Where $d_I\ne0$, we set $S_I=d_I^2s_I$, where $s_I$ refers to the triangular completion for $I$. We set $S_I=0$ on any component on which $d_I$ vanishes identically.

\begin{lemma}\label{s:l:embed}
The integral coordinates
\begin{equation}\label{s:e:iota}
                 \iota=(l,P,(d_I)_I,(S_I)_I)
\end{equation}
give a locally closed immersion of $\cY$ in affine space. For $c\ne0$ and $H=\sqrt{|c|}$, dividing these four blocks by $H,H,H^4,H^7$, respectively, gives the coordinates of the normalized frame $(l/H,(HX_1,P/H))$ of Pfaffian $\sgn c$.
\end{lemma}
\begin{proof}
The exterior product of the five columns in $U$ is dual to $\pm d_I l$, and so $d_I$ is regular by primitivity. In any integral chart, the triangular rule gives the entries of the change of completion, which is a skew map, paired on the five columns $P u_i$. These entries are integral regular functions. To recover the map from them requires two inversions of the column matrix, and so $d_I^2$ clears all denominators. This proves the regularity of~$S_I$. Locally, some $d_I$ is a unit, and there we recover $s_I$, which proves the immersion assertion.

Dividing $P$ and $l$ by $H$ divides $d_I$ by $H^4$ and multiplies the triangular completion by $H$. Since $\phi_{l/H}=H^{-1}\phi_l$, the skew map is therefore multiplied by $H^2$, and $s_I$ by $H$.
\end{proof}

We note that the action of $\SL_4\times\SO(N)$ on these charts is integral even at $c=0$: for the first factor this follows from the equivariance of $\phi_l$, and for the second from precomposition of a completion followed by the transition rule. Since the differential of $\SL_4\to\SO(U)$ is an isomorphism over $\Q$, it follows that the orbit differential carries a fixed multiple of the integral Lie lattice of $\cG$ into the integral tangent lattice of the fibre at every integral point $u$.

\subsection{The tangent covolume and the two sieving conditions}\label{s:s:density}

In order to count frames by the sieve of Section~\ref{s:start}, we first compute the covolume of the tangent lattice, allowing the Pfaffian to vary. On the open set $c\ne0$ over $\Q$, we take the volume form $\Omega$ given by $dl$ and the Haar form on the fibre of isometries $(X_1,P)$. For the Haar form at the identity, we use the product of the independent entries of the alternating matrix of the infinitesimal action paired with the bilinear form. The resulting expression is independent of the local trivialization of the fibre of isometries, up to sign.

\begin{lemma}\label{s:l:det}
At each frame, we fix $H=\sqrt{|c|}$ when scaling tangent vectors, so that we retain the direction in which $c$ varies. Then, on any fixed compact set of normalized real frames, the full integral tangent lattices of \eqref{s:e:iota}, in the metric of Lemma~\ref{s:l:embed}, satisfy
\[
                          B_u\asymp H^{12}.
\]
\end{lemma}
\begin{proof}
At each finite prime, the tangent lattice for $l$ has volume one with respect to $dl$. For the fibre, we use a trivialization by an integral basis of $W$ and its dual. Before the skew coordinate $Z$ is replaced by $s=\phi_l(Z)$, the Haar measure in the frame coordinates is the product of the measure on the skew entries and the invariant measure of the isotropic quotient frame $P$, because the skew translations act simply transitively along the fibres of $P$. At $Z=0$, the integral coordinates on the tangent space of the isometry group are the independent entries of a skew matrix, and in the triangular chart the kernel of the differential to $P$ has as its integral coordinates precisely the ten skew entries. Thus the integral tangent lattice of the quotient has volume one. Replacing $Z$ by $s$ then multiplies the tangent volume in $\Omega$ by $|32c^3|_p^{-1}$.
This calculation uses only a unit minor $d_I$ and a unit coordinate of $l$, and so it is valid even for $p\mid 2c$. We note also that translations by arbitrary rational skew matrices preserve the Haar form, and that the cross terms arising as $l$ varies do not affect the determinant.

At the real place, we fix $H$ at the point under consideration. The change of variables $(l,X_1,P)\mapsto(l/H,HX_1,P/H)$ then divides $\Omega$ by $H^6$, the entire factor coming from $dl$. In particular, in taking differentials we allow $c$ to vary. On a compact set, the resulting form is comparable to Euclidean volume in the normalized coordinates. Evaluating $\Omega$ on a basis of the integral tangent lattice and using the product formula, we conclude that the reciprocal covolume is comparable to
\[
                         H^6\prod_p |32 c^3|_p^{-1}
                                      \asymp H^{12}.
\]
\end{proof}

We now describe the two conditions to which the sieve is applied. The first condition ensures that the isotropic lattice of Proposition~\ref{l:p:planes} projects onto a primitive sublattice of $W^*$. We fix a coordinate isotropic summand $N_3$ of rank three in $N$, with an ordered basis, and we set $\Xi=P|_{N_3}$.

\begin{lemma}\label{s:l:codim}
The locus in $\cY$ where the rank of $\Xi$ is less than three has codimension at least two.
\end{lemma}
\begin{proof}
The rank of $\Xi$ drops precisely when the maximal isotropic space $\ker P$ meets $N_3$ nontrivially. A line in the intersection depends on two parameters, and a maximal isotropic space containing it corresponds to an isotropic four-space in the eight-dimensional quotient of its perpendicular by the line, which gives six more parameters. On the other hand, each component of the original Grassmannian has dimension ten.
\end{proof}

On the open set where $\Xi$ has rank three, we choose a basis $v,w$ of the annihilator of $\Xi$ such that $v\wedge w$ is dual to the exterior product of its columns. We lift $v,w$ to $U$, and we set $L=(l,v,w)$. Completing the columns of $\Xi$ to a basis, we extend $X_0|_{N_3}$ to a skew map $V_0$ on $W^*$ with $V_0\Xi=X_0|_{N_3}$, as in Proposition~\ref{l:p:planes}. Such an extension exists by isotropy, and it is unique modulo the line of $v\wedge w$. The symmetric form of the marked graph is therefore
\begin{equation}\label{f:locchart}
                       S=s+\phi_l(V_0)
           \quad\text{modulo multiples of }D(L).
\end{equation}
Indeed, we have $D(L)=\phi_l(v\wedge w)$, and changing the completion $X_0$ cancels the change in $s$. All of these choices require only invertible minors, even at $c=0$.

The second condition excludes square divisors of $A_1\Delta$ (see \S\ref{f:lower}). We form these invariants from $L,S$ by \eqref{l:e:polys}, where we write $P_L$ for the Gram matrix in order to distinguish it from the projection $P$. The two quantities $A_1,\Delta$ are independent of the indicated choices of lifts and bases. In particular, $\Delta$ is invariant under the addition of any multiple of $D(L)$ to $S$; this follows from the exterior-square identity, first for nondegenerate $P_L$ and then in general by polynomial continuation. Thus $A_1\Delta$ is a regular function on the open set under discussion, with at most fixed denominators at $2$.

\begin{lemma}\label{s:l:red}
The divisor of $A_1\Delta$ on the open subset of $\cY$ where $\Xi$ has rank three is reduced.
\end{lemma}
\begin{proof}
It suffices to work over an algebraically closed field of characteristic zero. We first show that, for each $l$, the choice of $\Xi$ of rank three is unrestricted and smooth. To see this, we fix a maximal isotropic kernel disjoint from $N_3$. The isomorphism from the quotient by that kernel to $W^*$ may then be any extension of the specified map on $N_3$, which gives a smooth bundle over the injections $\Xi$. The dual exterior product $\Xi\mapsto v\wedge w$ is also smooth, and its fibres are the changes of basis of determinant one. Allowing $l$ to vary, and choosing bases and lifts for $v,w$, we may therefore work with independent triples $L=(l,v,w)$ and unrestricted $S$, since the latter differs from the free symmetric coordinate only by a translation.

On independent triples $L$, the zero divisor of $A_1$ is irreducible, since a point of it is given by the choice of an isotropic radical line, a three-space between that line and its perpendicular, and an ordered basis of the three-space. The Gram determinant vanishes simply at a general such triple, as one sees by varying the radical vector transversely.

Where $A_1\ne0$, the map $S\mapsto T=SA/4$ identifies the space of symmetric matrices with the space of all endomorphisms that are self-adjoint for the form $A$. By \eqref{l:e:raw} and \eqref{d:disc}, we have $A_1^2\Delta=4^6\disc\det(ZI-T)$.
We claim that the discriminant on the right is reduced. Indeed, a self-adjoint endomorphism has a repeated eigenvalue precisely when it has an isotropic eigenline: a simple eigenline is nondegenerate, while a multiple eigenvalue has either an eigenspace of dimension at least two or a nontrivial Jordan chain with isotropic eigenvector. The incidence variety over the quadric of isotropic lines is a vector bundle, and simple vanishing occurs at the direct sum of
$\left(\begin{smallmatrix}1&i\\i&-1\end{smallmatrix}\right)$ and $\diag(2,3)$ for the standard form, as one sees by varying the off-diagonal entry in the first block.

Finally, we check that $\Delta$ does not vanish identically on the divisor $A_1=0$. For $L=(12,13-24,14+23)$ and $S=\diag(s_i)$, we have $P_L=\diag(0,2,2)$, and $2R$ is diagonal with entries
\[
                  s_3s_4,\qquad s_2s_4+s_1s_3,\qquad
                  s_2s_3+s_1s_4 .
\]
The three linear factors of the determinant are therefore distinct for general $s_i$.
\end{proof}

By Lemmas~\ref{s:l:codim} and~\ref{s:l:red}, in Theorem~\ref{s:t:sieve} we may take $\Bad$ to be the union of the locus where $\rank\Xi<3$ and the closure of the singular locus of $A_1\Delta=0$ on its complement.

\subsection{A uniform sieve for orthogonal frames}\label{s:s:application}

We allow the compact set of normalized frames in Lemma~\ref{s:l:det} to grow. Here and in \S\ref{f:cut}, we use the fact that, on an increasing semialgebraic family of compact sets $K_T$, $T\ge2$, a fixed continuous semialgebraic function is bounded by a power of $T$. Indeed, the maximum of its absolute value is semialgebraic by the Tarski--Seidenberg theorem, and hence it grows at most polynomially \cite[Theorem~2.6 and Proposition~2.11]{Coste}. The same applies to continuous derivatives of fixed order.

We fix a sign $\varsigma$, and we sum over $c$ of this sign with $R^2\le |c|<2R^2$. We normalize $u$ at $H=\sqrt{|c|}$, as in Lemma~\ref{s:l:embed}. For $u^\circ=(l,(X_1,P))$ in normalized coordinates, we set $|u^\circ|_0=\|l\|+\|(X_1,P)\|$,
where we use the orthogonal lift of $X_1$ to $l^\perp$ for the wedge pairing.

The remaining hypothesis of Theorem~\ref{s:t:sieve} concerns the last successive minimum. In order to show that few frames violate it, we use one auxiliary prime together with the following consequence of equidistribution.

Let $b$ be a function on the full integral frames of a given Pfaffian $c$, taking values in $[0,1]$. Suppose that, on each orbit of the integral group in the real identity component, the value $b(u\gamma)$ depends on $\gamma$ only modulo $Q_0$, and has mean at most $\mu$ over the image of this group modulo $Q_0$. Then, for $T\ge2$, we use the estimate
\begin{equation}\label{s:e:dist}
 \sum_{\substack{u\in\cY_c(\Z)\\ |u^\circ|_0\le T}} b(u)
       \ll T^{A_0}\big(R^{10}\mu+R^{10-\delta_0}Q_0^{A_0}\big)
\end{equation}
which holds for some $\delta_0,A_0>0$, uniformly for $R^2\le |c|<2R^2$. We prove this estimate in \S\ref{f:periods}, in the course of the proof of Proposition~\ref{f:equid}.

\begin{prop}\label{s:p:frame}
For every $\epsilon>0$, there are $\theta_1,\delta_1>0$ with the following property. Among the integral frames of Pfaffian $c$ with $R^2\le |c|<2R^2$, $|u^\circ|_0\le R^{\theta_1}$, $\rank\Xi=3$ and $A_1\Delta\ne0$ in characteristic zero, the total number, summed over $c$ in this range, of those for which some prime $p>R^\epsilon$ gives either a drop in the rank of $\Xi$ or the divisibility $p^2\mid A_1\Delta$ on the rank-three open set, is
\[
                              O_\epsilon(R^{12-\delta_1}).
\]
\end{prop}

\begin{proof}
We work on the region $|u^\circ|_0\le T$, where $2\le T\le R$, and we keep all losses polynomial in $T$. The real estimates are made on the full homogeneous space, with no lower bound on the minors of $\Xi$ or on $|A_1\Delta|$.

The normalized frames with $|u^\circ|_0\le T$ form a compact semialgebraic set, since orthogonality to $l$ and the isometry equations are closed conditions at $\Pf(l)=\varsigma$. Where $\Pf(l)\ne0$, the coordinates \eqref{s:e:iota}, the orbit differential, and the ratio of $|\Omega|$ to Euclidean volume in these coordinates are smooth and semialgebraic, and the ratio is nowhere zero by Lemma~\ref{s:l:embed}. Thus all of these quantities, as well as the reciprocal of the ratio, are bounded by powers of $T$. By Lemma~\ref{s:l:det}, holding $H$ fixed in taking differentials on the full space, we obtain
\[
                       R^{12}T^{-O(1)}\ll B_u\ll R^{12}T^{O(1)}.
\]

We next bound the number of frames at which the last minimum is large.
If the last minimum of the full tangent lattice exceeds $R^{-\sigma}$, then transference gives a nonzero integral functional on the tangent lattice of dual norm $O(R^\sigma)$. We claim that the restriction of this functional to the tangent space of the fibre at $c$ is nonzero. Indeed, $dc$ maps the tangent lattice onto $\Z$, since at every prime the base tangent lifts and the Pfaffian differential is primitive; thus a functional vanishing on that tangent space is an integral multiple of $dc$. But $dc$ has dual norm $\gg R^2 T^{-O(1)}$, as one sees by differentiating the dilations of Lemma~\ref{s:l:embed}: the resulting vector has normalized length $T^{O(1)}$ and changes $c$ at rate $2c$. The claim follows once we take $\sigma$ small and $T$ a sufficiently small power of $R$.

Pulling back by the orbit differential to $\Lieg=\Lie(\cG)$, we therefore obtain a nonzero functional that annihilates the stabilizer algebra. By the integrality of the action noted after Lemma~\ref{s:l:embed}, a fixed multiple of this functional is integral in fixed coordinates and has size $O(R^\sigma T^{O(1)})$. There are $O(R^{60\sigma}T^{O(1)})$ such rows, since $\dim\cG=60$.

We now choose a prime $P_0\asymp R^\eta$ with $0<\eta<\min(1,\delta_0/(2A_0))$, and we take $60\sigma<\eta/2$. For $P_0\mid c$, we use \eqref{s:e:dist} with $b=1$ and $Q_0=1$. Otherwise, we take $Q_0=P_0$, and we let $b$ indicate that some row in the above box, nonzero modulo $P_0$, annihilates the stabilizer algebra modulo $P_0$. This function detects every row under consideration, provided that $T$ is a sufficiently small power of $R$. Indeed, for $P_0\nmid 2c$ the frame is an ordinary isometry over $\Z_{P_0}$, and its stabilizer is the smooth group $\SO(l^\perp)$. Translation conjugates its Lie algebra, and so the value of $b$ depends only on the group element modulo $P_0$.

We claim that, for a fixed nonzero row, the proportion of translates satisfying this condition is $O(1/P_0)$. To see this, we use the elementary root subgroups of the two split groups, which lift to integral transformations in the real identity component. The span of the conjugates of the stabilizer algebra under these subgroups is an ideal: invariance under a root subgroup implies invariance under its derivative, by polynomial interpolation for $P_0$ sufficiently large, and the root spaces generate the Lie algebra. Since both projections of the stabilizer are nonzero, and since the two factors are simple for $P_0$ sufficiently large, this span is all of $\Lieg$ modulo $P_0$.

Products of at most $60$ root elements suffice for this purpose, since the span increases at each step until it is stable. We take $60$ repetitions of a fixed list of the root subgroups, with independent parameters; this product includes all of the preceding products, on setting the unused parameters equal to zero. Pairing the row with the conjugate of some basis element of the stabilizer algebra then gives a nonzero polynomial of bounded degree, whose zero set has proportion $O(1/P_0)$. Averaging a uniform translate further by this product preserves its uniform distribution, and this proves the claim.

Summing \eqref{s:e:dist} over $c$, and using the union bound over the rows, we find that the number of frames at which the last minimum is large is
\[
      \ll T^{O(1)}R^{12}
        \left(R^{60\sigma}/P_0+R^{-\delta_0}P_0^{A_0}\right).
\]
Here we have included the contribution of the $O(R^2/P_0)$ multiples of $P_0$.

We may now apply the sieve to the remaining frames. For the box, we use the rational measurements in \eqref{s:e:iota} with $\lfloor R\rfloor$ in the weights of Lemma~\ref{s:l:embed}, divided further by a common integer $\lceil C_1 T^{C_2}\rceil$. The constants $C_1,C_2$ can be chosen so that the box contains the region and the normalized lengths only decrease. The last minimum is then at most $R^{-\sigma}$, and the reciprocal covolume still satisfies the bounds displayed above. The heights of the measurements are bounded by a fixed power of $R$, since $T\le R$. Finally, all reductions lie in the integral charts, by the primitivity of $l$ and the surjectivity of $P$.

We apply Theorem~\ref{s:t:sieve}, with size parameter $R$, on dyadic ranges of the new reciprocal covolume. Summing the geometric series over these ranges, we obtain the bound $O(T^{O(1)}R^{12-\eta_1})$ for any fixed $0<\eta_1<\min(\epsilon,\sigma)$. Taking $T=R^{\theta_1}$ for a sufficiently small $\theta_1>0$ leaves a power saving in both counts, and this completes the proof.
\end{proof}

We note that the exceptional prime $p$ in Proposition~\ref{s:p:frame} is allowed to divide $c$; only the auxiliary prime $P_0$ required a separate estimate in this case.

\section{The marked count and the measures on frames}\label{f:begin}

In this section, we fix the groups acting on full frames, we show that their integral orbits are the orbits of Theorem~\ref{l:t:orbits} (Lemma~\ref{f:orbits}), and we compute the volumes needed to compare the two counts (Lemma~\ref{f:vols}).
\subsection{Marks and admissibility}

We return to the ordered pairs $(\chi,\chi')$ of Theorem~\ref{independent}. For each $(K,\chi,\chi')\in\fA_X$, we count the signed primitive marks $z,z'$ of \S\ref{c:s:application}, with a smooth test function of $z,z'$ and with prescribed conditions at finitely many primes. We say that such a test function is \emph{regular} if both lengths and the five quantities $d(z),d(z'),e(z),e(z'),j(z,z')$ of \eqref{c:e:angles} are positive on its support. We also require it to be invariant under the choices of square roots and the orderings of the embeddings. The density that occurs is
\[
               c_{r,s}=\frac{1}{4^{r+s-1}r!\,2^s\zeta(3)^3}.
\]

We begin by determining which changes of frame to allow, and which volumes to divide out.

\subsection{Full frames and the two groups of equivalences}\label{f:frames}

We retain the groups $\GG_1=\SO(U)$ and $\Hm$ of \S\ref{l:s:reverse}, and we write $\GG_2=\SO(N)$ for the second factor of $\cG$ in \S\ref{s:s:generic}. We take $N_3$ in \S\ref{s:s:density} to be the span $E$ of the first three coordinate vectors of $\Z^5$, with exterior product $e_E$, and we set
\[
 \cPfr=\operatorname{Stab}_{\GG_2}(e_E),\qquad
 \cRfr=\operatorname{Stab}_{\GG_2}(E)\ \text{pointwise}.
\]
Thus $\cPfr$ preserves the exterior product of the three columns, whereas $\cRfr$ fixes each column. We also set
\[
 \cLfr=\GG_1\times\cPfr,\qquad
 \Gamma=\cG(\Z),\qquad \Lambda=\cLfr(\Z).
\]
For a real group, the superscript $+$ denotes the identity component, and for an arithmetic subgroup it denotes the intersection with that component. When a group appears in a real integral without a specified coefficient ring, we mean its full group of real points.

For frames $u=(l,F)$ of nonzero Pfaffian $c$, we take determinant one, where we order a basis of $W$ before its dual, and we retain both real components.

For $g=(g_1,g_2)\in\cG$, the right action on a frame is given by
\begin{equation}\label{f:act}
 (l,F)g=\big(g_1^{-1}l,\,R(g_1^{-1})F g_2\big),
\end{equation}
where $R$ denotes the induced map on the quotient and its dual. The normalization $u\mapsto u^\circ$ of Lemma~\ref{s:l:embed} commutes with \eqref{f:act}. We write $C=|c|$, $\rho=\sqrt C$ and $\sigma=\sgn c$, so that $u^\circ\in\cY_\sigma(\R)$.

We require the columns of $\Xi=P|_E$ to span a primitive direct summand of rank three in $W^*$. We then form $L=(l,v,w)$ and $S$ modulo $\Z D(L)$ by \eqref{f:locchart}, and we set $M=\Z l+\Z v+\Z w$.

\begin{lemma}\label{f:orbits}
For $c\ne0$, the $\Lambda$-orbits of integral frames for which $\Xi$ has rank three modulo every prime are in bijection with the classes of pairs $(L,S)$ under the equivalences of Theorem~\ref{l:t:orbits}, where $L$ is a basis of a primitive ternary sublattice $M\subset U$ with $\Pf(L_1)=c$, and $S$ is integral and symmetric. Under this bijection, the orientation of $M$ is retained.
\end{lemma}
\begin{proof}
For fixed $l$, Proposition~\ref{l:p:planes} gives the correspondence with the isotropic sublattice in $\Gamma_\zeta$. Retaining the exterior product of the three columns specifies exactly the extra orientation, since the wedge of the two lifts modulo $l$ is prescribed. The changes of these lifts are given precisely by $\Hm(\Z)$.

We next show that any ordered basis of a primitive isotropic three-plane in $\Gamma_\zeta$ can be extended to a hyperbolic basis. By unimodularity, there are three integral vectors dual to the given ones. Adding combinations of the initial vectors to these, we make their Gram matrix zero by a triangular correction, using evenness on the diagonal. The orthogonal complement of these six vectors is even, unimodular and rationally split; we intersect a rational maximal isotropic space with it, and we repeat the construction. The determinant of the extension can be prescribed by exchanging the two members of a remaining hyperbolic pair. It follows that the full frames with the given exterior product form a single orbit under $\cPfr(\Z)$. Since the construction is equivariant for $\GG_1(\Z)$, by the transformation law of $\phi_l$, this proves the lemma.
\end{proof}

On the regular locus, we take $A,\Pi,T,T_0,B$ as in \S\ref{l:s:spin}, and we write $t_0$ for $t=\Tr(T)/2$ in \eqref{l:e:spin}. Then
\begin{equation}\label{f:reconstruct}
                 \alpha=B^2|_{M_\Q},\qquad n=e_3(T_0),\qquad n^2=\det\alpha .
\end{equation}
By Proposition~\ref{l:p:spin}, adding $rD(L)$ to $S$ adds $(r\Pi/8)I$ to $T$, and so leaves $T_0,B,\alpha,n$ unchanged. On an orbit arising from a field, we have $\Pi=8a_0$ and $\Delta=256m^6 b^4\disc K$ by \eqref{l:e:raw}.

In the coordinates $(v,w)\in K^2$ of \eqref{l:e:M}--\eqref{l:e:B}, the functional and the second mark satisfy
\begin{equation}\label{f:field}
 \ell(1)=\ell(\alpha)=0,\qquad
 \ell(\alpha^2)=m^2 b^2a_0,\qquad D_K^{1/6}z'=\sqrt{\chi'}\,q l .
\end{equation}
In order to count both signs of each mark, we give each integral orbit the weight
\begin{equation}\label{f:orbitweight}
                     \tfrac12\prod_p d_p^{-1}.
\end{equation}
Indeed, Theorem~\ref{l:t:orbits} gives $8\prod d_p$ orbits for each pair of marks up to sign, and the two signed marks give four choices.

We also need the ratios of volumes at the real and finite places. We use the Haar forms and the products $Z_n$ of \S\ref{l:s:jac}, taking the independent skew entries as coordinates for every orthogonal group, as in \S\ref{s:s:density}. For a group $D_0$, we write $V_{D_0}$ for the real covolume of $D_0(\Z)$ and $v_{D_0,p}$ for the volume of $D_0(\Zp)$; the subscripts $1,2$ refer to $\GG_1,\GG_2$.

\begin{lemma}\label{f:vols}
For the split special orthogonal group on $k$ hyperbolic planes, $k\ge2$, let
\[
            u_k(p)=(1-p^{-k})\prod_{i=1}^{k-1}(1-p^{-2i}).
\]
Then its two volumes are $2\prod_p u_k(p)^{-1}$ and $u_k(p)$, respectively. In particular, we have
\begin{align*}
       V_1&=2Z_4,& v_{1,p}&=u_3(p),\\
       V_2&=2\zeta(5)\prod_{i=1}^4\zeta(2i),&
       v_{2,p}&=u_5(p).
\end{align*}
Let the measure on $\cPfr$ be that of $\SL_3$ times that of $\cRfr$, where the latter is the product of the measure of the split middle orthogonal group and the measure on its unipotent factor specified below. Then
\begin{align*}
 V_{\cPfr}&=2 Z_3\zeta(2)^2,&
 v_{\cPfr,p}&=(1-p^{-2})(1-p^{-3})u_2(p),\\
 V_{\Hm}&=Z_2,&v_{\Hm,p}&=1-p^{-2}.
\end{align*}
Consequently, the ratios
\begin{equation}\label{f:kratio}
 k_\infty=\frac{V_{\cPfr}}{V_2 V_{\Hm}},\qquad
 k_p=\frac{v_{\cPfr,p}}{v_{2,p}v_{\Hm,p}}
 \qquad\text{satisfy}\qquad
                      k_\infty\prod_p k_p=1 .
\end{equation}
\end{lemma}

\begin{proof}
For the unimodular split form, reduction modulo $p$ shows that the volume of the full integral orthogonal group is $p^{-k(2k-1)}|\mathrm O_{2k}^+(\F_p)|$ (cf.\ \cite[(1.6)]{fGL}). Indeed, the differential $C\mapsto\la x,Cx\ra$ of the action on quadratic forms is onto even at $2$, and the free tangent entries are precisely our skew coordinates. There are $(p^k-1)(p^{k-1}+1)p^{2k-2}$ choices for the first hyperbolic pair, which leaves $k-1$ planes. Iterating, and dividing by two, we obtain $u_k(p)$, since the exchange of the two members of a hyperbolic pair has determinant $-1$ over $\Zp$.

The Tamagawa number of this group is two, by \cite[Theorem~1.2.5.3 and the following discussion]{fGL}. Moreover, there is just one adelic class, since an even unimodular lattice in the split rational space has a hyperbolic basis, with either determinant, by the argument of Lemma~\ref{f:orbits}. Thus the real covolume is $2\prod_p u_k(p)^{-1}$. We note that the integral group meets both real components, as one sees by negating both vectors of a hyperbolic pair.

For the group $\cPfr$, we write $N=E\oplus N_0\oplus E^*$, with middle Gram matrix $J_0$ on the two remaining hyperbolic planes. The diagonal factors of $\cPfr$ are $\SL_3$ and $\SO(N_0)$. The common unipotent radical of $\cPfr$ and $\cRfr$ consists of the matrices
\[
  \begin{pmatrix}
    I&-D_0^t J_0&Z_0\\
    0&I&D_0\\
    0&0&I
  \end{pmatrix},
       \qquad Z_0+Z_0^t=-D_0^tJ_0D_0 .
\]
We take the twelve entries of $D_0$ and the three strictly upper triangular entries of $Z_0$ as coordinates; the missing diagonal entries are integral quadratic values with a minus sign. In these coordinates, the group law is triangular with additive diagonal, and the diagonal factors of $\cPfr$ preserve the volume. The integral radical has volume one at each prime and real covolume one, as one sees by reducing first $D_0$ and then the three remaining entries. The block decompositions split over $\Z$ and over $\Zp$. The asserted volumes now follow from the preceding orthogonal calculation together with the volumes of $\SL_n$ and $\Hm$ computed in \S\ref{l:s:jac}, and these give \eqref{f:kratio}.
\end{proof}

\section{From periods to counts of full frames}\label{f:periods}

In this section, we count the integral full frames of a given Pfaffian subject to congruence conditions (Proposition~\ref{f:equid}), by unfolding the sum into the periods of Theorem~\ref{p:t:periods}. We then express the resulting local densities in terms of the coordinates $(L,S)$ of Section~\ref{l:s:jac}.

\subsection{The stabilizer volume}

For a fixed nonzero Pfaffian $c$, we count full frames before passing to $\Lambda$-orbits. Each period of Section~\ref{p:start} contributes in proportion to its volume, and so we first compute the common factor in these volumes.

On $\cY_\sigma(\R)$, we use the measure
\begin{equation}\label{f:omega}
                  d\Omega_\sigma=(dl/d\Pf)\,d\GG_2 ,
\end{equation}
where an isometry identifies each fibre over $l$ with $\GG_2$. We set $J=12+\sigma\,34$, and we fix an isometry $N\to W_J\oplus W_J^*$ using the five coordinate vectors other than $12$ in $W_J$. The stabilizer in $\cG^+$ of the base frame over $J$ is the group $H$ of \S\ref{p:start}; it is the graph of the quotient and dual action of $\operatorname{Stab}_{\GG_1^+}(J)$. We give $H$ the measure on this first projection defined by $d\GG_1/(dl/d\Pf)$. With this choice, \eqref{f:omega} is the quotient measure on $H\backslash\cG^+$ in the real component containing the base frame.

Let $l_c=12+c\,34$, and let $A_c\in\GG_1^+$ be the exterior square of the positive diagonal matrix in \S\ref{p:s:graph}, so that $A_c l_c=\rho J$. We set
\[
 K_c=\operatorname{Stab}_{\GG_1(\Z)^+}(l_c),\qquad
 V_{\mathrm{stab}}(c)=\covol_{H}\big(A_c K_c A_c^{-1}\big)
\]
where the covolume is computed using the first projection. For each prime $p$, we define
\[
 \nu_p(c)=\int_{\substack{l\in U_{\Zp}\ {\rm primitive}\\\Pf(l)=c}}
                                      dl/d\Pf
          =(1-p^{-3})(1+p^{-2}\ind_{p\mid c}).
\]
To verify the second equality, we note that modulo $p$ there are $(p^3-1)p^2$ vectors for nonzero $c$, and $(p^3-1)(p^2+1)$ nonzero vectors for zero $c$; primitivity guarantees a unit differential.

\begin{lemma}\label{f:V}
We have
\[
                       \frac{V_{\mathrm{stab}}(c)}{V_1}=C^2\prod_p\nu_p(c).
\]
\end{lemma}
\begin{proof}
By the theory of elementary divisors for a primitive alternating form, the group $\Wdg^2\SL_4(\Z)$ acts transitively on the primitive vectors of Pfaffian $c$. Indeed, the two alternating blocks may be chosen to have coefficients $1,c$, and the determinant of the change of basis is then one, by the Pfaffian. The same argument applies over $\Zp$.

We give the group $D_c=\operatorname{Stab}_{\GG_1}(l_c)$ over $\Q$ the quotient form $d\GG_1/(dl/d\Pf)$, where we use $dl/d\Pf$ on the orbit of $l_c$. Then $\vol\big(D_c(\Qp)\cap\GG_1(\Zp)\big)=v_{1,p}/\nu_p(c)$
by transitivity and integration over the quotient. The group $D_c$ is the special orthogonal group of the five-dimensional space $l_c^\perp$. We claim that, for these compact open subgroups, it too has just one adelic class. To see this, we let $d\in D_c(\mathbb A_f)$, and we choose $g\in\GG_1(\Q)$ with $gd\in\prod_p\GG_1(\Zp)$, using the split lattice argument in the proof of Lemma~\ref{f:vols}. Then $g l_c$ is a primitive integral vector of Pfaffian $c$. Multiplying $g$ on the left by an integral isometry, we may therefore arrange that it fixes $l_c$, which proves the claim.

The Tamagawa numbers of $D_c$ and $\GG_1$ are both equal to two, and so the real covolume at $l_c$ is $V_1\prod_p\nu_p(c)$. This is also the covolume in the identity component, since the element $-\Wdg^2\diag(1,-1,1,-1)$ fixes $l_c$ and represents the other component. Finally, the map $l\mapsto A_c l/\rho$ carries the measure $dl/d\Pf$ on the level $c$ to $C^2$ times that on the level $\sigma$, by homogeneity in six variables; equivalently, the pullback of the latter form has the factor $C^{-2}$. In the quotient defining the measure on the stabilizer, this multiplies the real covolume by $C^2$.
\end{proof}

\subsection{Congruence functions}

By a \emph{congruence function of level $p^a$}, where $a\ge1$, we mean a function of the integral coordinates \eqref{s:e:iota} modulo $p^a$ with values in $[0,1]$, given by the same rule as $c$ varies. We take it to be constant where $\Xi$ drops rank modulo $p$. Elsewhere, we require it to be a function $b_p(L,S)$ of the integral coordinates modulo $p^a$ that is invariant under $\Wdg^2\SL_4(\Zp)\subset\GG_1(\Zp)$, under $\Hm(\Zp)$, and under translations by $\Zp D(L)$. We allow a nonzero constant on rank failure so as to include the complementary function $1-b_p$. We write $b_f$ for the product of the chosen congruence functions, and $Q_0=\prod p^a$ for their combined level, where we omit the factors that are identically one.

Since \eqref{f:locchart} uses only unit minors, the pair $L,S$ may be formed modulo $p^a$ even when $p^a\mid c$. For an integral frame $u$, the value $b_f(u\gamma)$ on $\Gamma^+$ therefore depends only on $\gamma$ modulo $Q_0$, as one sees by precomposing the same integral completion in the second factor and using the invariance in the first.

For $p\mid Q_0$, let $e_p(c)$ be the mean of $b_p$ in the following random experiment.
\begin{enumerate}
\item We choose a primitive vector $l$ of Pfaffian $c$ according to the normalized measure $(dl/d\Pf)/\nu_p(c)$.
\item Given $l$, we choose a residue in $\phi_l^{-1}(\Sym^2\Zp^4)/\Wdg^2 W_{\Zp}$ uniformly at random, and in its split lattice we choose an integral frame of the prescribed determinant according to the Haar probability measure.
\end{enumerate}
For this definition, it suffices that $c\ne0$ in $\Qp$; as noted above, the congruence functions are described by reduction at every $c$. We then define
\begin{equation}\label{f:lambda}
                 \lambda(c;b_f)=
                   \prod_p \nu_p(c)\prod_{p\mid Q_0}e_p(c).
\end{equation}

\subsection{Effective unfolding}

To state bounds on normalized real frames, we realize $W_\R$ inside $l^\perp$ by orthogonal projection for the wedge form, and we take its dual by the same pairing. The sizes of matrices and of derivatives are measured in fixed real coordinates. We may take derivatives along the right action of $\cG$, since this action spans the tangent space at each point.

\begin{prop}\label{f:equid}
There are constants $\delta>0$, $A>0$, and $j\ge1$ such that, for any smooth function $\Phi$ on $\cY_\sigma(\R)$ supported where $\|l\|+\|F\|\le R$, with $R\ge2$, we have
\begin{equation}\label{f:eff}
 \sum_{u\in\cY_c(\Z)}\Phi(u^\circ)b_f(u)
   =\frac{32C^5}{V_2}\lambda(c;b_f)
                       \int\Phi\,d\Omega_\sigma
       {}+O\big(C^{5-\delta}(RQ_0)^A\|\Phi\|_{C^j}\big).
\end{equation}
Moreover, the estimate \eqref{s:e:dist} holds for all the functions $b$ specified in \S\ref{s:s:application}.
\end{prop}

\begin{proof}
We first express the sum as a sum of period integrals, and we then replace each period integral by the integral over the ambient space. Until we come to evaluate the resulting finite average, we may use any function $0\le b_f\le1$ on integral frames for which $b_f(u\gamma)$ depends on $\gamma\in\Gamma^+$ only modulo $Q_0$, as in \S\ref{s:s:application}.

On the component $H\backslash\cG^+$, we lift $\Phi$ to a smooth compactly supported function $\widetilde\Phi$ on $\cG^+$ satisfying $\int_{H}\widetilde\Phi(hg)\,dh=\Phi(H g)$.
We claim that the lift can be chosen to be supported on matrices of norm and inverse norm $R^{O(1)}$, with any fixed number $j$ of derivatives bounded by $O_j(R^{O_j(1)}\|\Phi\|_{C^j})$. To construct such a lift, we note that $\Pf(l)=\pm1$, and so some coordinate of $l$ is bounded away from zero. On each corresponding chart, after a signed permutation, we use the $12$ entry as a pivot: we subtract the mixed entries by alternating elimination, and we scale the two blocks by reciprocal factors so as to obtain $J$. These operations lie in $\SL_4$, and they are rational with denominators that are powers of the pivot. The resulting element $g_1$ carries $l$ to $J$. The second group element of the section is $R(g_1)F$, expressed in the fixed coordinates at $J$. Both elements and their inverses satisfy the stated bounds, including those on derivatives of fixed order; here we use the fixed nonzero Pfaffian for the projections. We now take a smooth partition of unity with cutoffs in the pivots, and in each chart we multiply the function by a fixed smooth function of integral one of the $H$-coordinate relative to the section. This constructs the lift. The left derivatives of the lift obey the same bounds, since passing between left and right derivatives costs a fixed power of the matrix sizes.

We next choose an initial integral frame $u_\zeta$ at $l_c$ for each of the $32C^3$ residues, and we choose the initial component so that $u_\zeta^\circ=H g_\zeta$ with $g_\zeta\in\cG^+$. With the basis convention at $J$, this can be done by taking the integral coordinate basis and its dual at $l_c$, followed by the skew translation and by the change $A_c$ carrying $l_c$ to $\rho J$. The point $g_\zeta\Gamma^+$ in the product of the spaces of lattices is then exactly the point considered in \S\ref{p:start}. We claim that the $\Gamma^+$-orbits in our component are indexed by the $K_c$-orbits on $\fZ_{l_c}$. Indeed, the first factor moves $l$ transitively. At the fixed vector $l_c$, the second factor changes the frame within its component, and $K_c$ acts on the residue lattices through the quotient and dual actions. The latter action, viewed in the second real group, lies in the identity component, since the determinant on $W$ is one.

Let $K_{c,\zeta}$ be the stabilizer of the residue in $K_c$, and let $D_\zeta=H\cap g_\zeta\Gamma^+g_\zeta^{-1}$.
The first projection identifies $D_\zeta$ with $A_c K_{c,\zeta} A_c^{-1}$, because the second change of basis is forced by the first, and is integral exactly when the first stabilizes the residue lattice. Thus $\vol(H/D_\zeta)=V_{\mathrm{stab}}(c) [K_c:K_{c,\zeta}]$.
In order to sum over the orbit of $u_\zeta$, we introduce the function
\[
     \Theta_\zeta(x)=\sum_{\gamma\in\Gamma^+}
                          \widetilde\Phi(x\gamma)\, b_f(u_\zeta\gamma).
\]
This function descends to the connected cover whose right subgroup is the group $\Gamma^+(Q_0)$ fixing the bases modulo $Q_0$. Let $\mu_\zeta$ be the invariant probability measure on the lifted $H$-orbit through $g_\zeta$. We claim that the contribution of our component to the left side of \eqref{f:eff} is
\begin{equation}\label{f:per}
             V_{\mathrm{stab}}(c)\sum_{\zeta\in\fZ_{l_c}}\mu_\zeta(\Theta_\zeta).
\end{equation}
To see this, let $\Gamma_{u_\zeta}=\operatorname{Stab}_{\Gamma^+}(u_\zeta)$. The coefficient $b_f(u_\zeta\gamma)$ depends only on the coset $\Gamma_{u_\zeta}\gamma$, and so $\Theta_\zeta(hg_\zeta)$ descends to $H/D_\zeta$. Grouping the terms according to $\Gamma_{u_\zeta}\backslash\Gamma^+$ and unfolding, we obtain
\[
  \sum_{u\in u_\zeta\Gamma^+}\Phi(u^\circ)b_f(u)
   =\int_{H/D_\zeta}\Theta_\zeta(hg_\zeta)\,dh
   =V_{\mathrm{stab}}(c)\,|K_c\zeta|\,\mu_\zeta(\Theta_\zeta).
\]
Here the last equality holds because the normalized measure on the lifted orbit projects to that on $H/D_\zeta$. Each orbit on the left occurs for precisely $|K_c\zeta|$ residues. Dividing by this number and summing over the residues, we obtain \eqref{f:per}.

The support of $\Theta_\zeta$ has lattice height $R^{O(1)}$, and its supremum norms with derivatives of order at most $j$ are $O(R^{O(1)}\|\Phi\|_{C^j})$. Indeed, two matrices $x\gamma$ in the support differ on the right by an integral matrix of size $R^{O(1)}$, and so only $R^{O(1)}$ summands enter. The integral of $\Theta_\zeta$ against the invariant probability measure on the cover is equal to
\[
   \frac{1}{V_1V_2}\int_{\cG^+}\widetilde\Phi(g)\,dg
       \cdot \frac{1}{[\Gamma^+:\Gamma^+(Q_0)]}
          \sum_{\gamma\bmod\Gamma^+(Q_0)} b_f(u_\zeta\gamma).
\]
This follows by ordinary unfolding on the cover, where the real covolumes in the identity components are the $V_i$, by Lemma~\ref{f:vols}. By the choice of the measure on $H$, the integral of $\widetilde\Phi$ over $\cG^+$ is the integral of $\Phi$ against $d\Omega_\sigma$ over the component.

We now apply \eqref{p:e:every} to each term of \eqref{f:per}, decreasing $\delta'$ to at most one if necessary. Since $V_{\mathrm{stab}}(c)\ll C^2$ by Lemma~\ref{f:V}, it follows from \eqref{p:e:average} that the total error is
\[
 \ll C^2(RQ_0)^{O(1)}\|\Phi\|_{C^j}
                 \sum_{\zeta\in\fZ_{l_c}}L_*(\zeta)^{-\delta'}
 \ll C^{5-\delta}(RQ_0)^A\|\Phi\|_{C^j}
\]
for some $\delta>0$ and $A>0$.

This already suffices to prove \eqref{s:e:dist}. Indeed, if each finite mean is at most $\mu$, then the contribution of the main terms for nonnegative $\Phi$ is
\[
       \le \frac{32C^3V_{\mathrm{stab}}(c)}{V_1V_2}\,\mu\int\Phi\,d\Omega_\sigma .
\]
We majorize the region of size $T$ there by a smooth cutoff in the squared norms of the normalized vector and frame, supported in a fixed enlargement of the region. The derivatives and the integral of this cutoff are $T^{O(1)}$, by the construction of the lift above; indeed, the matrices of norm and inverse norm $T^{O(1)}$ are covered by $T^{O(1)}$ translates of a fixed neighbourhood of the identity, as one sees by subdividing the space of matrices into boxes of side $T^{-C}$ for sufficiently large $C$. The other real component is obtained from ours by a fixed integral transformation normalizing $\Gamma^+$ and its congruence subgroups, and so the same bound applies there. Likewise, the two choices of determinant are exchanged by an integral isometry of $N$. Taking $\delta_0=2\delta$ and $A_0$ sufficiently large, we obtain \eqref{s:e:dist}.

We now specialize to the congruence functions of \eqref{f:lambda}, and we verify that the mean over the residues and the level classes is $\prod_{p\mid Q_0}e_p(c)$. By \eqref{l:e:G}, the first arithmetic factor of $\Gamma^+$ acts through $\Wdg^2\SL_4(\Z)$, and so it fixes $b_f$. Locally, the group $\Wdg^2\SL_4(\Zp)$ is transitive on the primitive vectors $l$ of Pfaffian $c$, by alternating elimination, and it transports the uniform measures on residues and on frames. Thus, in both means, we may fix $l=l_c$. The finite group of residues $\fZ_{l_c}$ is the direct product of its local groups, by the elementary divisors of $\phi_{l_c}$, and so its uniform mean gives independent uniform means at the primes dividing $Q_0$.

For the second factor, it suffices by \eqref{f:locchart} to average over the first three isotropic columns before the skew translation. We claim that the image of $\GG_2(\Z)^+$ modulo $Q_0$ is transitive on these ordered primitive frames. To see this, we work over $\Z/p^a\Z$. Given a primitive null vector $(x,y)$, we first make its first half $x$ primitive, if necessary, by a skew addition $x\mapsto x+Zy$. Elementary changes of basis, acting dually on $y$, then give $x=e_1$. Now $y_1=0$, and so a skew addition to $y$ clears it. We repeat this procedure in the hyperbolic quotient, and we clear the multiples of the preceding columns by elementary shears. All of the parameters lift simultaneously by the Chinese remainder theorem, and these operations lie in the real identity component. It follows that the uniform arithmetic average agrees with the product of the local Haar averages, including the values assigned on rank failure.

Multiplying by $32 C^3 V_{\mathrm{stab}}(c)/(V_1V_2)$ and using Lemma~\ref{f:V}, we obtain the main coefficient in \eqref{f:eff}. Finally, the other real component is obtained by a fixed integral transformation in the second factor, which negates a hyperbolic pair in $N_0$ and fixes the three columns; it preserves the congruence functions and the measures. Adding the integrals over the two components, we obtain \eqref{f:eff}.
\end{proof}

\subsection{The finite and real measures on the orbits}\label{f:integral}

The density in Proposition~\ref{f:equid} is expressed in terms of frames. In order to use the calculations of \S\ref{l:s:density}, we must express it in terms of $(L,S)$, and then sum over $c$. We do this first at a finite prime.

\begin{prop}\label{f:finiteform}
For a congruence function $b_p$ of level $p^a$ supported on the locus where the projection has full rank modulo $p$, we have
\begin{equation}\label{f:efinite}
       \nu_p(c)e_p(c)
          = k_p\int_{\substack{L\ {\rm primitive}\\\Pf(L_1)=c}}
                       b_p(L,S)\,\frac{dL}{d\Pf}\,dS
\end{equation}
where all coordinates on the right are integral. The right side depends only on $c\bmod p^a$, and thus defines the left side at $c=0$ as well.
\end{prop}
\begin{proof}
We first show that the quotient form by $\cRfr$ on the ordered isotropic columns is the Leray form of \eqref{f:quad}. Indeed, at the coordinate frame, the first three columns of a skew Lie matrix give precisely the entries that remain free after the six linearized equations are imposed, and the other entries give the coordinates of $\cRfr$ in Lemma~\ref{f:vols}. This proves the equality at the coordinate frame, and hence everywhere by invariance, with no factor two in the diagonal equations.

The integral primitive frames form a single integral orbit, by the extension of hyperbolic bases. Thus, before the skew translation, the probability density on primitive frames is the form just described multiplied by $v_{\cRfr,p}/v_{2,p}$.

On primitive $\Xi=(\xi_i)$, we apply the integral calculation of \S\ref{l:s:plane}. Restoring the line coordinate over $\Zp$ leaves $b_p$ unchanged, by \eqref{f:locchart}. Averaging over $\zeta$ gives $dS$, where we retain both classes modulo $\Z_2D$ when $D/2$ is primitive. Integrating \eqref{f:dual} over primitive bases gives the ratio $v_{\SL_3,p}/v_{\SL_2,p}$, and lifting $v,w$ from $W$ adds two integral coordinates of volume one. The total factor is therefore
\[
                 \frac{v_{\cRfr,p}}{v_{2,p}}\,
                      \frac{v_{\SL_3,p}}{v_{\SL_2,p}}=k_p .
\]
The remaining measure in $l$ is the primitive Leray form after multiplication by $\nu_p(c)$, and this proves \eqref{f:efinite}. As for the periodicity, at a primitive $l$ the Pfaffian is a coordinate in an integral chart with unit Jacobian, and the other integrals depend only on the stated residues.
\end{proof}

Let $\mu_p$ be the probability measure obtained by averaging the experiment of \S\ref{f:periods} over $c\in\Zp$ with density $\nu_p(c)/(1-p^{-6})$, where the denominator is the probability that $l$ is primitive. For congruence functions $b_p$ supported on full rank, we set $I_p(b_p)=\int_{L\ {\rm primitive}} b_p(L,S)\,dL\,dS$. By \eqref{f:efinite}, we then have
\begin{equation}\label{f:testprob}
                    \mu_p(b_p)=\frac{k_p I_p(b_p)}{1-p^{-6}} .
\end{equation}
A congruence function with value $a$ on rank failure may be written as $a$ plus a function supported on full rank. By linearity and the formula for $\nu_p$, it follows that the product $\nu_p(c)e_p(c)$ is periodic modulo $p^j$ for every such function of level $p^j$, $j\ge1$, and that its mean is $(1-p^{-6})\mu_p(b_p)$.

\begin{lemma}\label{f:average}
Let $g$ be a function of bounded variation, compactly supported in $(0,\infty)$, and let $\sigma$ be a fixed sign. Then
\begin{equation}\label{f:AP}
 \sum_{C=1}^\infty\lambda(\sigma C;b_f)g(C)
       =\frac{1}{\zeta(6)}\left(\prod_{p\mid Q_0}\mu_p(b_p)\right)
                    \int_0^\infty g(a)\,da
                +O\big(Q_0\Var(g)\big).
\end{equation}
This holds also for congruence functions with a nonzero value on rank failure.
\end{lemma}
\begin{proof}
The product over $p\mid Q_0$ of $\nu_p(c)e_p(c)$ is periodic of period $Q_0$ and is bounded by an absolute constant, and its mean is $\prod_{p\mid Q_0}(1-p^{-6})\mu_p(b_p)$. At the omitted primes, we have
\[
           \prod_{p\nmid Q_0}\nu_p(c)=
             \prod_{p\nmid Q_0}(1-p^{-3})
                    \sum_{\substack{d\mid c\\(d,Q_0)=1}}
                                    \frac{\mu(d)^2}{d^2}.
\]
For a fixed $d$, each class modulo $Q_0$ with $d\mid c$ is a single progression of step $Q_0d$. The error in replacing the sum of $g$ over that progression by $(Q_0d)^{-1}\int g$ is at most $\Var(g)$, and we sum these errors using $\sum d^{-2}<\infty$. The remaining Euler factors are $(1-p^{-3})(1+p^{-3})$, as asserted.
\end{proof}

At the real place, we must keep track of the change of variables from the Pfaffian to the discriminant. We first divide out by the entire real stabilizer $\cPfr$. At fixed $l$, the quotient of $d\GG_2$ by this group is the measure of \eqref{f:quad} divided by $d\SL_3$; the argument identifying the quotient form in the proof of Proposition~\ref{f:finiteform} applies here as well. The coordinate decomposition along a projection of rank three, followed by \eqref{f:dual}, then gives
\begin{equation}\label{f:realquot}
 \frac{(dl/d\Pf)\,d\GG_2}{d\cPfr}=
       \frac{1}{32|c|^3}
           \frac{(dL/d\Pf)\,dS}{d\Hm\,dr_0},
                   \qquad S\mapsto S+r_0 D(L).
\end{equation}
This is \eqref{l:e:planejac}, with the two lifts along $l$ supplying the additive coordinates of $\Hm$. The orientation in Lemma~\ref{f:orbits} is retained.

We fix positive integers $\frof=(m,b,q)$ with $q\mid b$. We work on the set where $M$ is nondegenerate with $\Pi>0$, where $\alpha$ is invertible with distinct eigenvalues of the prescribed cubic signature, and where $l$ is cyclic for $\alpha$ on $M$. Using the real version of \eqref{f:field}, we impose the positivity of the two classes at the real embeddings. In making this definition over $\R$, we use
\begin{equation}\label{f:rvars}
  a_0=\Pi/8,\qquad
  D_K=\frac{|V(\alpha)|^2}{m^6 b^4 a_0^2},\qquad
  V(\alpha)=\prod_{i<j}(\alpha_i-\alpha_j).
\end{equation}
Thus $D_K$ is here a positive real variable. We choose $\widetilde z,\widetilde z'$ in the embedding space with $\widetilde z^2=\alpha$, $\widetilde z'=\sqrt{\chi'}\,q l$. We write $\widetilde z=D_K^{1/6}z$, $\widetilde z'=D_K^{1/6}z'$, and we impose the regularity of $(z,z')$.

The action of $\cLfr$ on this open set of full frames is free. To see this, we note that, by \eqref{f:realquot}, the first component of an element of a stabilizer fixes $l$, preserves $M$ together with its specified orientation and exterior product, and commutes with $B$. It therefore fixes $l,\alpha l,\alpha^2l$ and their images under $B$, which together form a basis of the six-dimensional space. The second component is then forced by $F$ to be the identity. The action is also proper on this open set, as we will see, in quantitative form, in \S\ref{f:cut}.

On the normalized quotient
$\mBfr_\sigma=\cY_\sigma(\R)^{\rm reg}/\cLfr$, we define the measure
\begin{equation}\label{f:realbase}
                   dI_\sigma =
              32 V_1 V_{\Hm}\,
                \frac{d\Omega_\sigma}{d\GG_1\,d\cPfr}.
\end{equation}
Here the regular open set incorporates the indicated signature and positivity conditions. This definition uses the normalized level $\sigma$ and the full real groups. It accounts for any finite set of branches over the mark coordinates by taking the measure of all of them.
\pagebreak

\begin{lemma}\label{f:radial}
On a frame of Pfaffian $c$, we have
\begin{align}
 c&=\frac{D_K^{1/6}}{m q^2}\,a(z,z'),&
 a(z,z')&=-|V(z^2)|\sum_{i=1}^3
                   \frac{(z'_i)^2}{\prod_{j\ne i}(z_i^2-z_j^2)},\label{f:c}\\
 |a(z,z')|&=|\det(1,z^2,(z')^2)|,&
 D_K&= C^6 \mDfr_\frof(z,z'),\qquad
       \mDfr_\frof(z,z')=\left(\frac{mq^2}{|a(z,z')|}\right)^6 .\label{f:D}
\end{align}
The normalized frame has the same $z,z'$, and its discriminant variable is $\mDfr_\frof$. On test functions of the marks that are invariant under changes of sign and ordering, the measure $dI_\sigma$ pushes forward to
\begin{equation}\label{f:arch}
       \frac{2^{15}V_1 V_{\Hm}}{4^{r+s-1} r!\,2^s}
             (mb/q)^3
            \ind_{\sgn a=\sigma}\,6\mDfr_\frof(z,z')\,dz\,dz' .
\end{equation}
\end{lemma}

\begin{proof}
Interpolation in \eqref{f:field} gives
\[
        \ell_i=\frac{m^2 b^2 a_0}
                    {\prod_{j\ne i}(\alpha_i-\alpha_j)} .
\]
Since $c=-\ell((\widetilde z')^2)/q^2$, this proves \eqref{f:c} and \eqref{f:D}. Under normalization, the wedge of the three projected columns is multiplied by $\rho^{-3}$, and the volume in $W$ is divided by $\rho$. Thus we may take $L^\circ=L/\rho$ and $S^\circ=\rho S$ modulo their real equivalences; the second formula holds because a graph map is multiplied by $\rho^2$ and $\phi_{l/\rho}=\rho^{-1}\phi_l$. Hence
\[
       B^\circ=\rho^{-2}B,\quad
       \alpha^\circ=\rho^{-4}\alpha,\quad
       \Pi^\circ=\rho^{-6}\Pi,\quad
       D_K^\circ=\rho^{-12}D_K .
\]
Keeping the same cubic coordinate on $M_\R$, we find by interpolation that $\ell^\circ=\rho^2\ell$, and so the fixed pairing in \eqref{f:field} gives $(\chi')^\circ=\rho^{-2}\chi'$. Since $l^\circ=l/\rho$, both $\widetilde z$ and $\widetilde z'$ scale by $\rho^{-2}$, which leaves $z,z'$ unchanged.

We can now use the archimedean Jacobian already computed in \eqref{l:e:arch}. Before $c$ is fixed, that formula gives $V_1V_{\Hm}\,dL\,dS/(d\GG_1\,d\Hm\,dr_0)$, and it already counts all the branches. At fixed $D_K$, the change of the two marks gives $d\widetilde z\,d\widetilde z'=D_K\,dz\,dz'$. We divide by $dc$, using the equality $|dD_K/dc|=6D_K/|c|$ at fixed $z,z'$, which follows from \eqref{f:D}. On $c=\sigma$, the factor $32$ in \eqref{f:realbase} cancels the factor $1/32$ in \eqref{f:realquot}, and we obtain \eqref{f:arch}.
\end{proof}

This explains the power $C^5$ in \eqref{f:eff}: summing over the signs and integrating \eqref{f:arch} against $C^5\,dC$, we recover the ordinary measure in the discriminant, since $6C^5\mDfr_\frof\,dC=dD_K$.
We note that this identity is valid before summing over $\frof$.

\section{The middle quotient and truncation of the real groups}\label{f:mid}

Proposition~\ref{f:equid} counts frames in a bounded region. In order to count orbits, we must show that almost every marking of interest has a representative in such a region. In this section, we prove this (Proposition~\ref{f:rep}), and we construct the smooth weights that allow us to count each orbit exactly once.

\subsection{Removing the real skew term}

For the middle factor $\SO(N_0)$ of Lemma~\ref{f:vols}, finding a small representative requires us to identify the lattice on $E^\perp/E$ with the one studied in \S\ref{m:s:binary}.

We use the metric \eqref{c:e:metric} in the coordinates of \eqref{f:field}. Since this metric takes the absolute weights of the pairing on the complex eigenlines, it is equivariant under the real action and unchanged by normalization. We give $W_\R$ the quotient metric, and $W_\R^*$ the dual metric.

On a normalized frame, let $K_2^\R=M_\R/\R l\subset W_\R$. For the graph map $Z_1=\phi_l^{-1}(S)$, we set
\begin{equation}\label{f:remove}
     Z_{\rm tr}=Z_1-\frac{t_0}{2a_0}\,(v\wedge w),\qquad
     \mathcal S(a,\xi)=(a-Z_{\rm tr}\xi,\xi).
\end{equation}
Here all of the quantities are formed from the normalized data. The expression is independent of the representative of $S$, since $AD=4a_0 I$ and translation by $r_0 D$ adds $2a_0r_0$ to $t_0$. The shear is an isometry of the split quadratic form, and $\mathcal S F$ carries $E_\R$ to the vertical plane annihilating $K_2^\R$. Consequently, it induces an isometry of quadratic spaces
\begin{equation}\label{f:middlemap}
     J_u : N_{0,\R}=(E^\perp/E)_\R
                  \longrightarrow K_2^\R\oplus(K_2^\R)^* .
\end{equation}
We give the right side the sum metric. The first group transports the metric and the shear, and precomposition by $\cPfr$ acts through its middle factor. For an integral frame, the normalized shear subtracts $\rho^2$ times the original trace-free skew map. It follows that the image of $N_0$ under $J_{u^\circ}$ is the lattice \eqref{c:e:middle}, with $\rho_l=\rho$ and $r_0=t_0/(2a_0)$ in the original coordinates. This is the tensor product of Proposition~\ref{c:p:middle}.

\subsection{Truncating the real group variables}\label{f:cut}

In order to count each $\Lambda$-orbit once, we apportion its weight smoothly among its representatives of bounded size. For this, we need polynomial bounds both for the number of such representatives and for the derivatives of the weights. On the space of normalized regular frames, we set $\fE_u=(l,\ B^2 l,\ B^4l,\ Bl,\ B^3 l,\ B^5 l)$.
This matrix is invertible, by cyclicity and the invertibility of $B$. We write $\Xi^\dagger=(\Xi^t\Xi)^{-1}\Xi^t$ in fixed Euclidean coordinates of the columns in $U_\R$. On the regular open set, we use the following smooth exhaustion function, where the squared norm of a matrix is the sum of the squares of its entries:
\begin{align}
 \mHfr(u)={}&1+\|l\|^2+\|F\|^2+\|\Xi^\dagger\|^2+
                       \|\fE_u\|^2+\|\fE_u^{-1}\|^2\notag\\
            &+\Pi^{-2}+|\disc(\alpha)|^{-2}+|\det\alpha|^{-2}
                          +|V((\hat z')^2)|^{-2} .\label{f:exhaust}
\end{align}
The last summand is independent of $\frof$, since changing the positive contents changes the lengths of the $z'_i$ by a common factor. Here $\disc(\alpha)$ denotes the discriminant of the cubic characteristic polynomial of $\alpha$.

\begin{lemma}\label{f:proper}
The sets $\mHfr\le R$ are compact subsets of the regular open set. If both $u$ and $u g$ lie in such a set, where $g\in\cLfr$, then the sizes of $g,g^{-1}$ are bounded by a fixed power of $R$. In particular, the action is proper. Moreover, for every fixed $j$, all derivatives through order $j$ of \eqref{f:exhaust}, of the mark coordinates on local branches, and of the function $\mDfr_\frof$ and its inverse, are bounded on this set by
\[
                             (2Rmb)^{O_j(1)} .
\]
\end{lemma}
\begin{proof}
At $\Pf(l)=\sigma$, we use the orthogonal lift, as in \S\ref{s:s:application}. Any sequence with $\mHfr\le R$ has a subsequence converging to a frame, for which $\Xi$ still has rank three by the bound on $\Xi^\dagger$. Where a given minor does not vanish, the graph construction and \eqref{f:reconstruct} are rational. Thus, in the limit, $\Pi$ remains positive, and $\alpha$ retains distinct nonzero roots of the given signature. The bound on $\fE_u^{-1}$ preserves cyclicity.

We identify $l$ with $1$ in the cubic algebra. By cyclicity, the spectral projections of $l$ form an eigenbasis of the complexified first summand. The diagonal entries $-2\ell_i\chi'_i$ of the pairing in this basis remain nonzero, by nondegeneracy. Hence the positivity conditions persist, and the marks have nonzero coordinates. The discriminant gives $d(z)>0$, the last term of \eqref{f:exhaust} gives $d(z')>0$, and \eqref{f:c} gives $j>0$. This proves the compactness.

All of these constructions are smooth and semialgebraic on the finite cover on which the roots are ordered and the square roots are chosen. The same holds for \eqref{c:e:metric} and \eqref{f:remove}--\eqref{f:middlemap}, which involve the shear, restriction, and projection in positive definite metrics. In the real formulas, we may allow $m,b,q$ to vary continuously with $m,b\ge1$, $1\le q\le b$. We apply the observation of \S\ref{s:s:application} on the compact sets $\mHfr\le T$, $mb\le T$. Taking $T=2Rmb$, we obtain all of the bounds on derivatives.

Finally, we have $\fE_{u g}=g_1^{-1}\fE_u$ for $g=(g_1,g_2)\in\cLfr$, which gives the required bounds for $g_1$ and its inverse. The equality in \eqref{f:act} then gives the bounds for $g_2$ and its inverse. Since $\cLfr$ is closed, this proves that the action is proper.
\end{proof}

We now choose a smooth function $0\le\omega_0\le1$ on $[0,\infty)$ that is equal to one on $[0,1]$ and to zero on $[2,\infty)$, and we let $\omega_1$ be a smooth nonnegative function, vanishing near zero, such that $r\omega_1(r)\le1$, with equality for $r\ge1$. We define
\begin{align}
 h_R(u)&=\omega_0(\mHfr(u)/R),&
 W_R(u)&= h_R(u)\,\omega_1\left(\sum_{\gamma\in\Lambda}h_R(u\gamma)\right),
                                                        \label{f:part}\\
 w_R(u)&=\sum_{\gamma\in\Lambda}W_R(u\gamma).                    \notag
\end{align}
We extend these functions by zero outside the regular open set. Then $0\le w_R\le1$, and $w_R=1$ on every orbit meeting the set $\mHfr\le R$. In particular, $w_R\to1$ at every regular frame. On the support of $h_R$, at most $R^{O(1)}$ terms can contribute to the sum defining $W_R$, by the bound on integral matrices in Lemma~\ref{f:proper}. Derivatives of the right translations by these matrices also cost at most powers of $R$. Thus the derivatives of $W_R$ of each fixed order are bounded by powers of $2Rmb$. Finally, the support has volume $R^{O(1)}$ with respect to $d\Omega_\sigma$, by the covering argument in the proof of \eqref{s:e:dist}.

Let $f_0$ be a nonnegative measurable $\Lambda$-invariant function on the regular open set. For $b_0\in\mBfr_\sigma$ represented by $u$, we denote by $\fExp_{b_0} f_0$ the average of $f_0(ug)$ over $g\in\cLfr/\Lambda$ with respect to the invariant probability measure. By the invariance of the measure, this average is independent of the choice of $u$. We then have
\begin{equation}\label{f:reald}
 \int_{\cY_\sigma(\R)} W_R f_0\,d\Omega_\sigma
    =\frac{V_{\cPfr}}{32 V_{\Hm}}
        \int_{\mBfr_\sigma}\fExp_{b_0}(w_R f_0)\,dI_\sigma .
\end{equation}
To see this, we integrate first over the free $\cLfr$-orbits in \eqref{f:realbase}, unfolding $\Lambda$ there; the arithmetic covolume of these orbits is $V_1V_{\cPfr}$. This proves the identity without our having to fix boundary conventions for a fundamental domain.

We now find a small representative of each real orbit by real changes of basis.

\begin{lemma}\label{f:l:realrep}
Suppose that \eqref{f:admiss} holds with $T_*\ge2$ in place of $X^h$. Then the normalized real orbit has a representative $u_0$ satisfying
\begin{equation}\label{f:realrep}
   \mHfr(u_0g)\le (T_* U)^{O(1)}
   \qquad(g\in\cLfr,\ \|g\|+\|g^{-1}\|\le U,\ U\ge2).
\end{equation}
\end{lemma}
\begin{proof}
Using the first real special orthogonal group, we put the metric \eqref{c:e:metric} in standard position. This is possible because the wedge pairing relative to this metric is an orthogonal involution of signature $(3,3)$. By \eqref{m:e:ell}--\eqref{c:e:lscale} and \eqref{f:D}, the normalized quantities $D_K,\Pi,|\ell_i|,|\alpha_i|,|\alpha_i-\alpha_j|$, for $i\ne j$, are bounded above and below by powers of $T_*$, and so are the lengths $\sqrt{2|\ell_i|}D_K^{1/6}|z'_i|/q$ of the components of $l$ in the three eigenlines. Thus the Vandermonde matrix in the $\alpha_i$ gives bounds for the basis $l,B^2l,B^4l$ and for its inverse on its span. The same holds for the image of this basis under $B$, whose singular values there are $|\alpha_i|^{1/2}$.

We choose $v,w$ perpendicular to $l$ in the positive metric, mutually orthogonal and of equal length, with the prescribed area $\sqrt\Pi/\|l\|$ and orientation. We claim that the shear \eqref{f:remove} and its inverse are polynomially bounded. Indeed, $B$ determines the traceless part $T_0$ of the matrix in \eqref{f:reconstruct} by a fixed linear inverse. We may take $S=4T_0 A^{-1}$ modulo the translation line, where $A^{-1}=2D(L)/\Pi$, and $\phi_l^{-1}$ is polynomially bounded by \eqref{l:e:phi}, since $\Pf(l)=\pm1$.

After the shear, we take an orthogonal basis of vectors of equal length in the annihilator of $K_2^\R$ with the prescribed exterior product, whose norm and reciprocal are polynomially bounded by duality with $v\wedge w$. We complete this basis by an orthonormal basis of $K_2^\R$ and the dual bases, exchanging the two members of a middle hyperbolic pair, if necessary, in order to prescribe the determinant. Undoing the shear, we obtain a frame $u_0$ in the given orbit with $\mHfr(u_0)\le T_*^{O(1)}$. The bound \eqref{f:realrep} now follows from \eqref{f:act}, since $\Xi$ undergoes invertible changes on its source and target, since $\fE_{u_0g}=g_1^{-1}\fE_{u_0}$, and since the remaining inverse invariants in \eqref{f:exhaust} are unchanged.
\end{proof}

\begin{prop}\label{f:rep}
For every sufficiently small $\theta>0$, there are $h_0,\epsilon_0>0$ such that, after $O(X^{1-\epsilon_0})$ triples $(K,\chi,\chi')$ are omitted from $\fA_X$, the following holds simultaneously for all $0<h\le h_0$. For each remaining triple and each marking satisfying \eqref{f:admiss}, every integral lift has a representative with
\begin{equation}\label{f:repbound}
                             \mHfr(u^\circ)\le X^\theta .
\end{equation}
\end{prop}
\begin{proof}
We choose $\tau$ sufficiently small in terms of $\theta$, and $h_0\le\tau$ sufficiently small in terms of $\tau$. We exclude the fields of \S\ref{c:s:application}, at a cost of $O(X^{1-\epsilon_0})$ pairs, by \eqref{a:torsion}. We write $u^\circ=u_0(g_1,g_2)$, where $u_0$ is the representative of Lemma~\ref{f:l:realrep} with $T_*=X^\tau$. By \eqref{f:realrep}, it suffices to bound $g_1,g_2$ and their inverses by $X^{O(\tau)}$, after right multiplication by an element of $\Lambda$.

Since the metric at $u_0$ is standard, the columns of $g_1$ realize the lattice $U$ with the metric of $u^\circ$. The exterior square of the change of basis of determinant one found in \S\ref{c:s:application} therefore gives the required bound for $g_1$.

For $g_2$, we use the decomposition of Lemma~\ref{f:vols}. On $E$, the sheared frame gives the vertical lattice $M'/\rho$, which has an oriented basis and inverse of size $X^{O(\tau)}$, by \eqref{c:e:scales} and \S\ref{c:s:application}. On $N_0$, we have the tensor product of Proposition~\ref{c:p:middle}. The two binary bases of \S\ref{c:s:application} give an integral hyperbolic basis satisfying these bounds, since the pairing is, up to sign, the product of the alternating area pairings; we may exchange the two members of a hyperbolic pair to fix the determinant. Comparing these bases with those at $u_0$, we obtain bounds for the two diagonal factors of $g_2$ after right multiplication by an integral point of $\SL_3\times\SO(N_0)$. Here we use the fact that the maps on $E$ and $N_0$ at $u_0$ have polynomially bounded inverses on their images, by construction, and that the shear and \eqref{f:middlemap} are equivariant, while the first factor transports the metrics isometrically.

We now write $g_2$ as the product of the resulting diagonal element and a unipotent element. Right multiplication by an element of the integral radical reduces the latter to a fixed compact set, by the triangular group law in Lemma~\ref{f:vols}. This proves \eqref{f:repbound}.
\end{proof}

\section{Counting frames with finite conditions}\label{f:finite}

In this section, we count marked pairs subject to conditions at finitely many primes. The main result is Proposition~\ref{f:master}. We then describe the local conditions under which a frame that is counted arises from a cubic field and two independent characters.

\subsection{The reference probability}

We must distinguish two local measures: the measure $\mu_p$ of \eqref{f:testprob} is a measure on frames, whereas the measure $\fProb_p$ of \S\ref{l:s:mass} is a measure on the local algebras, classes and marks. In order to compare them, we set
\[
       \frof_p=(i,j,k)=(\ordp m,\ordp b,\ordp q),\qquad i,j\ge0,\quad 0\le k\le j .
\]
We write $P_p(\frof_p)$ for the probability of these exponents under $\fProb_p$, and we define
\begin{equation}\label{f:ap}
     a_p^* = |2^{16}|_p\,2^{\ind_{p=2}}\,
                 v_{1,p}v_{\Hm,p}(1-p^{-3})^3,\qquad
     r_p(\frof_p)=p^{-3(i+j-k)} .
\end{equation}
For a prescribed $\frof_p$, let $B_{p,\frof_p}$ be the function on integral $(L,S)$ that imposes the local conditions of \S\ref{l:s:reverse} and the indicated exponents, and that carries the weight $1/d_p$; we set it equal to zero off the separable invertible locus with $\Pi\ne0$. Then \eqref{l:e:local} gives
\begin{equation}\label{f:Ip}
            I_p(B_{p,\frof_p})=a_p^* r_p(\frof_p) P_p(\frof_p).
\end{equation}
Imposing isomorphism-invariant local restrictions on the left gives the corresponding joint probability on the right. In \eqref{f:ap}, two of the factors $1-p^{-3}$ come from primitivity, and the third comes from $(1-p^{-1})(1+p^{-1}+p^{-2})$.

Since $k\le j$, it follows from \eqref{l:e:bad} that $P_p(0,0,0)=1-O(p^{-2})$. As in \S\ref{l:s:mass}, the local triples $\frof_p=(i(p),j(p),k(p))$ thus give products $m=\prod p^{i(p)}$, $b=\prod p^{j(p)}$ and $q=\prod p^{k(p)}$ that are almost surely finite. More precisely, we have
\[
  0\le\EE_{\fProb_p}[p^{(i+j)/2}]-1
      \ll\sum_{N\ge1}(N+1)p^{-3N/2}\ll p^{-3/2}
\]
with absolute implied constants. Thus, for $\fProb=\prod_p\fProb_p$, monotone convergence gives
\begin{equation}\label{f:moment}
 \EE_{\fProb}[(mb)^{1/2}]
    =\prod_p\sum_{\frof_p}p^{(i+j)/2}P_p(\frof_p)\ll1.
\end{equation}
Consequently, we have $\fProb(mb>U)\ll U^{-1/2}$ for $U\ge1$, and this bound continues to hold when we intersect with any local specifications. We use it in the proof of Theorem~\ref{ce:main}.

\subsection{Precision for the local reconstruction}

We next determine how many $p$-adic digits of $(L,S)$ are needed in order to check maximality, the squareclasses, and the gluing at $2$. We will see that a number of digits that is linear in the valuation of a single polynomial suffices, independently of the contents. We choose a fixed positive integer $C_*$ such that
\begin{equation}\label{f:poly}
              P_* = C_*\,\Pi\,\disc(\alpha)\det\alpha
\end{equation}
is a polynomial with integer coefficients in the integral entries of $(L,S)$. This polynomial is homogeneous and nonzero. Indeed, the power sums of $\alpha$ are $\Tr(B^{2j})/2$ on the regular locus, and so the coefficients of its characteristic polynomial are polynomials with fixed denominators, by Newton's identities. For $L$ as in~\eqref{l:e:base} and generic diagonal $S$, we have $P_*\ne0$. The polynomial is invariant under the equivalences, by~\eqref{f:reconstruct}.

In the next two lemmas, $n_0\ge1$ is an integer, $h=n_0+1$, and $N$ is a sufficiently large absolute multiple of $h$. We say that two $p$-adic quantities are \emph{close} if their difference has valuation at least $N-O(h)$, entrywise in the case of matrices. This relation is preserved by a bounded number of operations with quantities of size $p^{O(h)}$, including inversion when the original inverse satisfies this bound. We first compare two nearby algebras without choosing generators for their maximal orders.

\begin{lemma}\label{f:l:stable}
Let $Y$ be a matrix of order three or four over $\Qp$, self-adjoint for a nonsingular symmetric matrix $Q$. Suppose that the matrices have bounded denominators and that $\det Q$ and the discriminant of the characteristic polynomial $f$ of $Y$ have valuations at most $O(h)$. Let $\widetilde Y,\widetilde Q$ be self-adjoint data close to $Y,Q$, and let $\widetilde f$ be the characteristic polynomial of $\widetilde Y$. Then there is a matrix $U_0$ over $\Qp$, close to the identity, taking each eigenline of $Y$ to the eigenline of $\widetilde Y$ with the close eigenvalue. It identifies the \'etale algebras $\Qp[Y]$ and $\Qp[\widetilde Y]$ and their modules. If the forms are $\Tr(\epsilon xy)$ and $\Tr(\widetilde\epsilon xy)$ in a module coordinate transported by $U_0$, then $\widetilde\epsilon/\epsilon$ and $\widetilde f'(\widetilde Y)/f'(Y)$ are squares of elements close to one.
\end{lemma}
\begin{proof}
The roots of $f$ have bounded denominators, and so the bound on the discriminant shows that the inverses of their pairwise differences have size $p^{O(h)}$. Applying Hensel's lemma in a splitting field of $f$, after clearing fixed denominators, we obtain a unique root of $\widetilde f$ close to each root of $f$. By uniqueness, this bijection of roots commutes with the action of the Galois group. It follows by interpolation that the spectral projections $P_i,\widetilde P_i$ are close, and that the matrix $U_0=\sum_i\widetilde P_i P_i$
is defined over $\Qp$. This matrix is close to $\sum_iP_i^2=I$, and it takes corresponding eigenlines to one another. We transport a module coordinate by $U_0$. In this coordinate, self-adjointness and trace duality express the forms as $\Tr(\epsilon xy)$ and $\Tr(\widetilde\epsilon xy)$. Then the matrix $Q^{-1}U_0^t\widetilde Q U_0$
is multiplication by $\widetilde\epsilon/\epsilon$, and it is close to the identity. Hence this ratio is close to one in every embedding, as is $\widetilde f'(\widetilde Y)/f'(Y)$, by its expression as a product of differences of roots. Both ratios have square roots close to one, since for $d\ge3$ Hensel's lemma gives a square root in $1+p^{d-1}O$ of every element of $1+p^dO$ in the maximal order $O$, also at two.
\end{proof}

\begin{lemma}\label{f:precision}
There is an absolute constant $A_0$ such that, for every integer $n_0\ge1$, the function
\[
           B_{p,\frof_p}\ind_{\ordp P_*<n_0}
\]
is a congruence function of level dividing $p^{A_0(n_0+1)}$. This assertion includes the local algebra and class restrictions described above. Moreover, there are constants $a_1>0$ and $A_1'>0$ such that
\[
                \int_{\ordp P_*\ge n_0} dL\,dS
                        \le A_1' p^{-a_1 n_0+A_1'}
\]
in the integral coordinates, uniformly in $p$.
\end{lemma}

\begin{proof}
We begin with the last assertion. We take a primitive integral direction $v$ with $c_0=P_*(v)\ne0$, we complete $v$ to an integral basis, and we fix the transverse coordinates. Since $P_*$ is homogeneous of degree $d$, the resulting polynomial in one variable has leading coefficient $c_0$. Factoring this polynomial over $\overline{\Q}_p$, we see that each solution of $\ordp P_*\ge n_0$ lies within $p^{-(n_0-\ordp c_0)/d}$ of some root. Each of the $d$ resulting balls meets $\Zp$ in at most one residue class modulo $p^{\max(0,\lceil(n_0-\ordp c_0)/d\rceil)}$. This suffices, since $\ordp c_0$ is bounded uniformly in $p$.

For the first assertion, we start with an accepted point with $\ordp P_*<n_0$, together with a second point congruent to it modulo $p^N$. We must show that the second point is also accepted, with the same local data.

We begin with the cubic algebra, the first class, and the contents. We apply Lemma~\ref{f:l:stable} to $Y=\alpha$ in the basis $L$ and $Q=P_L$. Primitivity persists, and the two matrices are close by \eqref{f:reconstruct}, as one sees using a unit minor of $L$; the integrality of $B$ persists as well. The bounds required in the lemma follow from \eqref{f:poly}, since $\Pi,\disc(\alpha),\det\alpha$ are integral at the accepted point. In the common cubic algebra, with maximal order $O$, the ratio $\widetilde\alpha/\alpha$ is close to one, since $\ordp\det\alpha\le n_0$. Thus $J_\alpha$ and the first class persist. The index has valuation at most $n_0/2$, by the discriminant formula, and it is divisible by the content modulo scalars. Hence the determinants of $1,\alpha,\alpha^2$ and the contents modulo scalars have unchanged valuations under this perturbation. Thus $i,j$ persist, as does the valuation of $a_0=\Pi/8$.

We turn next to the functional and the second class. We use $m=p^i,b=p^j$ at both points, and we write $f$ for the characteristic polynomial of $\alpha$. By interpolation and \eqref{f:field}, we have
\[
 \ell(x)=\Tr(\mu x),\qquad \mu=m^2b^2a_0/f'(\alpha),
 \qquad \epsilon=-2\mu\chi' .
\]
Thus $\widetilde\mu/\mu$ and $\widetilde{\chi}'/\chi'$ are close to one. It follows that the second class and $J_{\chi'}$ are preserved, as is $\gq^{-1}$, which is the trace dual of $O$ divided by $\mu$. Hence $\gb,\gr$ and $d_p$ agree at the two points.

Finally, the six columns of $C=(L,BL)$ give coordinates on both summands, as in \eqref{f:field}. Its Gram determinant is $-\Pi^2\det\alpha$, by skew symmetry, and so $C^{-1}$ has size $p^{O(h)}$. Consequently, the matrix $\widetilde C(U_0\oplus U_0)C^{-1}$ is close to the identity, and it preserves the ambient integral lattice. Thus both summand lattices and the full glued lattice agree in the common coordinates. Their dual lattices also agree, by \eqref{l:e:dual}, since the coefficients of the pairing change by units. The first vector changes by $(U_0^{-1}-I)e_1\in p^j M\subset J_{\chi'}$, and so its order modulo $J_{\chi'}$ is unchanged. For the graph in \eqref{l:e:normgraph}, we divide $\lambda$ by the square root of $\widetilde\alpha/\alpha$ that is close to one. This leaves $\alpha\lambda^2$ fixed and induces the same graph, since the discriminant groups are killed by~$p^{\ordp\Pi}$.
\end{proof}

In particular, \eqref{f:testprob} applies to $B_{p,\frof_p}$ itself. Indeed, we may apply it to the truncated functions of Lemma~\ref{f:precision} and then let $n_0$ tend to infinity, using monotone convergence, since the weight is zero where~$P_*=0$.

\subsection{The count with congruence functions}\label{f:count}

For the sieve, we must allow arbitrary congruence functions as in \S\ref{f:periods}, of level $Q_0$, and we must even allow the conditions at primes dividing $mb$ to be omitted. We set
\begin{equation}\label{f:extended}
   k_*=\prod_p\frac{1-p^{-6}}{k_p a_p^*},\qquad
   \mathfrak m(\frof;b_f)=k_*(mb/q)^3\prod_{p\mid Q_0}\mu_p(b_p).
\end{equation}
The first product converges by \eqref{f:ap} and \eqref{f:kratio}. For the real factor, we set
\begin{equation}\label{f:mubase}
 \fAinf=\frac{2^{15}V_1V_{\Hm}}{4^{r+s-1}r!\,2^s},\qquad
 d\mu_{\frof,\sigma}=
        \frac{dI_\sigma}{\fAinf(mb/q)^3\,6\mDfr_\frof}.
\end{equation}
By Lemma~\ref{f:radial}, the sum of these two measures over the signs, on test functions of the marks, is $dz\,dz'$. We write $\int d\mu_\frof$ for integration over their disjoint union. For a nonnegative smooth compactly supported function $f$ on $(0,\infty)$, and for nonnegative smooth $\Lambda$-invariant functions $f_0$ on the spaces of regular normalized frames, we define
\begin{equation}\label{f:finitecount}
 \mathcal C_X(\frof)=\frac1{2X}\sum_{c\ne0}
      \sum_{u\in\cY_c(\Z)}
      W_{R_0}(u^\circ)f_0(u^\circ)
      f\left(C^6\mDfr_\frof(u^\circ)/X\right)b_f(u).
\end{equation}
Here the summand is taken to be zero outside the regular open set. The weight $1/2$ is that of \eqref{f:orbitweight}. The expressions on the right are defined on the regular real locus even if the projection is imprimitive at some omitted prime. When $b_f$ imposes the reconstruction conditions, as it does below, the factors other than the partition are $\Lambda$-invariant; in particular, the simultaneous negation of $L,S$ preserves the reconstructed data. On an orbit with the prescribed contents, summation over its representatives therefore gives $w_{R_0}$, by freeness.

\begin{prop}\label{f:master}
Suppose that the support of $f$ is contained in a fixed compact subinterval of $(0,\infty)$. Then there are absolute constants $\xi_0,A>0$ and an integer $j\ge1$ such that, if we set
\[
  \mathcal B=(2R_0 mb\,Q_0)^A
      \|f\|_{C^j}\max_{\sigma=\pm1}\|W_{R_0}f_0\|_{C^j(\cY_\sigma(\R))},
\]
then for $R_0\ge2$, uniformly in the contents and the congruence functions, we have
\begin{equation}\label{f:mastereq}
 \mathcal C_X(\frof)
     = c_{r,s}\mathfrak m(\frof;b_f)
        \left(\int_0^\infty f(a)\,da\right)
        \int \fExp_{b_0}\big(w_{R_0} f_0\big)\,d\mu_\frof(b_0)
            + O(X^{-\xi_0}\mathcal B).
\end{equation}
The implied constant depends only on the fixed interval.
\end{prop}
\begin{proof}
We write $U_0=2R_0 mb$. By Lemma~\ref{f:proper}, both $\mDfr_\frof$ and its inverse are $U_0^{O(1)}$ on the support of the partition. Hence $C\ll X^{1/6}U_0^{O(1)}$ on the support of \eqref{f:finitecount}. The chain rule costs only a factor of $U_0^{O_j(1)}$ beyond the two norms above, since $C^6/X\ll U_0^{O(1)}$ wherever a derivative of $f$ contributes. We apply \eqref{f:eff}, with $j$ as there and with $0<\delta<1$. The total normalized error is then bounded by the product of the two norms and
\[
      \frac{(U_0 Q_0)^{O(1)}}{X}
             \sum_{C\ll X^{1/6}U_0^{O(1)}} C^{5-\delta}
        \ll (U_0 Q_0)^{O(1)} X^{-\delta/6}.
\]
Using \eqref{f:reald}, we find that the main term is equal to
\begin{equation}\label{f:preap}
 \frac{k_\infty}{2X}\sum_{\sigma=\pm1}
 \int_{\mBfr_\sigma}\fExp_{b_0}(w_{R_0} f_0)
       \sum_{C=1}^\infty C^5\lambda(\sigma C;b_f)
           f(C^6\mDfr_\frof/X)\,dI_\sigma(b_0).
\end{equation}
Here the factor $32$ in \eqref{f:eff} has cancelled the denominator $32$ in \eqref{f:reald}.

We now apply Lemma~\ref{f:average} at each fixed $b_0$. The variation of $C^5 f(C^6\mDfr_\frof/X)$ is $\ll (X/\mDfr_\frof)^{5/6}\|f\|_{C^1}$, by dilation. Applying \eqref{f:reald} in reverse, we see that the resulting error $E_{\rm av}$ satisfies
\[
 E_{\rm av}\ll X^{-1/6} Q_0 U_0^{O(1)}\|f\|_{C^1}
           \sum_\sigma\int W_{R_0} f_0\,d\Omega_\sigma .
\]
The bound on the volume following \eqref{f:part} shows that these integrals are at most $U_0^{O(1)}$ times the second norm. Thus we may take $\xi_0=\delta/6$, on increasing $A$.

The integral in $C$ that replaces the sum in \eqref{f:preap} is
\[
              \frac{X}{6\mDfr_\frof}\int_0^\infty f(a)\,da
\]
times the finite mean in \eqref{f:AP}. By \eqref{f:mubase}, the resulting coefficient of the two integrals in \eqref{f:mastereq} is
\[
  \frac{\fAinf}{2}(mb/q)^3\frac{k_\infty}{\zeta(6)}
           \prod_{p\mid Q_0}\mu_p(b_p).
\]
We now use \eqref{f:kratio} together with the identities
\begin{equation}\label{f:cancel}
 \prod_p r_p(\frof_p)=(mb/q)^{-3},\qquad
 \prod_p a_p^*=\frac{2^{-15}}{Z_4 Z_2\zeta(3)^3},\qquad
                   \frac{\fAinf}{2}\prod_p a_p^*=c_{r,s}.
\end{equation}
Here the middle product is given by \eqref{l:e:Gvol} and \eqref{l:e:Hvol}, where both integral translation classes at $2$ are included in the factor $2^{-15}$. The coefficient is therefore $c_{r,s}\mathfrak m(\frof;b_f)$, by \eqref{f:extended}, as claimed.
\end{proof}

We may thus write the marked density in the form
\[
             c_{r,s}=\frac{1}{2r!\,2^s\zeta(3)}
                         \cdot 2a_\infty^2\cdot\frac{1}{\zeta(3)^2}.
\]
Here the first factor is the Davenport--Heilbronn density, and the last is the density of two primitive ternary vectors. The middle factor is Malle's predicted average of $(h_2(K)-1)(h_2(K)-2)$. The factor of two comes from the Tamagawa number of $\SO(3,3)$, since $V_1\prod_p v_{1,p}=2$ by \eqref{l:e:Gvol}.

\subsection{Recognizing genuine pairs}\label{f:lower}

It remains to determine when an integral frame counted in \eqref{f:finitecount} actually arises from a cubic field and two independent characters. We first consider the primes at which no condition is imposed. We say that an odd prime $p$ is \emph{bad} for an integral frame if $\Xi$ drops rank modulo $p$, or if it has full rank there and $p^2\mid A_1\Delta$, where we use \eqref{f:locchart}.

\begin{lemma}\label{f:dp}
At an odd prime that is not bad, the local conditions of \S\ref{l:s:reverse} hold on the regular locus, and we have $\frof_p=(0,0,0)$ and $d_p=1$.
\end{lemma}
\begin{proof}
Since $p^2\nmid A_1\Delta$, both individual square divisors are excluded. By Lemma~\ref{l:l:good}, these conditions hold and $p\nmid mb$. Suppose that $p\mid a_0$. Then $p\nmid\Delta$, so that the cubic algebra is unramified, and $\ordp a=1$ for $a=[O:\Zp[\alpha]]$ locally. Over an unramified splitting extension, two coordinates of $\alpha$ coincide modulo $p$, and the remaining singleton is the distinguished degree-one prime $\gp$ in \S\ref{l:s:glue}. Indeed, $\ell_i=\ell(\alpha^2)/\prod_{j\ne i}(\alpha_i-\alpha_j)$ has valuation zero at the two coincident coordinates and valuation one at the singleton, and so $\gq$ is supported at the singleton. The condition $J_\alpha^{-1}\subset p\gp^{-1}$ would make both coincident coordinates of $\alpha$ divisible by $p^2$, and their difference would then force $\ordp a\ge2$, by the Vandermonde formula. Thus the extra sign at odd primes in Theorem~\ref{l:t:orbits} does not occur.
\end{proof}

The local reconstruction conditions alone do not imply that the cubic algebra is a field, or that the two characters are independent. To detect these global properties, we use the following terminology. For a property of the local data at a prime, we say that an odd prime $p$ is a \emph{witness} for that property if the property holds at $p$. We require witnesses for each of the following three properties:
\begin{enumerate}
 \item the local cubic algebra is the unramified cubic field;
 \item the local cubic algebra is the product of $\Qp$ and its unramified quadratic extension;
 \item the local cubic algebra is split, and the two local classes are independent.
\end{enumerate}
A witness for the first property forces the cubic algebra to be a field, a witness for the second rules out a cyclic field, and a witness for the third proves the independence of the two characters. Each of these properties has probability bounded below by an absolute positive constant under $\fProb_p$, by the masses of the algebras and, in the split case, by the fact that six of the sixteen ordered pairs of classes are independent.

\begin{lemma}\label{f:l:genuine}
Let $u$ be an integral frame on the regular real locus that satisfies the reconstruction conditions at all primes and has a witness for each of the properties \textup{(i)}--\textup{(iii)}. Then $u$ arises from a marked pair of independent ordinary characters of a non-Galois cubic field. The weight on its orbit is \eqref{f:orbitweight}, multiplied by $w_{R_0}\le1$ when the real partition is used.
\end{lemma}
\begin{proof}
The projected frame is primitive at every prime, and so it gives integral $L,S$ by Lemma~\ref{f:orbits}. The local exponents determine the contents uniquely, and $\Pi/8=a_0$ by the valuations and positivity. The coordinates in \eqref{f:field} agree with those in \S\ref{l:s:reverse} up to squares of units at each prime. The two ideal equalities hold locally at every prime, and the finite conditions together with the positivity at the real places give ordinary unramified characters. Finally, the three witnesses show that the cubic algebra is a non-Galois field and that the two characters are independent.
\end{proof}

\section{Removing the two marks}\label{unmark}

We return to the triples $(K,\chi,\chi')$ of Theorem~\ref{independent}. For a fixed triple, the two marks range independently over the primitive vectors of two lattices of covolume one, and each lattice therefore contributes a density of $1/\zeta(3)$ as the region expands. The difficulty is that the lattices vary with the triple, and that we must let the region expand quite slowly with $X$.

In this section, we show that the errors in these two approximations may be summed in absolute value, even after the two counts are multiplied together. This allows us to impose arbitrary restrictions on the triples. We also need the same assertion when the restrictions on the marks that are imposed in the preceding sections are in force.

\begin{prop}\label{m:p:remove}
Let $\Psi$ be a nonnegative regular test function of integral one that is a finite sum of products of smooth compactly supported functions of $z$ and $z'$, and let $\Psi_R(z,z')=R^{-6}\Psi(z/R,z'/R)$. Let $\mathcal A$ be any subset of the triples in $\mathcal A_X$, and let $L_\chi,L_{\chi'}$ be the normalized ideal lattices of Lemma~\ref{m:l:pencil}. Then, uniformly for $R\ge1$, we have
\begin{equation}\label{f:riemann}
 S_R(\mathcal A):=\sum_{(K,\chi,\chi')\in\mathcal A}
 \ \sum_{\substack{z\in(L_\chi)_{\rm prim}\\ z'\in(L_{\chi'})_{\rm prim}}}
       \Psi_R(z,z')
       =\frac{\#\mathcal A}{\zeta(3)^2}
          +O_{\Psi,\epsilon}\big(X^{1+\epsilon}/R\big).
\end{equation}
Now let $S_R^\circ(\mathcal A)$ denote the same sum restricted to $mb\le X^\lambda$, where each marking is weighted by the average of $w_{X^\theta}$ in \eqref{f:part} over the $8\prod_p d_p$ orbits of Theorem~\ref{l:t:orbits}. Let $\theta,h_0$ be as in Proposition~\ref{f:rep}, let $0<\lambda\le h_0$, and let $\nu$ be as in Proposition~\ref{c:p:index} for $\sigma=\lambda/2$. If $R=X^\varrho$ with $0<\varrho<\min(\nu,\lambda/2)$, then for some $c>0$, we have
\[
       S_R^\circ(\mathcal A)=S_R(\mathcal A)+O(X^{1-c})
                  =\frac{\#\mathcal A}{\zeta(3)^2}+O(X^{1-c}).
\]
The error terms are uniform in $\mathcal A$.
\end{prop}
\begin{proof}
Let $\Lambda_0$ be a unimodular ternary lattice with successive minima $\lambda_i$, and let $v_1$ be a shortest vector. We first leave out the line through $v_1$, since it contains only two primitive vectors, however short $v_1$ may be. We claim that, for a smooth compactly supported function $f$ and any $t>0$, we have
\[
 \sum_{v\in\Lambda_0\setminus\R v_1}f(v/t)
        =t^3\int f+O_f(t^2\lambda_3).
\]
Suppose first that $t\ge\lambda_3$. Then the fundamental parallelepipeds of a reduced basis that meet the support have total volume $O_f(t^3)$, and the oscillation of the summand on each of them is $O_f(\lambda_3/t)$, which gives the estimate for the sum over the whole lattice. The omitted line contributes $O_f(1+t/\lambda_1)=O_f(t^2\lambda_3)$, since $\lambda_1\lambda_2\lambda_3\asymp1$. Suppose next that $t<\lambda_3$. Then the main term is itself within the error term. Moreover, if any vector off the line contributes, then $\lambda_2\ll_f t$, and so the number of vectors in the support is
\[
          \ll_f\prod_i(1+t/\lambda_i)
                     \ll_f t^2/(\lambda_1\lambda_2)
                     \ll_f t^2\lambda_3 .
\]
This proves the claim. We may now apply M\"obius inversion with $t=R/d$. Only finitely many $d$ contribute to the lattice sum, and the errors are summable, since they are $O_f(R^2\lambda_3/d^2)$. Restoring the two primitive vectors $\pm v_1$ on the omitted line, we obtain
\[
 R^{-3}\sum_{v\in\Lambda_{0,\rm prim}}f(v/R)
          =\zeta(3)^{-1}\int f+O_f(\lambda_3/R).
\]
In order to apply this estimate to both marks, we set $V=\max\{H_3(\chi),H_3(\chi')\}\ge1$, where the inequality holds because a unimodular lattice has last minimum at least one. Multiplying the two estimates and averaging over the finite symmetries, we obtain an error of $O_\Psi(V/R+V^2/R^2)$ for each pair. If $V\ge U$, then at least one of the two characters is counted by Lemma~\ref{m:l:pencil} at the threshold $U$. Once this character and its field have been chosen, there are at most $h_2(K)$ choices for the other character. Applying the lemma and \eqref{a:torsion} with $\epsilon/2$, we find that there are $O_\epsilon(X^{1+\epsilon}/U^3)$ such triples for $U\ge1$. Thus the contribution to $\sum V^2$ from the range $U\le V<2U$ is $O_\epsilon(X^{1+\epsilon}/U)$, which is summable over dyadic $U$. This proves \eqref{f:riemann}, even when the errors are summed in absolute value.

For the second assertion, we omit the pairs excluded by Proposition~\ref{f:rep}, as well as those lying over the exceptional fields of Proposition~\ref{c:p:index}. By \eqref{a:torsion}, the union of these two sets has size $O(X^{1-c})$ for some $c>0$. Applying \eqref{f:riemann} to this union with $\epsilon<\varrho$, we see that its markings have total weight $O(X^{1-c})$, after decreasing $c$. Since $0\le w_{X^\theta}\le1$, the same bound holds in the restricted sum. \pagebreak 

For every remaining pair, a marking in the support satisfies
$\|\sqrt\chi\,y\|\ll X^{1/6}R=o(X^{1/6+\nu})$,
and thus $m,b\le X^{\lambda/2}$ by Proposition~\ref{c:p:index}. The regularity of the fixed support gives \eqref{f:admiss} with $h=\lambda$, and so every lift has $w_{X^\theta}=1$, by Proposition~\ref{f:rep} and \eqref{f:part}. The two weights therefore agree on all of the remaining markings, which completes the proof.
\end{proof}

We fix such a function $\Psi$ for the rest of the paper, as follows. We take small balls about a regular pair of vectors of lengths comparable to one, chosen so as to avoid also the zeros of $\det(1,z^2,\mathbf e (z')^2)$ for each real sign pattern $\mathbf e$ in \S\ref{narrow:patterns} when $K$ is totally real; this excludes only finitely many proper algebraic sets. We then let $\Psi$ be the average, over the choices of signs and orderings, of a product of smooth bump functions of integral one on the two balls.

\section{The quantitative count and arithmetic progressions}\label{ce:sec}

In order to deduce the second moments, we must count fields, single characters, and pairs of characters subject to the same local restrictions. These restrictions may include a congruence condition on the discriminant, even at a ramified prime, and the density of such a condition depends on the local algebra. For instance, at an odd unramified prime, the Frobenius element determines the quadratic character of the discriminant. In this section, we prove a quantitative count, Theorem~\ref{ce:main}, that allows all of these restrictions.

\subsection{The local measures}

For the signature $(r,s)$, let $w=r+s-1$ and $a_\infty=2^{-w}$. We count the field alone for $j=0$, the field together with a nontrivial quadratic character for $j=1$, and the field together with an ordered pair of distinct nontrivial quadratic characters for $j=2$. The following table gives the real factor $b_\infty$ relative to the count of fields, where $\mathrm o$ and $\mathrm n$ indicate the ordinary and narrow class groups, respectively.
\[
\begin{array}{c|c|cc}
 j&\text{groups in order}& (3,0)&(1,1)\\ \hline
0&\text{none}&1&1\\
1&\mathrm o&a_\infty&a_\infty\\
1&\mathrm n&4a_\infty&a_\infty\\
2&\mathrm o,\mathrm o&2a_\infty^2&2a_\infty^2\\
2&\mathrm o,\mathrm n&8a_\infty^2&2a_\infty^2\\
2&\mathrm n,\mathrm n&20a_\infty^2&2a_\infty^2
\end{array}
\]
Interchanging the two characters gives the row for $\mathrm n,\mathrm o$.

For a cubic \'etale algebra $E/\Qp$, let $C(E)$ denote the group of unramified squareclasses in $E^\times/E^{\times2}$ of square norm. If $E$ has $k$ field factors, then $|C(E)|=2^{k-1}$ by \eqref{l:e:norm}. We recall from \S\ref{l:s:mass} that
\[
             w_p(E)=\frac{|D_E|_p}{|\aut E|(1+p^{-1}+p^{-2})},
\]
where $D_E$ is the discriminant of any integral basis of the maximal order.

We choose $E$ with probability $w_p(E)$, and we then draw $j$ elements of $C(E)$ independently and uniformly, with replacement. Thus characters that are globally independent may coincide locally, or may even both be trivial. Independently, we choose $u$ according to the normalized Haar measure on $\Zp^\times$. The local variable corresponding to the signed discriminant is then
\begin{equation}\label{ce:D}
                              D_E u^2,
\end{equation}
which is independent in law of the chosen integral basis. \pagebreak 

Let $\mathfrak{M}\ge1$. At each prime $p^e\Vert \mathfrak{M}$ with $e>0$, we impose any condition on the algebra, on the classes up to simultaneous isomorphism, and on the residue of \eqref{ce:D} modulo $p^e$. At each prime $p\nmid \mathfrak{M}$, we allow any condition on the algebra and the classes that includes every possibility with $\ordp D_E\le1$. We write $P_p$ for the probability of the condition at $p$. In the corresponding global conditions, we use the signed discriminant $\disc K$.

\begin{thm}\label{ce:main}
Let a row of the table and a signature $(r,s)$ be given. Then the number of isomorphism classes of non-Galois cubic fields $K$ of this signature with $|\disc K|\le X$, equipped with $j$ independent quadratic characters in the indicated order and satisfying the local conditions above, is
\begin{equation}\label{ce:answer}
 \frac{b_\infty X}{2r!\,2^s\zeta(3)}\prod_p P_p
                         +O(\mathfrak{M}^A X^{1-\delta}).
\end{equation}
Here $A,\delta>0$ are absolute constants, and the implied constant is uniform in the specifications.
\end{thm}

The product of probabilities converges, since the total mass of the cubic algebras with discriminant exponent at least two is $O(p^{-2})$. We may sum \eqref{ce:answer} over at most $\mathfrak{M}$ residues in order to allow arbitrary conditions modulo $\mathfrak{M}$ on the discriminant, on increasing $A$. We may also replace $\disc K$ by $D_K$, by changing signs in the conditions for the complex signature.

The proof of Theorem~\ref{ce:main} occupies the remainder of this section, together with Appendix~\ref{ce:single}. We prove the formula first on the interval $X<D_K\le2X$ for $\mathfrak{M}\le X^\lambda$, where $\lambda>0$ is sufficiently small. We divide all counts by $X$, so that a power saving means an error of $O(X^{-c})$ for some fixed $c>0$. The rows for fields and for single characters are proved by a common argument in Appendix~\ref{ce:single}. In the remainder of this section, we count ordinary pairs, and finally, in \S\ref{narrow:patterns}, we relax the conditions at infinity.

\subsection{Two observations on sieving}\label{ce:finite}

Our first observation shows how to impose many congruence conditions using only small moduli. Throughout this subsection, we suppose that, for a fixed nonnegative real weight and any product of congruence functions $0\le b_p\le1$ of total level $L$, the count divided by $X$ is
\begin{equation}\label{ce:input}
              J\prod_p\mu_p(b_p)+O(X^{-\xi}L^B),
\end{equation}
where the $\mu_p$ are probability measures. We wish to impose such functions at all primes $p\le Y=X^{\beta_0}$, where $\beta_0>0$ is small. At certain primes, which we call \emph{compulsory}, we expand $b_p$ directly. At the other primes, where failures are rare, we use inclusion and exclusion.

\begin{lemma}\label{ce:l:small}
Let $D_0$ be the product of the compulsory primes. We set $h_p=b_p$ for $p\mid D_0$ and $h_p=1-b_p$ otherwise, and we write $h_p$ as a sum of disjoint pieces $h_{p,n}$, $n\ge0$. Suppose that each piece, as well as a $[0,1]$-valued majorant $H_{p,n}$ of $\sum_{i\ge n}h_{p,i}$, has level dividing $p^{B_1(1+n+e_p)}$ with $\prod p^{e_p}\le M_0$, and that for some $b_1>0$ we have
\begin{equation}\label{ce:cost}
 \sum_{n\ge0}p^{b_1(1+n)}\mu_p(H_{p,n})
 \ll
 \begin{cases}
      p^{B_1},&p\mid D_0,\\
      p^{-1-b_1},&p\nmid D_0 .
 \end{cases}
\end{equation}
Then the count divided by $X$, with $b_p$ imposed at every prime $p\le Y$, is equal to $J\prod_{p\le Y}\mu_p(b_p)$ up to an error of
\begin{equation}\label{ce:error}
             O\big(J D_0^{O(1)}Y^{-b_1}
                            +X^{-\xi}(M_0Y)^{O(1)}\big).
\end{equation}
\end{lemma}
\begin{proof}
We expand in increasing order of the primes, recording each term by the product $d$ of the factors $p^{1+n}$ for its selected pieces. At the next prime $p$, we retain the constant term of $1-h_p$ if $p\nmid D_0$. \pagebreak For each $d$, we stop at the first index $n$ for which $d'=dp^{1+n}>Y$, and we bound the whole tail at that prime by $H_{p,n}$ times the preceding pieces in absolute value; this is legitimate, since the unexpanded factors are at most one. We have $d'\le Y^2$, and the largest prime factor of $d'$ identifies the stopping prime. Thus the completed terms and the bounds for the stopped terms number $O(Y^2)$ in all, and they have level at most $(M_0d')^{B_1}$ (where we use $d'=d$ on completion). This is the only range of levels required in \eqref{ce:input}. A bounded number of disjoint congruence functions per piece costs at most a further power of $Y$.

In the product measure, the bounds for the stopped terms have total integral at most
\[
 Y^{-b_1}\prod_{p\le Y}\left(1+\sum_{n\ge0}p^{b_1(1+n)}\mu_p(H_{p,n})\right)
     \ll Y^{-b_1}D_0^{O(1)},
\]
as one sees by inserting the factor $(d'/Y)^{b_1}$. Applying \eqref{ce:input} to the completed terms and to the stopped bounds, we obtain \eqref{ce:error}.
\end{proof}

Our second observation allows us to detect global properties, such as irreducibility, by means of witnesses in the sense of \S\ref{f:lower}.

\begin{lemma}\label{ce:l:witness}
For a given property of the local data, let $Z_p$ be the indicator function of the event that $p$ is a witness for it. Suppose that $Z_p$ is a congruence function of level $p^{O(1)}$ and of mean $\gamma_p\gg1$ at each prime $Y/2<p\le Y$, where the primes dividing $2M_0D_0$ may be omitted, provided that $M_0D_0\le X^{O(1)}$. Then the count divided by $X$ of the points having no witness in this range, for any one of a fixed number of such properties, is
\begin{equation}\label{ce:werror}
                  O(JY^{-1}\log Y+X^{-\xi}Y^{O(1)}).
\end{equation}
\end{lemma}
\begin{proof}
Dropping all other congruence functions, we majorize the indicator function of the absence of a witness by $(\sum_p(Z_p-\gamma_p))^2/(\sum_p\gamma_p)^2$. The sum of the absolute values of the coefficients of this expression is $O(1)$, and its mean in the product measure is $O((\sum_p\gamma_p)^{-1})$, by independence. The bound now follows from \eqref{ce:input} and the prime number theorem.
\end{proof}

\subsection{The discriminant condition for two characters}

For two independent characters, we must check that fixing the contents does not bias the discriminant within its local squareclass. In the notation of Sections~\ref{f:begin}--\ref{f:finite}, we fix the global integers $\frof=(m,b,q)$. The signed discriminant in the local conditions is represented by
\begin{equation}\label{ce:raw}
                         \frac{\Delta}{256m^6 b^4}.
\end{equation}
At an accepted local point, this quantity is integral and belongs to the class $D_E\Zp^{\times2}$. Indeed, the discriminant of the characteristic polynomial of $\alpha$ is $D_E$ times the square of the determinant of $1,\alpha,\alpha^2$ in an integral basis. By \eqref{l:e:raw}, we have $\disc(\alpha)=(\Pi/8)^2\Delta/256$, and by the local index condition the determinant is $m^3b^2\Pi/8$ up to a unit. Dividing by $(m^3b^2\Pi/8)^2$, we obtain \eqref{ce:raw}. At an arithmetic point, \eqref{l:e:discriminant} gives equality with $\disc K$ as integers.

\begin{lemma}\label{ce:units}
In the measure of \eqref{f:Ip}, conditionally on the local algebra, the two classes and the three exponents, the distribution of \eqref{ce:raw} is \eqref{ce:D}.
\end{lemma}

\begin{proof}
Let $t\in\Zp^\times$, and let $g\in\GL_4(\Zp)$ have determinant $t$. We set $G=\Wdg^2g$ and $h=\diag(1,1,t^{-1})$, and we apply the measure-preserving change of variables
\begin{equation}\label{ce:unitaction}
                     (L,S)\longmapsto
                        (G L h,\, t^{-1}g S g^t).
\end{equation}
The wedge pairing is multiplied by $t$ under $G$. The new Gram matrix of the three columns is $t h^t P_L h$, and so $\Pi$ is multiplied by $t$. By \eqref{f:reconstruct}, the matrix $A$ becomes $t g^{-t}A g^{-1}$; indeed, the two stars each contribute $t$, and the change of columns contributes $t^{-1}$. Hence $T$ and $B$ are conjugated by $g$ and $G$, respectively, and the element $\alpha$ is unchanged in the transported algebra. By \eqref{l:e:raw}, we have
\[
                             \Delta\longmapsto t^{-2}\Delta .
\]
We claim that all of the local conditions and weights in \eqref{f:Ip} are preserved. Indeed, $G$ identifies the two summands, their lattices, and the ambient lattice with the corresponding new ones, and it takes the first vector to the new first vector. The functional $\ell$ in \eqref{f:field} is multiplied by $t$, as is the pairing, and so $\chi'$ is unchanged. The dual lattices in the cubic algebra are unchanged, since $t$ is a unit. The ideals, their gluing, and the order used to define the exponent of $q$ are therefore the same. It follows that the conditional distribution on $D_E\Zp^{\times2}$ is invariant under multiplication by all squares of units, as desired.
\end{proof}

In particular, the distribution is as stated even though the unit parts of $m,b$ may involve all the other primes. As a condition modulo $p^e$, the quantity \eqref{ce:raw} requires at most $e+O(1+\ordp(mb))$ digits of the original integral coordinates. The denominator at two costs only a fixed number of extra digits.

\subsection{A quantitative real truncation}\label{ce:real}

In order to sum over the contents, we must remove the weight $w_{R_0}$ with a uniform error.

\begin{lemma}\label{ce:trunc}
Suppose that the bounds \eqref{f:admiss} hold with $T\ge2$ in place of $X^h$. Then there are absolute constants $A_4,c_4>0$ such that, on any such base point $b_0$ and for $U\ge2$, we have
\[
       \fExp_{b_0}(1-w_{R_0})\ll U^{-c_4}
                   \qquad\text{if }R_0\ge(TU)^{A_4}.
\]
\end{lemma}

\begin{proof}
We use the representative $u_0$ of \eqref{f:realrep}. We claim that on $\cLfr/\Lambda$, outside a set of probability $O(U^{-c_4})$, we can choose a representative $g$ with $g,g^{-1}$ bounded by $U^{O(1)}$. To see this, we note that the reductive factors are covered, up to components, by
\[
                        \SL_4,\quad\SL_3,\quad\SL_2\times\SL_2.
\]
The first covering is given by the exterior square. For the last, we identify the two hyperbolic planes of $N_0$ with the space of $2$ by $2$ matrices equipped with the determinant form; left and right multiplication then give the covering, since the kernel is finite and both groups have dimension six. The images of the indicated integral groups have finite index in the corresponding arithmetic groups, since they are lattices there. The reduced basis argument of Appendix~\ref{ce:single} applies to each factor. We write the resulting element as the product of the chosen diagonal representative and a unipotent element, in that order. Right multiplication by an element of the integral radical reduces the latter to a fixed compact set, by the triangular group law in Lemma~\ref{f:vols}. This proves the claim.

The lemma now follows from \eqref{f:realrep} and \eqref{f:part}.
\end{proof}

\subsection{The pair count with finite conditions}\label{ce:pair}

We bound the desired count from above and below by two smoothed counts of marked frames. We use $R_0=X^\theta$ in the partition, and we take $f_0=\Psi_R$ in \eqref{f:finitecount}, with $R=X^\varrho$. For $f$, we take either the smooth minorant $f^-$ or the smooth majorant $f^+$ of $\ind_{(1,2]}$ used in Appendix~\ref{ce:single}. Let $T=X^\lambda$. We add \eqref{f:finitecount} over $q\mid b$ and $mb\le T$, imposing the local conditions at all primes through $Y=X^{\beta_0}$. We denote by $F_X^-$ and $F_X^+$ the respective sums obtained after we require witnesses for the three properties of \S\ref{f:lower} among the primes $Y/2<p\le Y$ prime to $2\mathfrak{M}mb$, and discard the frames having a bad prime above $Y$. We first evaluate both sums without these last two restrictions.

For each $\frof=(m,b,q)$, we set
\[
  J_\infty(\frof)=
   c_{r,s}\left(\int f\right)
          \int \fExp_{b_0}(w_{R_0} f_0)\,d\mu_\frof(b_0).
\]
This quantity is bounded uniformly, since $0\le w_{R_0}\le1$ and $\int\Psi_R=1$.

We take any congruence functions of total level $L$, including those that omit some primes dividing $mb$ or that take a nonzero value on rank failure. By Proposition~\ref{f:master} and \eqref{f:extended}, we have \eqref{ce:input} with the probabilities $\mu_p$ defined just before \eqref{f:testprob} and with
\begin{equation}\label{ce:J}
                     J=k_*(mb/q)^3 J_\infty(\frof).
\end{equation}
Indeed, the error in \eqref{f:mastereq} is $O\big(X^{-\xi_0+O(\theta+\lambda+\varrho+\omega)} L^A\big)$.
Here the $C^j$ norm of $f$ costs $O(X^{j\omega})$. The fixed test function $\Psi$ and its dilates have bounded derivatives, and the bounds following \eqref{f:part} give only polynomial losses in $R_0,T$. Hence we may take $\xi=\xi_0/2$ for all sufficiently small exponents.

We now verify the hypothesis \eqref{ce:cost} of Lemma~\ref{ce:l:small}. The necessary modulus depends on the valuation of $P_*$, and so we group the frames according to this valuation.
We assume that $Y\ge2\mathfrak{M}mb$, and we make the primes dividing $2\mathfrak{M}mb$ compulsory. For $p\le Y$, we take $b_p$ to be $B_{p,\frof_p}$ times the local specification on the full-rank locus, and zero on rank failure. We adjoin the independent unit $u$ of \eqref{ce:D} to the probability space of \S\ref{f:finite}. By \eqref{f:testprob}, \eqref{f:Ip} and Lemma~\ref{ce:units}, we have
\begin{equation}\label{ce:localmean}
 \mu_p(b_p)=\frac{k_p a_p^*}{1-p^{-6}}\,r_p(\frof_p)\,
       \fProb_p(\frof_p,\text{local condition}).
\end{equation}
At a noncompulsory prime, we have $\frof_p=(0,0,0)$, and so this mean is $1+O(p^{-2})$. Indeed, $k_pa_p^*=1+O(p^{-2})$ by \eqref{f:kratio} and \eqref{f:ap}, the exponents vanish with probability $1-O(p^{-2})$ by \eqref{l:e:bad}, and the specification can exclude only discriminant exponents that are at least two.

On the full-rank locus, we partition the values $v=\ordp P_*$ into the intervals $d_*n\le v<d_*(n+1)$, for a sufficiently large fixed integer $d_*$, and we assign rank failure to $n=0$. The polynomial is nonzero on the regular arithmetic frames, and its zero set has measure zero in the local coordinates. For $n\ge1$, we take $H_{p,n}$ in \S\ref{ce:finite} to be the full-rank indicator times $\ind_{v\ge d_*n}$. Its mean is $O(p^{-3n})$, by Lemma~\ref{f:precision} and \eqref{f:testprob}, on increasing $d_*$. We take $H_{p,0}=1$ at compulsory primes. At every other prime, we take $H_{p,0}=1-b_p\ind_{\mathrm{full\ rank},\,v<d_*}$, which majorizes $1-b_p$ and has mean at most $\mu_p(1-b_p)+\mu_p(H_{p,1})\ll p^{-2}$. All pieces and majorants have level $p^{O(1+n+\ordp(\mathfrak{M}mb))}$, by Lemma~\ref{f:precision} and \eqref{ce:raw}. This proves \eqref{ce:cost}, for example with $b_1=1/4$, $D_0\le2\mathfrak{M}mb$ and $M_0=\mathfrak{M}mb$.

The dependence of \eqref{ce:J} on $mb/q$ now cancels. Indeed, we have $\prod_{p\le Y}r_p(\frof_p)=(mb/q)^{-3}$ by \eqref{f:cancel}, and so multiplying \eqref{ce:localmean} over the primes $p\le Y$ gives
\begin{equation}\label{ce:finiteanswer}
 k_*(mb/q)^3\prod_{p\le Y}\mu_p(b_p)
    =\prod_{p\le Y}\fProb_p(\frof_p,\text{local condition})
                \prod_{p>Y}\frac{1-p^{-6}}{k_p a_p^*}.
\end{equation}
On the product probability space, let $B_Y=\prod_{p\le Y}p^{i(p)+j(p)}$, and let $\mathcal U_Y$ denote the specifications through $Y$. Since $T\le Y$ and $k(p)\le j(p)$, the lists of exponents through $Y$ with $B_Y\le T$ are in bijection with the triples $m,b,q$ with $mb\le T$ and $q\mid b$. Summing \eqref{ce:finiteanswer} over these triples, we therefore obtain
\begin{equation}\label{ce:collapse}
     \fProb(B_Y\le T,\mathcal U_Y)
          \prod_{p>Y}\frac{1-p^{-6}}{k_p a_p^*}
          =\prod_p P_p+O(Y^{-1}+T^{-1/2}).
\end{equation}
Indeed, the product over the primes above $Y$ is $1+O(1/Y)$, and the specifications at these primes fail with total probability $O(1/Y)$, since $\mathfrak{M}\le Y$. Finally, we have $B_Y\le mb$, and so \eqref{f:moment} bounds the discarded probability by $O(T^{-1/2})$, uniformly even when some $P_p=0$.

To ensure that the reconstructed pairs are independent and that the cubic fields are non-Galois, we impose the witnesses of \S\ref{f:lower}.
In order to apply Lemma~\ref{ce:l:witness}, at each prime in the interval $Y/2<p\le Y$ we take $Z_p$ to be the indicator function of full rank, the indicated property, the zero exponents, and the condition $\ordp P_*<n_*$, where $n_*$ is a sufficiently large fixed constant. That is, we use the underlying indicator function, dropping the weight $1/d_p$. Each of the three properties has probability $\gg1$ under $\fProb_p$. By \eqref{ce:localmean} and \eqref{l:e:bad}, the same lower bound holds under $\mu_p$ after the zero exponents are imposed, even with the weight $1/d_p$. By Lemma~\ref{f:precision} and \eqref{f:testprob}, the further restriction on $\ordp P_*$ costs $O(p^{-a_1n_*+A_1'})$, and all of the functions $Z_p$ have level $p^{O(1)}$.

\subsection{The count of ordinary pairs}\label{ce:finish}

We must take $Y$ small enough to control the moduli in the preceding expansion, and yet large enough to apply the sieve of Proposition~\ref{s:p:frame} above $Y$.
We use $\mathfrak{M}\le T=X^\lambda$ and $Y=X^{\beta_0}$, and we take $\theta,\omega,\lambda,\varrho$ sufficiently small for \eqref{ce:input} to hold with $\xi=\xi_0/2$. With $b_1=1/4$, the total normalized error from Lemmas~\ref{ce:l:small} and~\ref{ce:l:witness} satisfies
\begin{equation}\label{ce:sumerror}
       E_{\rm fin}\ll T^{B_2}Y^{-1/4}+X^{-\xi}(TY)^{B_2}
\end{equation}
for an absolute constant $B_2\ge1$. Indeed, we have $D_0,M_0\le 2T^2$ and $J\ll T^3$, and there are at most $T^3$ triples.

We choose the positive exponents in the following order, subject to the preceding bounds. We take $\lambda$ small enough also for both counts of Appendix~\ref{ce:single}. Here $\theta_1,\delta_1$ are given by Proposition~\ref{s:p:frame} with $\epsilon=\beta_0$, with $\delta_1$ decreased to at most one, and $A_4$ is as in Lemma~\ref{ce:trunc}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}cll@{}}
\toprule
Exponent & Choice & Use\\
\midrule
$\beta_0$ & $<\xi/(4B_2)$ & $Y=X^{\beta_0}$\\
$\theta$ & $<\theta_1/13$ & $R_0=X^\theta$\\
$\omega$ & sufficiently small & transition width $X^{-\omega}$\\
$\tau$ & sufficiently small in terms of $\theta$ & Proposition~\ref{f:rep}\\
$h_0$ & $\le\tau$, sufficiently small in terms of $\tau$ & Proposition~\ref{f:rep}\\
$\lambda$ & $<\min\{\beta_0/(8B_2),h_0,\theta/(3A_4),\delta_1/200\}$ & $T=X^\lambda$\\
$h$ & $=\lambda$ & \eqref{f:admiss}\\
$\nu$ & Proposition~\ref{c:p:index} with $\sigma=\lambda/2$ & first mark\\
$\varrho$ & $<\min\{\nu,\lambda/2\}$ & $R=X^\varrho$\\
\bottomrule
\end{tabular}
\end{center}
Then $2\mathfrak{M}T\le Y$ for large $X$, and \eqref{ce:sumerror} is $O(X^{-\beta_0/8}+X^{-\xi/2})$.

We now bound the contribution of the frames with a bad prime above $Y$.
For this, we use only the facts that the test function $\Psi_R$ is $O_\Psi(R^{-6})$ and that $|a(z,z')|\asymp_\Psi R^4$ on its regular support. We have $mq^2\le (mb)^2\le T^2$. By \eqref{f:c}, we therefore have $X^{1/6}R^4/T^2\ll_\Psi C=|c|\ll_\Psi X^{1/6}R^4$.
On a dyadic range $V^2\le C<2V^2$, we have $X^{1/13}\le V\le X$ for large $X$, since $1/12-\lambda>1/13$. Thus $V^{\beta_0}\le Y$, and the inequality $13\theta<\theta_1$ gives $\|l^\circ\|+\|F^\circ\|\ll X^\theta=o(V^{\theta_1})$. On the regular support, we have $\rank\Xi=3$ and $A_1\Delta\ne0$, by \eqref{f:reconstruct} and \eqref{l:e:raw}. Proposition~\ref{s:p:frame} therefore bounds the number of bad frames by $O(V^{12-\delta_1})$, and these bounds sum geometrically. Since there are at most $T^3$ triples, and since the weight is $O_\Psi(R^{-6})$ per frame before normalization, the loss is
\[
   \ll X^{-1}T^3 R^{-6}(X^{1/6}R^4)^{6-\delta_1/2}
   \le X^{-\delta_1/12+3\lambda+18\varrho}\le X^{-\delta_1/60}.
\]
Every surviving frame satisfies the reconstruction conditions and has $d_p=1$ for $p>Y$, by Lemma~\ref{f:dp}. It therefore arises from a genuine pair, by Lemma~\ref{f:l:genuine}. At every prime $p>Y$, the discriminant exponent is at most one by \eqref{ce:raw}, and so the specification there holds automatically.

It remains to remove the real cutoff in the main term.
In Lemma~\ref{ce:trunc}, we use a fixed multiple of $RT$ as the size bound, and we take $U=X^{\theta/(3A_4)}$. Then $(RTU)^{A_4}\le X^{5\theta/6}$, and so replacing $w_{R_0}$ by one costs $O(U^{-c_4})$, uniformly in the contents. Since $\int f=1+O(X^{-\omega})$ and $\int\Psi_R=1$, the error in replacing $J_\infty(\frof)$ by $c_{r,s}$ is uniform. By \eqref{ce:collapse}, the coefficients against which we sum this error are nonnegative and have bounded sum. The tail in the contents costs $O(T^{-1/2})$. Combining these estimates, we obtain, for some $c>0$ and for ordinary pairs,
\begin{equation}\label{ce:two}
                  F_X^\pm=c_{r,s}\prod_p P_p+O(X^{-c}).
\end{equation}
The error term here is absolute, even when the product vanishes.

We may now remove the two marks. Let $\mathcal A$ consist of the triples $(K,\chi,\chi')\in\mathcal A_X$ satisfying the specifications. In the notation of Proposition~\ref{m:p:remove}, we have
\[
   F_X^-\ \le\ \frac{S_R(\mathcal A)}{X},\qquad
   \frac{S_R^\circ(\mathcal A)}{X}\ \le\ F_X^++O(X^{-c}).
\]
For the first inequality, we note that each surviving frame gives a genuine marking. The orbit weight \eqref{f:orbitweight} accounts exactly for the four choices of signs of the marks, since $d_p=1$ above $Y$, and we have $w_{R_0},f^-\le1$. For the second inequality, we note that, before the witnesses are imposed and the bad primes above $Y$ are excluded, the upper sum includes every marking in the restricted sum with at least its weight; here $f^+=1$ on the interval, and the omitted factors $1/d_p$ are at most one. The two exclusions cost $O(X^{-c})$, as proved above.

Proposition~\ref{m:p:remove} and \eqref{ce:two} now give the row for ordinary pairs on the dyadic interval, since $c_{r,s}\zeta(3)^2=2a_\infty^2/(2r!\,2^s\zeta(3))$.

\subsection{Real sign patterns and changes of basis}\label{narrow:patterns}

As in \cite[Proposition~3.5 and the discussion following it]{BSS}, passage to the narrow class group relaxes the condition at infinity. A narrow quadratic character is represented by a squareclass $\chi'$ that is unramified at every finite prime. Its norm is a square, by the argument at the start of Section~\ref{c:s:sieve}. In the complex signature, the unique real component is positive, and so all the pair counts coincide. For totally real $K$, the signs in an ordering of the embeddings belong to the set
\[
    \mathcal E=\{(+,+,+),(+,-,-),(-,+,-),(-,-,+)\}.
\]
On any \emph{fixed} totally real field, the sign map from narrow quadratic characters to $\mathcal E$ has as its kernel the ordinary characters, which are included by pullback along $\Cl^+(K)\to\Cl(K)$. Its image has order $h_2^+/h_2\le2$ by the theorem of Armitage--Fr\"ohlich \cite{AF}, as used in \eqref{afrel}. Thus at most one nonconstant pattern occurs on a given field. As the field varies, however, all four patterns must be considered. We first keep $\chi$ ordinary, and we allow any of the four patterns for $\chi'$.

All of the finite conditions on the two classes, including those on their norms, and the numbers of gluings and lifts, are unchanged. In the real spaces, the coefficients of $P$ in the embedding coordinates are $-2\ell_i\chi'_i$, and those of $P'$ are obtained by multiplying by $\alpha_i>0$. Thus $P$ and $P'$ have the same signature, and $P\perp(-P')$ is split. Both Gram determinants have the same sign as before. It follows that the global gluing and the count in Theorem~\ref{l:t:orbits} remain valid when the positivity requirement on the second class is omitted. In the converse, one uses exactly that modification in condition (ii) of \S\ref{l:s:reverse}.

For a fixed sign pattern $\mathbf e=(e_i)$, we set $\widetilde z'_i=|\chi'_i|^{1/2}q l_i$ for the unscaled second mark, so that $z'=D_K^{-1/6}\widetilde z'$. Each occurrence of its square as an element of the cubic algebra now means
\[
                        \mathbf e (\widetilde z')^2=(e_i (\widetilde z'_i)^2)_{i=1}^3 .
\]
In particular, $j(z,z')$ in \eqref{f:admiss} is replaced by $|\det(1,\hat z^2,\mathbf e(\hat z')^2)|$ for the normalized real vectors. The Jacobian \eqref{l:e:jac} is unchanged in absolute value; this follows also on replacing the coordinates on the negative lines by their multiples by $\sqrt{-1}$ in the algebraic calculation of differentials. In the measure of the first column in \eqref{l:e:arch}, the absolute value of the determinant is the same, since $\prod_i e_i=1$. On each ordered branch, the signs, the choices of square root of $\alpha$, and the embedding determinants have the same multiplicities. Permuting the embeddings permutes the patterns as well. The two orbits of patterns have sizes one and three, which gives the factors $1/3!$ and $3/3!$, respectively.

We use $\mathbf e (z')^2$ in \eqref{f:c} and \eqref{f:D}. The separation $d(z')$ in \eqref{f:admiss} may still be taken on the unsigned coordinates $(z'_i)^2$, as in the exhaustion \eqref{f:exhaust}. The single permutation-invariant test function $\Psi$ of Section~\ref{unmark} avoids all four determinantal zero sets, and so the lower bounds for the signed determinants on its normalized support are uniform. For each pattern, summing over the signs of the Pfaffian in \eqref{f:arch} and changing variables by $6C^5\mDfr_\frof\,dC=dD_K$, we obtain the same measure on the marks and the discriminant.

The metric \eqref{c:e:metric} uses absolute values. With $|\chi'_i|^{1/2}$ in the embedding of the second lattice, the bounds in Proposition~\ref{f:rep}, the real truncation, and the description of the middle quotient in \S\ref{m:s:binary} are unchanged. Indeed, $|c_l|$ satisfies the same bounds by the new determinant, and taking square roots of absolute values on a fixed sign branch gives the same bounds on derivatives. The quartic field in Proposition~\ref{c:p:B} is determined by $\chi$, and it is still totally real. The ideal calculation and the nonsquare argument there use the finite conditions, the edge products, and independence. Lemma~\ref{m:l:pencil} applies to both $\chi'$ and $\chi\chi'$, and the index estimate uses only $\chi$. In bounding $\sum V^2$ in the proof of Proposition~\ref{m:p:remove}, fixing either character leaves at most $h_2^+(K)\le 2h_2(K)$ choices for the other. Thus the same error bounds hold on both orbits of patterns, and their relative main terms are one and three. This gives $b_\infty=4\cdot2a_\infty^2=8a_\infty^2$ for an ordinary first character and a narrow second character.

To count two narrow characters, we need no further calculation of real volumes. For finite conditions $\mathcal U$, let $N_{\mathrm{oo}}(\mathcal U)$, $N_{\mathrm{on}}(\mathcal U)$ and $N_{\mathrm{nn}}(\mathcal U)$ denote the three unmarked pair counts of Theorem~\ref{ce:main}. Let $N_*=N_{\mathrm{on}}-N_{\mathrm{oo}}$, so that only the second character is nonordinary in $N_*$. We consider the involutions
\[
       \sigma(\chi,\chi')=(\chi',\chi),\qquad
       \rho(\chi,\chi')=(\chi\chi',\chi').
\]
If only the first character is nonordinary, then we apply $\sigma$. If both are nonordinary, then they have the same signs, by the fieldwise bound above, so that $\chi\chi'$ is ordinary, and we apply $\rho$. Both maps preserve independence, and they give bijections to the case counted by $N_*$. Thus
\[
 N_{\mathrm{nn}}(\mathcal U)=N_{\mathrm{oo}}(\mathcal U)+N_*(\mathcal U)
                        +N_*(\sigma\mathcal U)+N_*(\rho\mathcal U).
\]
Here the same involution acts on the conditions at every prime; the conditions themselves may change. Both maps permute $C(E)^2$, even on locally dependent pairs, commute with $\aut E$, and leave \eqref{ce:D} fixed. They therefore preserve admissibility, the modulus $\mathfrak{M}$, and every probability $P_p$. The finite sum preserves the uniform error in \eqref{ce:answer}, even if some $P_p=0$. Its real coefficient is $2a_\infty^2+3(8a_\infty^2-2a_\infty^2)=20a_\infty^2$.

This proves the dyadic formula for $\mathfrak{M}\le X^\lambda$, with some saving $\delta>0$; we may take $\delta<1/2$. Taking $\mathfrak{M}=1$ without restrictions, we now see that each unrestricted count is $O(X)$. This gives the claimed error also for $\mathfrak{M}>X^\lambda$, on taking $A\lambda\ge\delta$. Summing over dyadic intervals, we obtain Theorem~\ref{ce:main}, and in particular Theorem~\ref{independent}.
\hfill$\square$

\begin{cor}\label{ce:coro}
In Theorems~\ref{f:main} and~\ref{narrow}, let $b$ be one of the stated averages and $f(K)$ the corresponding function. With the local conditions of Theorem~\ref{ce:main} on the field and its discriminant, we have
\[
            \sum_{D_K\le X} f(K)= b\sum_{D_K\le X}1
                               +O(\mathfrak{M}^A X^{1-\delta}).
\]
Here the sums include cyclic fields.
\end{cor}
\begin{proof}
We apply Theorem~\ref{ce:main} to the identities in \S\ref{mainintro}. The local probabilities are the same in every row, since the conditions involve only the field and its discriminant. The bound in \S\ref{mainintro} for cyclic fields is uniform under these restrictions, and it is absorbed by the error term.

For the specifications of Theorems~\ref{f:main} and~\ref{narrow}, we take $\mathfrak{M}$ to be the product of the specified primes. Each prescribed set has positive mass, and all the other $P_p$ are equal to one. Thus the count of fields has a positive main term, and division gives the asserted averages.
\end{proof}

\appendix
\section{A bound in terms of integral tangent vectors}\label{a:s:count}

The argument of \S\ref{sec:height} for an affine linear space suggests that we compare a box with its translate to the tangent space at each integral point. In this appendix, we prove a bound of this kind, Theorem~\ref{a:t:lattice}. We need boxes of quite different shapes. It is convenient to describe them by bounds on affine linear functions, so that the corresponding bounds on tangent vectors are obtained simply by dropping the constant terms.

Let $H\ge2$ and $N\ge1$. We consider a smooth locally closed subvariety $Z$ of
affine $N$-space over $\Q$ defined by a bounded number of equations
and inequations of bounded degree, with coefficients of height
$H^{O(1)}$. Here and below, we say that a rational number has height at most $B$
if its numerator and denominator in lowest terms have absolute value
at most $B$. Let $\phi_1,\ldots,\phi_r$ be affine linear functions,
bounded in number, with coefficients of height $H^{O(1)}$. We assume
that their linear parts together have rank $N$. We call the $\phi_i$ \emph{measurements}, and we set
\[
          \mathcal B=\{x:|\phi_i(x)|\le1\ (1\le i\le r)\},\qquad
          \|w\|_{\mathcal B}=\max_i|d\phi_i(w)|.
\]
Inverting a nonsingular $N$-row minor by Cramer's rule, we see that
$\max_j|x_j|$ is bounded on $\mathcal B$ by $H^{O(1)}$; indeed, the entries of
the inverse have polynomial height, since $N$ is fixed. At a point $x\in Z(\Q)$, we set
\[
             \Lambda_x=T_x Z\cap\Z^N,\qquad
             b(x)=\#\{w\in\Lambda_x:\|w\|_{\mathcal B}\le1\}.
\]
Here the tangent space has been translated to the origin, and the count
$b(x)$ includes the zero vector.

\begin{thm}\label{a:t:lattice}
For every $\eps>0$ and $B\ge1$, the number of integral points $x$ of $Z$
in $\mathcal B$ with $b(x)\le B$ is
\[
                          O_\eps(H^\eps B).
\]
The implied constant depends only on $\eps$, on the ambient dimension,
and on the fixed bounds on the numbers, degrees and height exponents above.
In particular, the equations and all the $\phi_i$ may vary with $H$.
\end{thm}

We first bound the number of points at which every nonzero integral
tangent vector has norm greater than $H^\alpha$, for any fixed
$\alpha>0$ (Lemma~\ref{a:l:descent}). We then cover the box by smaller boxes,
using one additional linear measurement, which we choose so that at least
half of the points under consideration have this property in the new boxes.

\subsection{Projective tangent lattices and heights}

In order to apply \eqref{tv} to this problem, we must relate the height of a point with respect to the canonical divisor to the covolume of its tangent lattice. We first state \eqref{tv} in the form that we use, and we specify our conventions for heights.

\begin{prop}\label{a:p:vojta}
Let $Y$ be a smooth projective integral variety over $\Q$, let $K_Y$ be a canonical divisor and $A$ an ample divisor on $Y$, and let $h_{K_Y},h_A$ be logarithmic Weil heights. For every $\epsilon>0$, there are a proper closed subset $Z\subsetneq Y$ and a constant $C$ such that \eqref{tv} holds for all $x\in Y(\Q)\setminus Z$.
\end{prop}
\begin{proof}
This is a special case of the bounded-degree part of \texttt{VojtaBothDegrees} in \cite{AAC}. There,
we take both fields equal to $\Q$, the degree bound equal to one, $S=\{\infty\}$, and
$D=0$ with zero local Weil functions. Its local equation $1$ is an empty
product of parameters, which gives normal crossings. To see that $A$ is big, we choose $n=\dim Y$ algebraically independent coordinate ratios with common denominator $s_0$ for a very ample multiple $aA$. Multiplying the monomials of degree at most $m$ in these ratios by $s_0^m$, we obtain $\binom{m+n}{n}$ independent sections of $maA$. We may include the supports of the divisors in the exceptional set.

We write each of $K_Y$ and $A$ as a difference of very ample divisors, and
we take the difference of the corresponding projective local Weil functions. On an affine open set where a chosen section in each basis is nonvanishing, we divide the other sections by it, and we adjoin the resulting ratios $u_i,v_j$, including $1$ in each list, to a set of affine coordinates. Adding the
logarithm of the absolute value of the local equation then gives
$\log\max_i|u_i|-\log\max_j|v_j|$. Since both lists contain $1$, this quantity is
bounded in absolute value by $\log B$ when the coordinates have local
norms at most $B\ge1$, uniformly over extensions, as required in \cite{AAC}.
The Euclidean norm at infinity changes heights by $O(1)$. With these choices, the discriminant term, the height of the boundary divisor, and the truncated counting function all vanish, and the inequality of \cite{AAC} becomes \eqref{tv}.
\end{proof}

We next interpret the height associated to the canonical divisor in terms of a lattice.
For a primitive vector
$v\in\Z^{M+1}$ representing $y\in\PP^M(\Q)$, we identify the tangent space
with $\operatorname{Hom}(\Q v,\Q^{M+1}/\Q v)$. We use the lattice
$\operatorname{Hom}(\Z v,\Z^{M+1}/\Z v)$ and the Euclidean quotient norm
divided by $\|v\|$ on evaluation at $v$. Then $b$ independent lattice
vectors with values represented by $u_1,\ldots,u_b\in\Z^{M+1}$ span a
parallelepiped of volume
\begin{equation}\label{a:e:wedge}
    \frac{\|v\wedge u_1\wedge\cdots\wedge u_b\|}{\|v\|^{b+1}}
                       \ \ge\ \|v\|^{-b-1}.
\end{equation}
In the affine chart $[1:z]$, at an integral point $z$ the lattice is exactly
$\Z^M$ in the $z$-coordinates. At any real $z$, the squared norm of
an affine tangent vector $w$ is
\[
      \frac{(1+\|z\|^2)\|w\|^2-\langle z,w\rangle^2}{(1+\|z\|^2)^2}.
\]
On bounded boxes, this is comparable to $\|w\|^2$.

For a smooth projective $n$-fold $Y\subset\PP^M$, we intersect this lattice
with $T_yY$ to obtain a lattice $L_y$ with the induced metric. Then
\begin{equation}\label{a:e:tangent}
                       \log\covol L_y=h_{K_Y}(y)+O_Y(1).
\end{equation}
To see this, let $E_y$ be the $(n+1)$-plane over the embedded projective
tangent space. The bundle $E$ fits into the exact sequence
\[
    0\longrightarrow\OO_Y(-1)\longrightarrow E
        \longrightarrow T_Y\otimes\OO_Y(-1)\longrightarrow0 .
\]
The Pl\"ucker line bundle for $y\mapsto E_y$ is therefore
$\det E^\vee=\OO_Y(K_Y)\otimes\OO_Y(n+1)$. In \eqref{a:e:wedge}, we take
a basis of $L_y$. Together with $v$, the lifts form a basis of the
saturated lattice $E_y\cap\Z^{M+1}$, and so the numerator is the length
of a primitive Pl\"ucker vector. Taking logarithms, we obtain
\eqref{a:e:tangent} by the additivity of heights.

For the Segre embedding of a product, the tangent lattice is the
orthogonal sum of the tangent lattices of the factors. Indeed, we extend
each primitive representative to an integral basis. The basis tensors
that change just one factor span a saturated sublattice modulo the product
representative. For the metric, we use lifts perpendicular to the respective
representatives. Tensors varying distinct factors are then orthogonal,
and division by the length of the product gives the original norms.
It follows that the projections are integral on tangent lattices, and that their
differentials have norm at most one.

\subsection{Uniformity in the equations and the box}

The exceptional set in \eqref{tv} depends on the variety. Applying the inequality separately for each choice of coefficients would therefore give us no uniform bound. Instead, we regard the coefficients as coordinates, and we consider several points with the \emph{same} coefficients. The advantage of doing so is that the estimate for the tangent covolume involves only one factor coming from the coefficients, however many points we take.

\begin{lemma}\label{a:l:descent}
Let $\alpha>0$. Under the hypotheses of Theorem~\ref{a:t:lattice},
there are $O_\alpha(1)$ integral points $x\in Z\cap\mathcal B$ at which
\begin{equation}\label{a:e:long}
                \|w\|_{\mathcal B}>H^\alpha
                   \qquad(0\ne w\in\Lambda_x).
\end{equation}
The bound is uniform in all the coefficients.
\end{lemma}

\begin{proof}
There are only finitely many choices for the numbers and degrees
of the equations, inequations and measurements. We fix one choice,
and we regard the entire list of coefficients as a point $s\in\mathbb A^m$.
We write $\phi_s$ for the vector of measurements and $Z_s$ for the
corresponding locus with its reduced structure. We denote the set of
points in the lemma by $A_s$, suppressing $H$. Clearing denominators,
we obtain a primitive representative $v_s$ of $[1:s]$ with
$\|v_s\|\ll H^L$ for a fixed $L$. For example, if the individual
heights are at most $H^C$, then the product of the $m$ denominators
gives $L=mC$. We set $C_0=(m+1)L$, and we choose a
positive integer $k$ with $k\alpha>1+C_0$.
For a $k$-tuple of points, the loss $H^{C_0}$ from the common parameter $s$
occurs only once. In relative dimension $d\ge k$, we gain a factor of $H^{d\alpha}$ from the tangent lattice along the fibre.

We consider the fixed locally closed incidence variety
\[
       \mathcal I=\{(s,x_1,\ldots,x_k): x_j\in Z_s
                                      \text{ for all }j\}
                  \ \subset\ \mathbb A^{m+kN}
\]
over $\Q$, with its reduced structure. We fix a coordinate $i$ of the
affine point space. We claim that there is a finite list of
polynomials $P\in\Q[s,t_1,\ldots,t_k]$ such that, for $H$ sufficiently
large and for every tuple with $x_1,\ldots,x_k\in A_s$, some member of the list satisfies
\begin{equation}\label{a:e:relation}
       P(s,\cdot)\ne0,\qquad P(s,x_{1i},\ldots,x_{ki})=0 .
\end{equation}
Here $P(s,\cdot)\ne0$ means that the specialized polynomial is
not identically zero. Repetitions are allowed, and so the claim gives a polynomial relation on the entire Cartesian power of the
set of $i$th coordinates.

We prove the claim on each closed subvariety $W$ of $\mathcal I$ by
Noetherian induction. Taking the union of the lists for the components,
we reduce to the case in which $W$ is integral. Let $S$ be the closure of its image in
the parameter space, and let $b=\dim S$ and $d=\dim W-b$.

Suppose first that $d<k$. Then the $k$ coordinate functions $x_{ji}$ on $W$ are algebraically
dependent over $\Q(S)$. We clear denominators, and we lift the coefficients
from $\Q[S]$ to polynomials in $s$. The resulting relation holds on all of $W$,
and some coefficient is nonzero on a dense open subset of $S$. We then apply the induction hypothesis
to the proper closed subset of $W$ where this coefficient vanishes.

Now suppose that $d\ge k$.
We show that a fixed dense open subset of $W$ contains no such tuple for
large $H$. By generic smoothness, we may work on a dense open subset that is smooth
of relative dimension $d$ over the smooth locus of $S$. On this
open set, we use three kinds of projective coordinates, namely
\[
        [1:s],\qquad [1:x_j],\qquad [1:\phi_s(x_j)]
                         \quad(1\le j\le k).
\]
These maps extend to morphisms on a smooth projective model $Y$ of
$W$, by resolution of the closure of the graph in characteristic zero.
We shrink the open set so that it is identified with its lift to $Y$.
We embed $Y$ by the graph of the maps together with a projective
embedding of $Y$, followed by the Segre embedding. All of these choices are fixed for $W$.

Let $y$ represent a tuple in $A_s^k$ on this open set, and let
$f:Y\to\PP^m$ be the parameter
map. We write $L_y^0=L_y\cap\ker df_y$, which is a lattice of rank $d$, since the kernel is rational. The lattice $df_y(L_y)$ has
rank $b$, and by \eqref{a:e:wedge} its covolume in its span is
$\ge\|v_s\|^{-b-1}\gg H^{-C_0}$. We extend a basis of $L_y^0$ to a basis of
$L_y$, which is possible by saturation. The orthogonal projections of
the extra basis vectors along $\ker df_y$ span a parallelepiped of volume
$\covol L_y/\covol L_y^0$. Applying $df_y$ can only decrease this volume, and so
\begin{equation}\label{a:e:vertical}
       \covol L_y\ \ge\ \covol L_y^0\,\covol df_y(L_y)
                       \ \gg\ H^{-C_0}\covol L_y^0 .
\end{equation}

The point projections identify a vector in $\ker df_y$ with
a tuple $(w_1,\ldots,w_k)$ in $\bigoplus_j T_{x_j}Z_s$. Indeed, the
fibre of $W$ is smooth near the tuple, and thus maps there into the
reduced fibre, even if the given equations have multiplicities.
The identification is injective, by the incidence embedding. For a
vector of $L_y^0$, each $w_j$ is integral, by the projection to $[1:x_j]$.
The derivative of $[1:\phi_s(x_j)]$ in its affine chart is
$d\phi_s(w_j)$, since the parameters are fixed along the fibre.
Here all the values $\phi_s(x_j)$ lie in $[-1,1]^r$. Thus, by
\eqref{a:e:long}, every nonzero vector in $L_y^0$ has length
$\gg H^\alpha$. Minkowski's theorem in rank $d$, together with
\eqref{a:e:vertical}, then yields
\begin{equation}\label{a:e:lower}
                 \covol L_y\gg_W H^{d\alpha-C_0}.
\end{equation}

For the hyperplane height of our embedding, we have
$h_{\OO_Y(1)}(y)\le D_W\log H$ for some fixed $D_W>0$ on a dense
open subset. Indeed, the inverse of the model map is given there by fixed
rational functions of $s,x_1,\ldots,x_k$. Their inputs have polynomial
height, by the bounds on the coefficients and on the box, and hence so
do their values.
We apply \eqref{tv} on this fixed $Y$ with coefficient $1/D_W$. By
\eqref{a:e:tangent}, off a fixed proper closed subset we obtain
$\covol L_y\ll_W H$. Both $D_W$ and the constant in \eqref{tv} may
depend on $k$ and $W$, whereas the exponent $C_0$ in \eqref{a:e:vertical}
is independent of both. This upper bound contradicts \eqref{a:e:lower} for large
$H$, since $d\alpha-C_0>1$. Intersecting the common open subset of $W$ and $Y$ with the complement of the
exceptional set, we obtain the required dense open subset. We then apply the induction hypothesis to
its closed complement in $W$. This proves the claim.

For each $s$, we multiply together the members of the list that remain nonzero
after specialization, taking the empty product to be one. By
\eqref{a:e:relation}, the resulting nonzero polynomial of bounded
degree vanishes on the entire Cartesian power
$\{x_i:x\in A_s\}^k$. Successive univariate interpolation then bounds
the size of this set of coordinates by the bound on the degree. Applying this
to each $i$, we obtain a bound for $|A_s|$. All of the lists and thresholds in the induction
are finite, and they are fixed before $s$ is specialized. Bounded values of $H$ are covered
by the coordinate bounds on the box.
\end{proof}

\subsection{Proof of Theorem~\ref{a:t:lattice}}

It remains to pass from the absence of short tangent vectors to a bound on their number. We cut the box into thin parallel slices in such a way that, for at least half of the points, no short nonzero tangent vector remains in the corresponding slice of the tangent space. We fix $0<\alpha<\eps/(N+2)$, and we set
$U=\lceil H^\alpha\rceil$. We may assume that $B\le H^{O(1)}$, since
the whole box contains only polynomially many integral points.

For a point with $b(x)\le B$, let $N_x(t)$ denote the number of nonzero vectors
of $\Lambda_x$ of norm $\|\cdot\|_{\mathcal B}$ at most $t$.
The bounds for successive minima give
\[
       N_x(t)\ll Bt\quad(0<t\le1),\qquad N_x(t)\ll Bt^N\quad(t\ge1).
\]
Indeed, the count including zero is comparable to the product of
$\max(1,t/\lambda_j)$ over the successive minima. If $N_x(t)>0$
for some $t\le1$, then the first factor decreases by a factor of $t$ from its value at radius
one. Counting multiples gives $\lambda_1\gg B^{-1}$ in positive
rank. Summing over dyadic intervals, we obtain
\[
   \sum_{\substack{0\ne w\in\Lambda_x\\ \|w\|_{\mathcal B}\le U}}
           \|w\|_{\mathcal B}^{-1}
       \ll B U^{N-1}\log(2BU).
\]

We write $\phi=(\phi_1,\ldots,\phi_r)$, we set $Q=\lceil B\rceil U^{N+2}$, and we choose $a$ uniformly at random from
$\{1,\ldots,Q\}^r$. For $t=\|w\|_{\mathcal B}\in(0,U]$, fixing
all entries of $a$ except one corresponding to a largest absolute
entry of $d\phi(w)$ leaves at most $1+2U/t$ choices with
$|a\cdot d\phi(w)|\le U$. Thus, by the union bound over $w\in\Lambda_x$, we have
\[
        \Pr\big(\exists w:\ 0<\|w\|_{\mathcal B}\le U,\
                       |a\cdot d\phi(w)|\le U\big)
           \ll \frac{U}{Q} B U^{N-1}\log(2BU)
                      \ll U^{-2}\log(2BU).
\]
Since $\log(2BU)\ll\log H$, for large $H$ this probability is less than $1/2$ at every point under consideration.
Averaging over $a$, we find one choice of $a$ that works for at least half of the points.

On the original box, we have $|a\cdot\phi(x)|\le rQ$. We cover the box by $O_r(Q)$
boxes obtained by adjoining the measurement $a\cdot\phi(x)-m$ for
integers $|m|\le rQ$. All of the new coefficients have polynomial height.
At every retained point, this measurement excludes all nonzero
tangent vectors of old norm at most $U$ from the new ball of radius
$U$, and the original measurements exclude the rest. Thus each new
box contains $O_\alpha(1)$ retained points, by Lemma~\ref{a:l:descent}.
Since we retained at least half of the points, the total number is $O_\alpha(Q)=O_\eps(BH^\eps)$, by our choice of $\alpha$. For bounded $H$, the coordinate bounds suffice. This completes the proof of Theorem~\ref{a:t:lattice}.
\hfill$\square$

\section{Fields and single characters}\label{ce:single}

In this appendix, we prove the rows of Theorem~\ref{ce:main} that count fields ($j=0$) and fields with a single character ($j=1$). We use the notation and the two sieving lemmas of \S\ref{ce:finite}.

For unrestricted families, power savings in the count of fields and in the ordinary first moment were obtained by Belabas, the first-named author, and Pomerance \cite[Theorems~1.1 and~1.4]{BBP}. For the count of fields, the first-named author, Taniguchi, and Thorne \cite[Theorem~1.3]{BTT} give sharper estimates for local specifications that are ordinary in their sense outside finitely many primes. For arithmetic progressions with finitely many local specifications, see Taniguchi and Thorne \cite[Theorem~6.2]{TT}. Here we allow both a congruence condition on the discriminant and restrictions at infinitely many primes that may distinguish between totally ramified algebras. We give a common proof for fields and for single characters, ordinary or narrow, without using \eqref{tv}.

We parametrize fields by binary cubic forms with the twisted action $g\cdot f(x,y)=(\det g)^{-1}f((x,y)g)$. To attach a single character, we use a pair $(A,B)$ of integral symmetric ternary matrices, with the action of \cite[\S2]{fBV} and the discriminant of $\det(Ax-By)$. In the two cases, the acting group $G$, a character $\psi$ of $G$, and the common dimension $n$ of the group and the representation are as follows:
\[
\begin{array}{c|c|c}
 G & \psi & n \\ \hline
 \GL_2 & \det g_2 & 4 \\
 (\GL_2\times\GL_3)/\{(u^{-2}I_2,uI_3)\} &
 (\det g_2)^3(\det g_3)^4 & 12 .
\end{array}
\]
Both the determinant of the representation and the multiplier of the discriminant are equal to $\psi^2$. We write $H=\ker\psi$; this is $\SL_2$ and $\SL_2\times\SL_3$, respectively. Indeed, in the second case, a representative of an element of the kernel has both determinants equal to one after multiplication by the central pair with $u=\det g_2\det g_3$. The character $\psi$ is split over $\Z$, where in the second case we use diagonal matrices with determinants $t^{-1},t$. We use the Haar form $dg=dh\,dt/t$, with $dh$ as in \S\ref{l:s:jac}.

We begin with the orbits corresponding to maximal cubic orders.
Over the maximal order $O$ of a non-Galois cubic field, the Delone--Faddeev correspondence gives a single orbit of binary cubic forms. By \cite[Theorem~11, Remark~12 and Corollary~13]{fBV}, the orbits of pairs of matrices correspond to a fractional ideal $I$ and an element $\gamma\in K^\times$ with
\[
 I^2=\gamma O,\qquad N(\gamma)=N(I)^2,\qquad
           (I,\gamma)\sim(tI,t^2\gamma),
\]
and the matrices represent the map $(x,y)\mapsto xy/\gamma\bmod\Z$ on $I\times I$. The inclusion in the parametrization is an equality here, by maximality and the equality of norms. Both stabilizers are trivial, since $\aut K=1$ and $-1$ has norm $-1$. The class of $\gamma$ is unramified at odd primes. Requiring it to be unramified at two, nontrivial, and of the specified type at infinity gives exactly the desired characters, by class field theory and the observation on square norms in \S\ref{c:s:sieve}.

Over $\Zp$ for maximal orders, and over $\R$, we obtain a cubic algebra $E$ and, for pairs of matrices, a squareclass of square norm, which at finite places is represented by a unit. To see this, we take $I=xO$ locally, and we set $v=\gamma/x^2$ and $u=N(I)/N(x)$, using the chosen generator $N(I)$ of the ideal norm. Then $N(v)=u^2$, and so $x'=x u/v$ has norm $N(I)$. Division by $x'$ identifies $I$ with $O$ with determinant one in the oriented bases, and it replaces $\gamma$ by $\gamma/(x')^2=v(v/u)^2$, which has norm one. Conversely, this formula applies to every $v$ of square norm, and two representatives of norm one of the same class differ by the square of a unit of norm one, on negating a square root if necessary.

If $E$ has $k$ factors, then the stabilizer of $(A,B)$ has order $2^{k-1}|\operatorname{Stab}_{\aut E}([\gamma])|$ by \cite[Corollary~13]{fBV}, since half of the signs have norm one. For binary cubic forms, the stabilizer has order $|\aut E|$. Thus, in summing the reciprocals of the orders of the stabilizers, we may count every permitted class separately with weight $2^{1-k}/|\aut E|$.

We next compute the Jacobian of the change of variables from group elements to coefficients.
At every place, the orbit map $g\mapsto gv$ pulls the volume in the coefficients back to $|c_G\disc(gv)|\,|dg|$ for a nonzero rational number $c_G$. Indeed, the determinant of the infinitesimal action transforms by $\psi^2$, since the adjoint determinant is one, and over the algebraic closure the nondegenerate locus is a single orbit with finite stabilizer.

We have $|c_G|=1$ for binary cubic forms, and $|c_G|=4$ for pairs of matrices. For the first of these, we note that at $xy(x+y)$ the differential sends the rows $(a,b),(c,d)$ to $(b,a+2b,d+2c,c)$, a map of determinant $\pm1$. The second is \cite[Lemma~20]{fBV}, in the proof of which it is shown that $|c_G|_p=|4|_p$ for every prime $p$.

We next show that a fixed number of digits suffices to recognize the required maximal orbits, uniformly in the prime.
By the bound $e-1+e\ordp e$ in \S\ref{l:s:mass} for a totally ramified factor of degree $e$, we have $\ordp D_E\le5$ and $\ord_2 D_E\le3$ at a maximal point. Thus $\ordp(c_G D_E)\le5$ even at two, and the inverse of the orbit differential has norm at most $p^5$, by the adjugate formula. We use integral parameters coming from the splitting of $\psi$, solving for the last diagonal entry in each special linear factor. An error in $p^a$ can then be corrected by an increment in $p^{a-5}$, leaving an error in $p^{2a-10}$. Iterating this for $a\ge11$, we see that the whole ball lies in the same orbit. Thus the conditions of maximality, on the algebra, and on the class are given by congruence functions of level at most $p^{11}$, where the residue of the discriminant is read separately.

Writing $v_{H,p}=\vol H(\Zp)$, we find that each maximal orbit has volume
\[
       |c_G D_E|_p(1-p^{-1})v_{H,p}/|\operatorname{Stab}_{G(\Zp)}(v)|.
\]
The uniform unit $\psi(g)$ gives the distribution \eqref{ce:D}. Since $|C(E)|=2^{k-1}$ cancels the stabilizer of signs, the mass formula for cubic algebras gives, in either representation, the coefficient measure $|c_G|_p(1-p^{-3})v_{H,p}P_p$.
At the prime two, squaring on $O^\times$ has kernel of size $2^k$ and Jacobian $2^{-3}$, which gives $2^{k+3}$ squareclasses of units. The norm maps onto the four classes of rational units, since the degree is odd. Of the $2^{k+1}$ classes of square norm, exactly a quarter are unramified by \eqref{l:e:norm}, also for ramified $E$. This restriction is already included above. For $P_2=1$, the two measures are $21/32$ and $|4|_2(21/32)^2=441/4096$.

At infinity, we average over the group while keeping the absolute discriminant as a separate variable.
Let $G^1=\{g\in G(\R):|\psi(g)|=1\}$ and $\Gamma_0=G(\Z)$, where we give each component of $G^1$ the measure of $H(\R)$. For $j=1$, we may take the second determinant to be one, so that $\Gamma_0=\GL_2(\Z)\times\SL_3(\Z)$. In either case, $\Gamma_0$ meets both components, whence $\vol(G^1/\Gamma_0)=\prod_p v_{H,p}^{-1}$ by \S\ref{l:s:jac}.

Let $0\le f\le1$ be a smooth majorant or minorant of the indicator function of $(1,2]$, supported in $[1/2,3]$, with transitions at the endpoints of width $X^{-\omega}$ and with derivatives of order $k$ bounded by $O_k(X^{k\omega})$. On each of the finitely many required orbits of absolute discriminant one, we descend a smooth nonnegative compactly supported bump function of integral one on $G^1$, averaging over the finite stabilizer on the right. We extend by homothety, we multiply by $f(|\disc v|)$, and we use zero elsewhere. The resulting test function $\Phi$ satisfies the same bounds on derivatives on a fixed compact regular set, and its integral over the group is $f(|\disc v|)$ on each required orbit. Since $u=|\psi|^2$ gives the radial measure $du/(2u)$ and the Jacobian contributes $|c_G|u$, the integral of $\Phi$ in the coefficients is
\[
 \frac{|c_G|}{2}\left(\int f\right)\sum_{[v]}\frac1{|\operatorname{Stab}_{G(\R)}v|}
       =\frac{|c_G|b_\infty}{2r!\,2^s}\int f .
\]
Indeed, the real algebra has $r!\,2^s$ automorphisms. For $j=1$, each permitted sign pattern contributes $2^{-w}/(r!\,2^s)$. Only the positive pattern occurs for ordinary characters, while for narrow characters the product must be positive, which gives four patterns for $r=3$ and one for $r=1$.

Multiplying by the volume of the group and by the finite masses, we find that the factors $v_{H,p}$ cancel, as does $|c_G|$ against its finite factors, by the product formula. We thus obtain the coefficient in \eqref{ce:answer} times $\int f=1+O(X^{-\omega})$.

In order to apply the lattice point estimate, we must bound the contribution from the cusp.
On $G^1/\Gamma_0$, we integrate $\sum_v\Phi(gv/X^{1/n})$, where $v$ runs over integral forms. On the desired integral orbits, unfolding gives exactly the smoothed count. We claim that we may restrict to the part of $G^1/\Gamma_0$ admitting representatives of norm and inverse norm at most $X^\theta$ in each factor, with a power-saving error for every sufficiently small $\theta>0$.

To see this, we take $D_K\asymp X$, and we use the reduced bases in the proof of Lemma~\ref{m:l:pencil}. For binary cubic forms, the lengths of the basis vectors of $O/\Z$ are of orders $X^{1/4}/B$ and $X^{1/4}B$. If $x$ has coordinates $u,v$ in this basis, then the determinant of $1,x,x^2$ in an integral basis of $O$ gives the index form $a_1u^3+a_2u^2v+a_3uv^2+a_4v^3$. Thus
\[
                 (|a_1|,|a_2|,|a_3|,|a_4|)\ll X^{1/4}(B^{-3},B^{-1},B,B^3).
\]
Since $a_1\ne0$ by irreducibility, we have $X^{1/4}B^{-3}\gg1$. Thus all four side lengths are bounded below, and the box contains $O(X)$ integral forms. Adding up to $B^2$ multiples of the shorter basis vector to the longer one, we obtain $\gg B^2$ forms in a fixed enlargement of the box. These forms are distinct, since a non-Galois cubic field has trivial automorphism group. Hence there are $O(X/B^2)$ fields in a dyadic range for $B$.

For $j=1$, the second lattice is $I/\sqrt\gamma=D_K^{1/6}L_{\gamma^{-1}}$. The two bounds in Lemma~\ref{m:l:pencil}, with $\epsilon<\tau$, show that we may require both $B(K)$ and $H_3(\gamma^{-1})$ to be at most $X^\tau$, at a cost of $O_\tau(X^{1-c})$ pairs for some $c>0$. The estimate for binary cubic forms just proved gives the same conclusion for $B(K)$ alone, even for fields without a nontrivial character. In each case, the reduced bases and their inverses now have size $X^{O(\tau)}$, after normalization to covolume one.

In these bases, the normalized forms are obtained from fixed real models by changes of basis of size and inverse size $X^{O(\tau)}$. For the index form, the scale is $D_K^{3/4}/D_K^{1/2}=D_K^{1/4}$, up to a fixed factor. For $j=1$, we use multiplication in the embedding coordinates followed by projection modulo scalars, which gives the scale $D_K^{2/6-1/4}=D_K^{1/12}$. The signs at the real places change only the fixed model, and we can orient the bases by a change of sign. Thus, for a representative $v$ in these bases, we have $v/|\disc v|^{1/n}=g_0v_0$, where $v_0$ is a fixed model and $g_0^{\pm1}$ has size $X^{O(\tau)}$ in $G^1$. A nonzero contribution from $gv$ forces $gg_0$ to lie in a fixed compact set, by the support of the bump function and the finiteness of the stabilizer. For another integral representative, we may translate $g$ on the right by an element of $\Gamma_0$. Hence, if $\tau$ is sufficiently small in terms of $\theta$, then every contribution lies in the truncation.

The omitted Haar mass is $O(X^{-c\theta})$ for some absolute $c>0$. Indeed, in each special linear factor of rank-$k$ lattices, the probability of a vector shorter than $S^{-1}$ is $O(S^{-k})$, by the primitive mean value formula; otherwise, a reduced basis and its inverse have size $S^{O(1)}$. We take $S$ to be a sufficiently small fixed power of $X^\theta$.

On the truncated region, we may now count lattice points one residue class at a time.
We use one measurable choice of the bounded representatives throughout, taking for instance the first allowable translate in an enumeration of $\Gamma_0$. For level $L\le X^{1/n}$, we obtain \eqref{ce:input} with additive coefficient probabilities, with $J$ equal to the truncated volume times $\int\Phi$, and with normalized error $O(LX^{-1/n+O(\theta)+\omega})$.
Indeed, each half-open cube of side $L$ contains one point of every residue class. In scaled coordinates, the radius of the support is $X^{O(\theta)}$ and the first derivatives are $O(X^{O(\theta)+\omega})$, and the estimate follows on summing the oscillations over the cubes. The action of $g$ preserves the volume in the coefficients.

We now sieve for maximality and for the required local conditions.
We apply Lemma~\ref{ce:l:small} with one piece at each prime, with $b_1=1/4$, with the primes dividing $2\mathfrak{M}$ compulsory, and with $M_0=\mathfrak{M}$. At every other prime, the finite mass just computed is $1+O(p^{-2})$, which gives \eqref{ce:cost} directly. Restoring the product over the primes above $Y$ costs $O(1/Y)$.

We require witnesses, as in Lemma~\ref{ce:l:witness}, for the following properties of the local orbit: that its algebra is the unramified cubic field; that its algebra is the unramified algebra of type $(1,2)$; and, for $j=1$, that its algebra is split with nontrivial class; always with maximal orders. Each of these properties has probability $\gg1$ at large primes, by the orbit volumes. The first two force an $S_3$-field. The third excludes both the trivial squareclass and any rational common point of the conics. Indeed, such a point would give a nonzero $x$ in the split local algebra with $x^2/\gamma$ scalar; taking norms, we would find that this scalar is a square, and hence so is $\gamma$, a contradiction. Thus, by \cite[Theorem~6 and the discussion preceding Theorem~7]{B}, the pair of matrices gives an order in an $A_4$- or $S_4$-quartic field. The second witness makes the discriminant a nonsquare, which excludes $A_4$.

Failure at a prime $p>Y$ forces $p^2$ to divide the discriminant, either by nonmaximality or by the hypothesis on the specifications. By the geometric sieve of the first-named author \cite[Lemma~3.7 and Remark~4.2]{GS}, the number of generic orbits of absolute discriminant at most $3X$ with such a prime is $O(X/Y^{c_1}+X^{1-1/n})$
for some absolute $c_1>0$. Here we use $f_3,f_4$ of \cite[\S4]{GS}, respectively, both of which have degree equal to the dimension $n$. The witnesses ensure genericity even before maximality has been imposed at the remaining primes. In the quartic case, our integral symmetric matrices give an invariant sublattice of the lattice of pairs of integral quadratic forms, with the same integral group. The quartic discriminant uses $4\det(Ax-By)$ in place of $\det(Ax-By)$, which changes the bound by a fixed factor and leaves the condition at odd $p$ unchanged. Unfolding over the full quotient, we see that the contribution of each orbit to the truncated integral is at most~one.

We take $\theta,\omega$ small enough for \eqref{ce:input} to hold with $\xi=1/(2n)$, and we then take
\[
                  0<\beta_0<1/(100n),\qquad 0<\lambda<\beta_0/2 .
\]
Thus $2\mathfrak{M}\le Y$ for large $X$. Each completed or stopped term in \S\ref{ce:finite} has level at most $\mathfrak{M}(Y^2)^{11}$, and the second moments for the witnesses use levels at most $Y^{22}$. These levels are less than $X^{1/n}$. Summing the errors in \eqref{ce:input} over the $O(Y^2)$ terms costs $O(X^{-\xi}\mathfrak{M}Y^{24})$. In the stopped main terms, the compulsory primes cost at most $\prod_{p\mid 2\mathfrak{M}}(1+p^{1/4})\ll \mathfrak{M}^{1/2}$, and so $\mathfrak{M}^{1/2}Y^{-1/4}$ also gives a power saving. Every survivor belongs to a desired orbit. The two smooth bounds for the interval now prove the first three rows of \eqref{ce:answer} on the dyadic interval.

\subsection*{Acknowledgments}

This work represents a human--AI collaboration between the named authors and Claude, GPT, and AxiomProver. 
%(a harness for mathematical research and discovery under development by Axiom Math).  
The key ideas were human, but the relevant computations were greatly aided by AI.  We are grateful to Aaron Landesman, Peter Sarnak, Ari Shnidman, Artane Siad, Melanie Matchett Wood, and Don Zagier for helpful conversations. The first-named author was supported
by NSF Grant DMS-2302590. The second-named author was supported by an NSERC Discovery Grant and a Sloan Fellowship.

\end{document}